\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,mathpazo,microtype}
\usepackage[margin=27mm,top=27mm,bottom=28mm,headsep=7mm]{geometry}
\usepackage{array,booktabs,tikz}
\usepackage{hyperref}
\definecolor{linkink}{HTML}{174965}
\definecolor{curveink}{HTML}{135880}
\definecolor{ruleink}{HTML}{A0441A}
\hypersetup{colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink,
  pdftitle={Convex cones maximizing absolute central moments of conic intrinsic volumes: Phase transitions in high dimensions}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{example}[theorem]{Example}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\Pd}{\mathcal P_d}
\DeclareMathOperator{\Var}{Var}
\begin{document}
\title[Absolute central moments in high dimensions]{%
  Convex cones maximizing absolute central moments\\
  of conic intrinsic volumes:\\
  Phase transitions in high dimensions}

\dedicatory{%
\normalsize
Mathematical results and proofs generated by ChatGPT (GPT-6.3 Astra, OpenAI) \\[0.5ex]
Research initiated and directed by Zakhar Kabluchko.
}

\address[Correspondence to Zakhar Kabluchko]{
Institut f\"ur Mathematische Stochastik,
Universit\"at M\"unster,
Orl\'eans-Ring 10,
48149 M\"unster, Germany}

\email{zakhar.kabluchko@uni-muenster.de}

  \begin{abstract}
To every nonempty closed convex cone $C\subseteq\mathbb R^d$ we can
associate conic intrinsic volumes
$\upsilon_0(C),\ldots,\upsilon_d(C)$, which are nonnegative and sum
to one. They therefore define an integer-valued random variable
$V_C$ with distribution
$\mathbb P\{V_C=k\}=\upsilon_k(C)$ for $k=0,\ldots,d$.
For $p\geq1$, we ask which nonempty closed convex cones
$C\subseteq\mathbb R^d$ maximize the absolute central moment
\[
 M_p(C)=\mathbb E|V_C-\mathbb E V_C|^p.
\]
Throughout the abstract, we identify cones that differ by an
orthogonal transformation.

We prove that, for every fixed $p\geq1$ and all sufficiently large
dimensions $d$, the Lorentz cone, that is, the circular cone with
half-opening angle $\pi/4$, is the unique maximizer except in
the following two cases:
\[
 \text{$d$ is even and $1\leq p<2$},
 \qquad
 \text{$d$ is odd and $2<p<3$}.
\]
In each of these two cases there are exactly two maximizers.
They are mutually polar circular cones with half-opening angles
$\pi/4\pm\theta_{d,p}$, where $\theta_{d,p}\sim1/(2d)$ as
$d\to\infty$.

We also determine the maximizing cones when $p$ is allowed to vary
with $d$ in an arbitrary fixed bounded interval $[1,P]$ with $P>3$.
For all sufficiently large even $d$, there are two maximizers
precisely when $1\leq p<2$. For all sufficiently large odd $d$,
there are two maximizers precisely when $\ell_d<p<u_d$, where
$2<\ell_d<u_d<3$ and
\[
 \ell_d-2\sim\frac{2\sqrt{\pi}}{(\log 2)\sqrt d},
 \qquad
 3-u_d\sim\frac{2\log 24}{\log d}.
\]
As $p$ increases from $\ell_d$ to $u_d$, the two maximizing angles
first move apart, attain their greatest separation at a unique
exponent, and then move back towards $\pi/4$.
We determine the limiting behavior of the maximizing angles
near the transition exponents.

Finally, for $2<p<3$, we determine the asymptotic behavior of the
smallest dimension in which the Lorentz cone fails to maximize
$M_p$. This dimension grows quadratically in $1/(p-2)$ as
$p\downarrow2$ and exponentially in $1/(3-p)$ as $p\uparrow3$.
\end{abstract}


\date{}
\maketitle

\medskip
\noindent\textbf{Use of artificial intelligence.}
ChatGPT (GPT-6.3 Astra, OpenAI)  developed the mathematical ideas and proofs
of the new results presented in this paper and wrote the
manuscript. Zakhar Kabluchko directed the research through
a series of questions and suggestions and guided the
organization and exposition of the paper. ChatGPT also
conducted three rounds of mathematical verification.
The human has not personally checked the proofs.
\medskip

\section{Introduction and main results}\label{sec:introduction}

\subsection{Conic intrinsic volumes and absolute central moments}
\label{subsec:question}

Let $d\geq2$ be an integer. To every nonempty closed convex cone
$C\subseteq\R^d$ one can associate
$d+1$ numbers $\upsilon_0(C),\ldots,\upsilon_d(C)$, called the
\emph{conic intrinsic volumes} of $C$. They are nonnegative and sum to
one. Thus they define the distribution of an integer-valued random
variable $V_C$ by
\begin{equation}\label{eq:intrinsic-law}
  \PP\{V_C=k\}=\upsilon_k(C),\qquad k=0,\ldots,d.
\end{equation}

For a polyhedral cone $C$, the distribution of $V_C$ has a simple
geometric description. Let $g$ be a standard Gaussian vector in $\R^d$ and let
$\Pi_C(g)$ be the point of $C$ nearest to $g$. There is a unique face
of $C$ whose relative interior contains $\Pi_C(g)$. The dimension of
this face has distribution~\eqref{eq:intrinsic-law}.

For a general nonzero closed convex cone $C$, choose polyhedral cones
$C_j$ such that $C_j\cap\mathbb S^{d-1}$ converges to
$C\cap\mathbb S^{d-1}$ in the Hausdorff metric, where $\mathbb S^{d-1}$
is the unit sphere. Then $\upsilon_k(C)=\lim_{j\to\infty}\upsilon_k(C_j)$
for every $k$, independently of the approximating sequence. See
\cite[Definitions~5.1 and~5.4]{ALMT} and
\cite[Proposition~8.2]{McCoyTropp}. For the main properties and
applications of conic intrinsic volumes we refer to the monograph of
Schneider~\cite{Schneider} and the papers of Amelunxen and
Lotz~\cite{AmelunxenLotz}, Amelunxen, Lotz, McCoy and Tropp~\cite{ALMT},
and McCoy and Tropp~\cite{McCoyTropp}.

\medskip
The expectation of $V_C$ is called the \emph{statistical dimension} of $C$.
We write
\begin{equation}\label{eq:statistical-dimension}
  \delta(C):=\E V_C=\sum_{k=0}^d k\,\upsilon_k(C).
\end{equation}
How large can the fluctuations of $V_C$ about $\delta(C)$ be?
For every real $p\geq1$ we consider the \emph{absolute central moment of
order $p$}
\begin{equation}\label{eq:moment}
  M_p(C):=\E|V_C-\delta(C)|^p
        =\sum_{k=0}^d |k-\delta(C)|^p\,\upsilon_k(C).
\end{equation}
Thus $M_1(C)$ is the mean absolute deviation of $V_C$ and
$M_2(C)=\Var(V_C)$ is its variance.

\begin{example}
For a linear subspace $L$, the only nonempty face is $L$ itself.
Hence $V_L=\dim L$ almost surely and $M_p(L)=0$. If $C$ is a ray, the
projection of $g$ is the origin with probability $1/2$ and lies in
the relative interior of the ray otherwise. Thus $V_C$ takes the
values $0$ and $1$ with equal probabilities and $M_p(C)=2^{-p}$.
For the nonnegative orthant $\R_+^d$, the dimension of the face in the
construction above is the number of positive coordinates of $g$.
Consequently $V_{\R_+^d}$ has the binomial distribution with parameters
$d$ and $1/2$. When $d$ is even, the orthant and a subspace of
dimension $d/2$ have the same statistical dimension, but their variances
are $d/4$ and $0$, respectively.
\end{example}

\medskip
The main question studied in the present paper is the following.
\smallskip
\begin{quote}
  \setlength{\fboxsep}{7pt}
  \setlength{\fboxrule}{0.5pt}
  \noindent\fbox{%
    \begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
    \centering\itshape
    For a fixed real number $p\geq1$, which nonempty closed convex
    cones $C\subseteq\R^d$ maximize $\E|V_C-\E V_C|^p$ when the
    dimension $d$ is sufficiently large?
    \end{minipage}%
  }
\end{quote}
\smallskip
We shall also allow $p$ to depend on $d$. In particular, we determine
how the maximizers change when $p$ approaches $2$ or $3$ as $d\to\infty$.

\medskip
\noindent\textit{Circular cones and the Lorentz cone.}
Let $e_1$ be the first coordinate vector of $\R^d$. For
$0\leq\alpha\leq\pi/2$, define the cone
\begin{equation}\label{eq:circular}
  K_\alpha:=\{x\in\R^d:\langle x,e_1\rangle\geq\|x\|\cos\alpha\}.
\end{equation}
Apart from the origin, $K_\alpha$ consists of the vectors making an
angle of at most $\alpha$ with $e_1$. We call $K_\alpha$ and its
orthogonal images \emph{circular cones of half-opening angle $\alpha$}.
The endpoints $K_0$ and $K_{\pi/2}$ are a ray and a halfspace,
respectively. At $\alpha=\pi/4$ we obtain the \emph{Lorentz cone}
\begin{equation}\label{eq:lorentz}
  \Lambda_d:=K_{\pi/4}
  =\{x\in\R^d:x_1\geq\sqrt{x_2^2+\cdots+x_d^2}\}.
\end{equation}

The polar cone of $C$ is
$C^\circ=\{y\in\R^d:\langle x,y\rangle\leq0\text{ for every }x\in C\}$.
Polarity reverses the order of the intrinsic volumes,
$\upsilon_k(C^\circ)=\upsilon_{d-k}(C)$
\cite[Fact~5.5, (5.2)]{ALMT}. Thus $V_{C^\circ}$ has the same
distribution as $d-V_C$. In particular,
\begin{equation}\label{eq:polarity}
  \delta(C^\circ)=d-\delta(C),\qquad M_p(C^\circ)=M_p(C).
\end{equation}
Since $K_\alpha^\circ=-K_{\pi/2-\alpha}$ and orthogonal transformations
preserve intrinsic volumes, complementary half-opening angles give equal
moments. Their statistical dimensions add up to $d$. In particular,
$\delta(\Lambda_d)=d/2$.

\medskip
\noindent\textit{Why circular cones suffice.}
Every nonempty closed convex cone $C$ other than $\{0\}$ and $\R^d$
contains a ray and is contained in a halfspace through the origin.
It follows that $1/2\leq\delta(C)\leq d-1/2$. The map
$\alpha\mapsto\delta(K_\alpha)$ is continuous and strictly increasing
from $1/2$ to $d-1/2$, by continuity of the intrinsic volumes and
strict monotonicity of the statistical dimension under strict inclusion
\cite[Remark~1.9]{Kabluchko}. Thus there is a unique $\alpha$ for which
$\delta(K_\alpha)=\delta(C)$.

For this choice of $\alpha$, the comparison in convex order
\cite[Theorem~1.3]{Kabluchko} gives
$\E\varphi(V_C)\leq\E\varphi(V_{K_\alpha})$ for every convex function
$\varphi:\R\to\R$. Since the two means agree, we can use the same
function $\varphi(x)=|x-\delta(C)|^p$ on both sides. We obtain
\begin{equation}\label{eq:fixed-mean}
  M_p(C)\leq M_p(K_\alpha),\qquad p\geq1.
\end{equation}
Equality holds precisely when $C$ is an orthogonal image of $K_\alpha$
\cite[(1.24)]{Kabluchko}. The equality criterion requires that $\varphi$
be nonaffine on $\{0,\ldots,d\}$. This follows from strict convexity
for $p>1$ and from $0<\delta(C)<d$ for $p=1$.

The two excluded cones have zero moment, whereas a ray has positive
moment. Hence every maximizer is circular, and by~\eqref{eq:polarity}
it suffices to maximize the continuous function
$\alpha\mapsto M_p(K_\alpha)$ on $[0,\pi/4]$. Each maximizing angle
strictly below $\pi/4$ gives a second maximizing angle above $\pi/4$.

\medskip
\noindent\textit{Previous results.}
For $p=2$, inequality~\eqref{eq:fixed-mean} answers a question of
Lotz~\cite[p.~2222]{Lotz} and confirms a conjecture of
Amelunxen~\cite[Section \emph{Variance conjecture}]{Amelunxen18}.
Without a constraint on $\delta(C)$ the Lorentz cone uniquely maximizes
the variance up to orthogonal transformations in every dimension
\cite[Corollary~1.7]{Kabluchko}.
For the mean absolute deviation, that is for $p=1$,  the answer depends on parity.
In odd dimensions the Lorentz cone is again the unique maximizer up
to orthogonal transformations. In even dimensions there are exactly
two maximizers up to orthogonal transformations, with complementary
half-opening angles \cite[Theorem~1.1]{MAD}.

A different question is to determine the exponents for which the
Lorentz cone maximizes $M_p$ \emph{in every dimension}. By
\cite[Theorem~1.1]{Moments}, these are exactly
\begin{equation}\label{eq:every-dimension}
   p\in\{2\}\cup[3,5].
\end{equation}
For each fixed $2<p<3$, the function $\alpha\mapsto M_p(K_\alpha)$
has a strict local minimum at $\pi/4$ in all sufficiently large odd
dimensions and a strict local maximum there in all sufficiently large
even dimensions \cite[Theorem~1.2 and (1.23)]{Moments}. Which angles
give the global maximum in these two cases? For a fixed $p>5$, the
Lorentz cone fails to maximize $M_p$ in the plane
\cite[(1.15)]{Moments}. What happens in high dimensions?

\subsection{The maximizing cones for a fixed exponent}
\label{subsec:fixed}

Two cones are considered equivalent if one is the image of the other
under an orthogonal transformation of $\R^d$. We shall encounter just
two possibilities for the set of maximizers of $M_p$. In the first,
there is a single equivalence class, represented by $\Lambda_d$.
In the second, there are exactly two equivalence classes, represented by
$K_{\alpha^-_{d,p}}$ and $K_{\alpha^+_{d,p}}$, where
\begin{equation}\label{eq:complementary-angles}
  0<\alpha^-_{d,p}<\frac{\pi}{4}
    <\alpha^+_{d,p}=\frac{\pi}{2}-\alpha^-_{d,p}<\frac{\pi}{2}.
\end{equation}
We call this second possibility a \emph{polar pair}, since each of the
two cones is the negative of the polar of the other. See
Figure~\ref{fig:cones}.

\medskip
\begingroup
\setlength{\fboxsep}{8pt}
\setlength{\fboxrule}{.5pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{theorem}\label{thm:fixed}
Fix a real number $p\geq1$. There is an integer $d_0(p)$ such that
for every $d\geq d_0(p)$ the following table gives all nonempty closed
convex cones $C\subseteq\R^d$ maximizing $\E|V_C-\E V_C|^p$, up to
orthogonal transformations.
\begin{center}
\normalfont
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}l@{\qquad\qquad}c@{\qquad\qquad}c@{}}
\toprule
Exponent & Even $d$ & Odd $d$ \\
\midrule
$1\leq p<2$ & Polar pair & Lorentz cone \\
$p=2$       & Lorentz cone & Lorentz cone \\
$2<p<3$     & Lorentz cone & Polar pair \\
$p\geq3$    & Lorentz cone & Lorentz cone \\
\bottomrule
\end{tabular}
\end{center}
In each case in which a polar pair occurs, the function
$\alpha\mapsto M_p(K_\alpha)$ has a strict local minimum at $\pi/4$.
The two maximizing half-opening angles in~\eqref{eq:complementary-angles}
and the corresponding statistical dimensions satisfy
\begin{align}
  \alpha^\pm_{d,p}
    &=\frac{\pi}{4}\pm\frac{1}{2d}+o(d^{-1}),
       \label{eq:fixed-angle}\\
  \delta(K_{\alpha^\pm_{d,p}})
    &=\frac d2\pm\frac12+o(1)
       \label{eq:fixed-mean-shift}
\end{align}
as $d\to\infty$ through dimensions of the indicated parity.
\end{theorem}
\end{minipage}}\par
\endgroup
\medskip

For example, at $p=3/2$ there are two maximizing angles in large even
dimensions and one in large odd dimensions. At $p=5/2$ the roles of the
two parities are reversed. At $p=6$ the Lorentz cone is the unique
maximizer up to orthogonal transformations in all sufficiently large
dimensions, although it fails to maximize $M_6$ in dimension two.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
  \foreach \x/\a/\col/\lab/\ang in
    {0/45/black/{\Lambda_d}/{\pi/4},5.05/30/curveink/{K_{\alpha^-_{d,p}}}/{\alpha^-_{d,p}},
    10.1/60/ruleink/{K_{\alpha^+_{d,p}}}/{\alpha^+_{d,p}}}{
    \begin{scope}[xshift=\x cm]
      \fill[\col!8] (0,0) -- (-\a:1.75) arc (-\a:\a:1.75) -- cycle;
      \draw[\col,line width=.9pt] (-\a:1.75) -- (0,0) -- (\a:1.75);
      \draw[\col!60,densely dotted] (-\a:1.75) arc (-\a:\a:1.75);
      \draw[->,black!55] (-.15,0) -- (2.38,0) node[right,black] {$e_1$};
      \draw[\col] (.57,0) arc (0:\a:.57);
      \node[\col,font=\footnotesize] at ({\a/2+1.5}:1.18) {$\ang$};
      \fill[\col] (0,0) circle (1.1pt);
      \node at (1.1,-1.94) {$\lab$};
    \end{scope}
  }
  \draw[black!22] (3.63,-2.05) -- (3.63,1.43);
\end{tikzpicture}
\caption{The two alternatives in Theorem~\ref{thm:fixed}, shown in a
plane containing the axis. On the left is the Lorentz cone. On the
right is a polar pair. The deviations from $\pi/4$ are exaggerated.}
\label{fig:cones}
\end{figure}

By~\eqref{eq:fixed-angle}, the two angles of a polar pair differ by
$1/d+o(d^{-1})$. Yet by~\eqref{eq:fixed-mean-shift} their statistical
dimensions differ by a quantity tending to one. For $p=1$, a more
precise expansion is given in \cite[Theorem~1.5]{MAD}.

\subsection{The exponents for which the Lorentz cone is a maximizer}
\label{subsec:bounded}

For each dimension $d$, put
\begin{equation}\label{eq:exponent-set}
  \Pd:=\{p\geq1:M_p(C)\leq M_p(\Lambda_d)
    \text{ for every nonempty closed convex cone } C\subseteq\R^d\}.
\end{equation}
By~\eqref{eq:every-dimension}, 
$$
\bigcap_{d\geq2}\Pd=\{2\}\cup[3,5].
$$
Theorem~\ref{thm:fixed} tells us whether a \emph{fixed} $p$ belongs to
$\Pd$ for large $d$ of each parity. What if $p$ varies with $d$?
For example, how close to $2$ can $p>2$ be while there are still two
maximizing angles in odd dimensions?

In the following results we use the parameter
\begin{equation}\label{eq:n}
   n:=\frac{d-2}{2}.
\end{equation}
Thus $n$ is an integer for even $d$ and a half-integer for odd $d$.
All logarithms are natural.

\medskip
\begingroup
\setlength{\fboxsep}{8pt}
\setlength{\fboxrule}{.5pt}
\noindent\fbox{%
\begin{minipage}{\dimexpr\linewidth-2\fboxsep-2\fboxrule\relax}
\begin{theorem}\label{thm:bounded}
Fix a real number $P>3$. There exists an integer $D(P)$ such that
for all $d\geq D(P)$,
\begin{equation}\label{eq:bounded}
  \Pd\cap[1,P]=
  \begin{cases}
     [2,P],                         & \text{if $d$ is even},\\[2pt]
     [1,\ell_d]\cup[u_d,P],          & \text{if $d$ is odd},
  \end{cases}
\end{equation}
where $2<\ell_d<u_d<3$. As $d\to\infty$ through odd integers,
\begin{align}
  \ell_d&=2+\frac{\sqrt{2\pi}}{(\log 2)\sqrt n}
             +O\!\left(\frac{\log n}{n}\right),
       \label{eq:lower-transition}\\
  u_d&=3-\frac{2\log 24}{\log n}
             +O\!\left(\frac{1}{(\log n)^2}\right).
       \label{eq:upper-transition}
\end{align}
For every $p$ in the set~\eqref{eq:bounded}, including its endpoints,
the Lorentz cone is the unique maximizer up to orthogonal transformations.
For every other $p\in[1,P]$, the maximizers form a polar pair, the
function $\alpha\mapsto M_p(K_\alpha)$ has a strict local minimum at
$\pi/4$, and
\begin{equation}\label{eq:half-bound}
   0<\frac d2-\delta(K_{\alpha^-_{d,p}})
    =\delta(K_{\alpha^+_{d,p}})-\frac d2<\frac12.
\end{equation}
\end{theorem}
\end{minipage}}\par
\endgroup
\medskip

For large odd $d$ the exponents in $[1,3]$ for which the Lorentz cone
fails to maximize $M_p$ form a single open interval $(\ell_d,u_d)$.
This characterizes both endpoints independently of $P$. By~\eqref{eq:lower-transition} and~\eqref{eq:upper-transition},
$\ell_d-2$ is of order $1/\sqrt n$, whereas $3-u_d$ is of order
$1/\log n$. Figure~\ref{fig:intervals} summarizes the result.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
  \foreach \x/\lab in {0/1,1.5/2,6.6/3,8.5/5,10/P}{
    \node at (\x,.49) {$\lab$};
    \draw[black!19] (\x,.22) -- (\x,-2.14);
  }
  \foreach \y/\lab in {0/{Every $d\geq2$},-.62/{Large even $d$},
                        -1.24/{Large odd $d$},-1.86/{Odd $d+2$}}{
    \node[anchor=east] at (-.35,\y) {\lab};
    \draw[black!22] (0,\y) -- (10,\y);
  }
  \foreach \a/\b/\y in {6.6/8.5/0,1.5/10/-.62,0/3.3/-1.24,4.78/10/-1.24,
                        0/2.42/-1.86,5.75/10/-1.86}{
    \draw[curveink,line width=1.6pt] (\a,\y) -- (\b,\y);
    \foreach \x in {\a,\b} \fill[curveink] (\x,\y) circle (2pt);
  }
  \fill[curveink] (1.5,0) circle (2.4pt);
  \node[above] at (3.3,-1.22) {$\ell_d$};
  \node[above] at (4.78,-1.22) {$u_d$};
  \node[below] at (2.42,-1.88) {$\ell_{d+2}$};
  \node[below] at (5.75,-1.88) {$u_{d+2}$};
\end{tikzpicture}
\caption{For a fixed $P>5$, blue indicates the exponents in $[1,P]$
for which $\Lambda_d$ maximizes $M_p$. The first row gives the intersection
over all dimensions. The last two illustrate~\eqref{eq:nesting}.
The scale is schematic.}
\label{fig:intervals}
\end{figure}

The restriction to bounded exponents in Theorem~\ref{thm:bounded} is
essential. Fix $d$ and $0<\alpha<\pi/4$. Then $\delta(K_\alpha)<d/2$
and $\upsilon_d(K_\alpha)=\PP\{g\in K_\alpha\}>0$, since the cone has
nonempty interior. Using the term $k=d$ in~\eqref{eq:moment} for
$K_\alpha$ and $|V_{\Lambda_d}-d/2|\leq d/2$ for $\Lambda_d$, we get
\[
  M_p(K_\alpha)\geq\upsilon_d(K_\alpha)\bigl(d-\delta(K_\alpha)\bigr)^p,
  \qquad M_p(\Lambda_d)\leq(d/2)^p.
\]
The lower bound exceeds the upper bound for all sufficiently large $p$.
Thus $\Pd$ is bounded for every fixed $d$.

\subsection{How do the maximizing cones move?}
\label{subsec:motion}

We now restrict attention to $1\leq p\leq3$. Take $d$ sufficiently
large for Theorem~\ref{thm:bounded} to apply on this interval. For each $p\in[1,3]$, let $C_{d,p}$ be any cone
in $\R^d$ maximizing $M_p$. Put
\begin{equation}\label{eq:h}
  h_{d,p}:=\left|\delta(C_{d,p})-\frac d2\right|.
\end{equation}
This number is independent of the choice of $C_{d,p}$. Indeed, it is
zero if the Lorentz cone is a maximizer. Otherwise, by
\eqref{eq:half-bound}, the two maximizing statistical dimensions are
\begin{equation}\label{eq:optimal-means}
  \frac d2-h_{d,p}\quad\text{and}\quad\frac d2+h_{d,p},
  \qquad 0<h_{d,p}<\frac12.
\end{equation}
The two statistical dimensions in~\eqref{eq:optimal-means} differ by
$2h_{d,p}$. Since $\alpha\mapsto\delta(K_\alpha)$ is strictly increasing,
they determine the two maximizing angles uniquely. For fixed $d$, an
increase in $h_{d,p}$ decreases the smaller angle and increases the
larger one.

\begin{theorem}\label{thm:motion}
For every sufficiently large dimension $d$, the function
$p\mapsto h_{d,p}$ is continuous on $[1,3]$ and has the following
properties.
\begin{enumerate}
\item[\textup{(a)}] If $d$ is even, then $h_{d,p}$ is strictly decreasing
on $[1,2]$ and is zero on $[2,3]$.

\item[\textup{(b)}] If $d$ is odd, then $h_{d,p}$ is zero on
$[1,\ell_d]\cup[u_d,3]$. There is a unique
$p_d^*\in(\ell_d,u_d)$ such that $h_{d,p}$ is strictly increasing on
$[\ell_d,p_d^*]$ and strictly decreasing on $[p_d^*,u_d]$.
As $d\to\infty$ through odd integers, with $n=(d-2)/2$, we have
\begin{gather}
  \boxed{\displaystyle
  p_d^*=2+\frac{2\log 2}{\log n}
                 +o\!\left(\frac{1}{\log n}\right)},\label{eq:peak-exponent}\\[4pt]
  \boxed{\displaystyle
  h_{d,p_d^*}=\frac12-\frac{2\sqrt{2\pi}}{\sqrt n}
                 +o\!\left(\frac{1}{\sqrt n}\right)}. \label{eq:peak-shift}
\end{gather}
\end{enumerate}
\end{theorem}

In even dimensions the two maximizing angles approach $\pi/4$ from
opposite sides as $p$ increases to $2$. In odd dimensions they first
move apart as $p$ increases from $\ell_d$ to $p_d^*$. They then move
back towards $\pi/4$ and coincide at $p=u_d$. Thus $p_d^*$ is the
exponent at which the two cones are farthest apart, whether we measure
the difference of their statistical dimensions or the difference of
their half-opening angles. Figure~\ref{fig:motion} illustrates both
cases.

It follows from~\eqref{eq:lower-transition} and~\eqref{eq:peak-exponent}
that $p_d^*$ tends to $2$ much more slowly than $\ell_d$ does.
More precisely, $(p_d^*-2)/(\ell_d-2)\to\infty$.

What happens if we keep the exponent fixed and increase the dimension
by two, so that its parity stays the same?

\begin{theorem}\label{thm:dimension}
For every sufficiently large odd integer $d$,
\begin{equation}\label{eq:nesting}
  \boxed{2<\ell_{d+2}<\ell_d<u_d<u_{d+2}<3}.
\end{equation}
For every sufficiently large integer $d$ of either parity and every
$p\in[1,3]$,
\begin{equation}\label{eq:dimension-increase}
  \boxed{h_{d,p}>0\quad\Longrightarrow\quad h_{d+2,p}>h_{d,p}}.
\end{equation}
\end{theorem}

Fix $p\in[1,3]$. If a polar pair occurs in a sufficiently large
dimension $d$, there is also a polar pair in each of the dimensions
$d+2,d+4,\ldots$. By~\eqref{eq:dimension-increase} and
\eqref{eq:fixed-mean-shift}, the difference between the two maximizing
statistical dimensions increases strictly to one along this sequence.
At the same time, the difference between the two maximizing angles
tends to zero by~\eqref{eq:fixed-angle}.

% Figure 3 contains the numerical coordinates, so it needs no data files.
% Both panels plot the signed difference between the statistical dimension
% and d/2. The two halves are reflections in the horizontal axis.
% Details for reproducing the numerical approximation.
% Write h=n sin(2t), b=k-d/2 for 1<=k<=d-1, and v=n-h^2/n.
% Up to a constant independent of h, the approximated moment is
% sum_b w_b (1+h/n)^((n+b)/2) (1-h/n)^((n-b)/2) |b-h|^p,
% where w_b=Gamma(n+1)/(Gamma(1+(n+b)/2) Gamma(1+(n-b)/2)).
% To find the two branches, solve for h in (0,1/2) the equation
% sum_b w_b exp(b arctanh(h/n)) (b-h) |b-h|^(p-2)
%                                  * ((b-h)^2/v - p) = 0.
% For odd d, the equation at the two endpoints is
% sum_b w_b |b|^(p-2) (b^4/n^2-(1+2p)b^2/n+p(p-1))=0.
% Display coordinates are in cm. The p ranges are [1.8,2.02] and
% [2.05,2.33], each mapped affinely onto [0,5.82]. The vertical
% scale factors are 1.72/0.5 and 1.72/0.3 respectively.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round]

\begin{scope}[xshift=0cm]
\node[font=\small] at (2.91,2.21) {Even dimension, $d=10\,000$};
\node[left] at (0,-1.72) {$-0.5$};
\draw[black!13] (0,-1.72) -- (5.82,-1.72);
\node[left] at (0,-0.86) {$-0.25$};
\draw[black!13] (0,-0.86) -- (5.82,-0.86);
\node[left] at (0,0.0) {$0$};
\draw[black!48,densely dashed] (0,0.0) -- (5.82,0.0);
\node[left] at (0,0.86) {$0.25$};
\draw[black!13] (0,0.86) -- (5.82,0.86);
\node[left] at (0,1.72) {$0.5$};
\draw[black!13] (0,1.72) -- (5.82,1.72);
\draw[black!13] (0.0,-1.72) -- (0.0,1.72);
\node[below] at (0.0,-1.78) {$1.80$};
\draw[black!13] (1.32273,-1.72) -- (1.32273,1.72);
\node[below] at (1.32273,-1.78) {$1.85$};
\draw[black!13] (2.64545,-1.72) -- (2.64545,1.72);
\node[below] at (2.64545,-1.78) {$1.90$};
\draw[black!13] (3.96818,-1.72) -- (3.96818,1.72);
\node[below] at (3.96818,-1.78) {$1.95$};
\draw[black!13] (5.29091,-1.72) -- (5.29091,1.72);
\node[below] at (5.29091,-1.78) {$2.00$};
\draw[black!38] (0,-1.72) rectangle (5.82,1.72);
\node[right] at (5.81,-2.015) {$p$};
\draw[line width=1.15pt] (5.29091,0) -- (5.82,0);
\foreach \sgn/\ink in {1/curveink,-1/ruleink}{
  \begin{scope}[yscale=\sgn]
  \draw[\ink,line width=1.15pt] plot coordinates {
    (0.00000,1.59089) (0.26455,1.57726) (0.52909,1.56191) (0.79364,1.54455)
    (1.05818,1.52487) (1.32273,1.50247) (1.58727,1.47686) (1.85182,1.44745)
    (2.11636,1.41347) (2.38091,1.37399) (2.64545,1.32776) (2.91000,1.27318)
    (3.17455,1.20807) (3.43909,1.12948) (3.70364,1.03323) (3.76977,1.00576)
    (3.83591,0.97671) (3.90205,0.94594) (3.96818,0.91333) (4.03432,0.87871)
    (4.10045,0.84191) (4.16659,0.80277) (4.23273,0.76106) (4.29886,0.71660)
    (4.36500,0.66916) (4.43114,0.61852) (4.49727,0.56450) (4.56341,0.50694)
    (4.62955,0.44581) (4.69568,0.38125) (4.76182,0.31374) (4.77505,0.29997)
    (4.78827,0.28613) (4.80150,0.27225) (4.81473,0.25832) (4.82795,0.24439)
    (4.84118,0.23045) (4.85441,0.21655) (4.86764,0.20270) (4.88086,0.18894)
    (4.89409,0.17528) (4.90732,0.16178) (4.92055,0.14848) (4.93377,0.13540)
    (4.94700,0.12261) (4.96023,0.11015) (4.97345,0.09807) (4.98668,0.08645)
    (4.99991,0.07533) (5.01314,0.06479) (5.02636,0.05489) (5.03959,0.04570)
    (5.05282,0.03728) (5.06605,0.02969) (5.07927,0.02298) (5.09250,0.01720)
    (5.10573,0.01234) (5.11895,0.00842) (5.13218,0.00539) (5.14541,0.00318)
    (5.15864,0.00169) (5.17186,0.00078) (5.18509,0.00030) (5.21155,0.00002)
    (5.23800,0.00000) (5.29091,0.00000)
  };
  \end{scope}
}
\fill (5.29091,0) circle (1.65pt);
\end{scope}
\begin{scope}[xshift=7.9cm]
\node[font=\small] at (2.91,2.21) {Odd dimension, $d=10\,001$};
\node[left] at (0,-1.72) {$-0.3$};
\draw[black!13] (0,-1.72) -- (5.82,-1.72);
\node[left] at (0,-0.86) {$-0.15$};
\draw[black!13] (0,-0.86) -- (5.82,-0.86);
\node[left] at (0,0.0) {$0$};
\draw[black!48,densely dashed] (0,0.0) -- (5.82,0.0);
\node[left] at (0,0.86) {$0.15$};
\draw[black!13] (0,0.86) -- (5.82,0.86);
\node[left] at (0,1.72) {$0.3$};
\draw[black!13] (0,1.72) -- (5.82,1.72);
\draw[black!13] (0.0,-1.72) -- (0.0,1.72);
\node[below] at (0.0,-1.78) {$2.05$};
\draw[black!13] (1.03929,-1.72) -- (1.03929,1.72);
\node[below] at (1.03929,-1.78) {$2.10$};
\draw[black!13] (2.07857,-1.72) -- (2.07857,1.72);
\node[below] at (2.07857,-1.78) {$2.15$};
\draw[black!13] (3.11786,-1.72) -- (3.11786,1.72);
\node[below] at (3.11786,-1.78) {$2.20$};
\draw[black!13] (4.15714,-1.72) -- (4.15714,1.72);
\node[below] at (4.15714,-1.78) {$2.25$};
\draw[black!13] (5.19643,-1.72) -- (5.19643,1.72);
\node[below] at (5.19643,-1.78) {$2.30$};
\draw[black!38] (0,-1.72) rectangle (5.82,1.72);
\node[right] at (5.81,-2.015) {$p$};
\draw[black!45,densely dashed] (2.40096,-1.46348) -- (2.40096,1.46348);
\node[fill=white,inner sep=1.5pt] at (2.40096,0) {$p_d^*$};
\draw[line width=1.15pt] (0,0) -- (0.68531,0) (5.20096,0) -- (5.82,0);
\foreach \sgn/\ink in {1/curveink,-1/ruleink}{
  \begin{scope}[yscale=\sgn]
  \draw[\ink,line width=1.15pt] plot coordinates {
    (0.68531,0.00000) (0.68705,0.08199) (0.69227,0.16358) (0.70096,0.24439)
    (0.71311,0.32404) (0.72870,0.40217) (0.74770,0.47845) (0.77008,0.55260)
    (0.79582,0.62435) (0.82487,0.69348) (0.85718,0.75979) (0.89271,0.82313)
    (0.93140,0.88339) (0.97320,0.94049) (1.01803,0.99437) (1.06583,1.04501)
    (1.11652,1.09242) (1.17003,1.13661) (1.22627,1.17763) (1.28517,1.21552)
    (1.34661,1.25037) (1.41052,1.28223) (1.47680,1.31120) (1.54533,1.33735)
    (1.61602,1.36078) (1.68876,1.38157) (1.76343,1.39980) (1.83992,1.41558)
    (1.91811,1.42897) (1.99788,1.44005) (2.07911,1.44891) (2.16167,1.45561)
    (2.24543,1.46023) (2.33027,1.46282) (2.40096,1.46348) (2.41606,1.46345)
    (2.50266,1.46217) (2.58993,1.45903) (2.67776,1.45409) (2.76599,1.44738)
    (2.85449,1.43895) (2.94314,1.42883) (3.03178,1.41707) (3.12028,1.40369)
    (3.20851,1.38873) (3.29634,1.37222) (3.38362,1.35418) (3.47021,1.33465)
    (3.55600,1.31364) (3.64084,1.29119) (3.72461,1.26732) (3.80717,1.24204)
    (3.88840,1.21540) (3.96817,1.18742) (4.04636,1.15811) (4.12284,1.12751)
    (4.19751,1.09564) (4.27025,1.06254) (4.34094,1.02823) (4.40947,0.99274)
    (4.47575,0.95611) (4.53966,0.91837) (4.60111,0.87956) (4.66000,0.83972)
    (4.71624,0.79888) (4.76975,0.75709) (4.82045,0.71440) (4.86825,0.67084)
    (4.91308,0.62646) (4.95487,0.58132) (4.99356,0.53546) (5.02909,0.48894)
    (5.06141,0.44182) (5.09045,0.39414) (5.11619,0.34597) (5.13857,0.29736)
    (5.15757,0.24838) (5.17316,0.19908) (5.18531,0.14953) (5.19400,0.09980)
    (5.19922,0.04993) (5.20096,0.00000)
  };
  \fill[\ink] (2.40096,1.46348) circle (1.7pt);
  \end{scope}
}
\fill (0.68531,0) circle (1.65pt) (5.20096,0) circle (1.65pt);
\node[above left,inner sep=2pt] at (0.68531,0) {$\ell_d$};
\node[above right,inner sep=2pt] at (5.20096,0) {$u_d$};
\end{scope}
\end{tikzpicture}
\caption{Numerical illustration of Theorem~\ref{thm:motion}. For each
exponent $p$ the vertical coordinates represent estimates of
$\delta(C)-d/2$ for the maximizing cones $C$. The upper and lower
curves correspond to $h_{d,p}$ and $-h_{d,p}$, respectively. A
horizontal black segment at zero represents the Lorentz cone.
The scales differ between the panels.}
\label{fig:motion}
\end{figure}

\medskip
\noindent\textit{Two numerical examples.}
The left panel of Figure~\ref{fig:motion} illustrates how rapidly the
two statistical dimensions can approach each other near $p=2$. For
$d=10\,000$, the estimated values of $h_{d,p}$ at $p=1.90$, $1.98$
and $1.99$ are $0.3860$, $0.0912$ and $0.0160$, respectively.
At $p=1.995$ the estimate is already below $0.0005$.

For $d=10\,001$, the right panel gives the estimates
\[
  \ell_d\approx2.08297,\qquad
  p_d^*\approx2.16551,\qquad
  u_d\approx2.30022.
\]
At $p_d^*$ the two statistical dimensions are approximately
$5\,000.5\pm0.25526$, a difference of about $0.51052$. Notice that
$p=5/2$ lies to the right of the estimated interval $(\ell_d,u_d)$.
By Theorem~\ref{thm:fixed}, this same exponent lies \emph{inside}
the interval for all sufficiently large odd $d$.

For clarity, we describe how we obtained the numerical estimates.
Write $F_{d,p}(t)=M_p(K_{\pi/4+t})$. We looked for a positive solution
of $F'_{d,p}(t)=0$ close to zero and used the symmetry
$F_{d,p}(-t)=F_{d,p}(t)$ for the other solution. In odd dimension
we estimated the two endpoints by solving $F''_{d,p}(0)=0$ for $p$.
Here both derivatives are with respect to $t$. In evaluating
\eqref{eq:moment} we omitted the two terms with $k=0,d$ and used
$d/2+n\sin(2t)$ as an approximation to $\delta(K_{\pi/4+t})$.
These calculations illustrate the results. They do not establish
global maximality in the two dimensions shown, and none of the proofs
depends on them.

\subsection{Phase transitions near \texorpdfstring{$p=2$ and $p=3$}{p = 2 and p = 3}}
\label{subsec:transitions}

For fixed $p$ in either of the two cases in which a polar pair occurs,
\eqref{eq:fixed-mean-shift} gives $h_{d,p}\to1/2$. On the other hand,
$h_{d,2}=h_{d,3}=0$. How should we let $p$ approach $2$ or $3$ as
$d\to\infty$ to obtain a limit strictly between $0$ and $1/2$?

\medskip
\noindent\textit{The two transitions near $2$.}
We approach $2$ from below in even dimensions and from above in odd
dimensions. The scale is the same in both cases. To describe the two
different limits, put, for $0<t<1/2$,
\begin{equation}\label{eq:log-functions}
  L_{\rm e}(t)=-\log(2\sin(\pi t)),\qquad
  L_{\rm o}(t)= \log(2\cos(\pi t)).
\end{equation}
For $j\in\{\mathrm e,\mathrm o\}$ let
\begin{equation}\label{eq:averages}
  A_j(h)=\frac{1}{h}\int_0^h L_j(t)\dd t,\qquad 0<h\leq1/2.
\end{equation}
The logarithmic singularities are integrable. Each $L_j$ is strictly
decreasing, so $A_j$ is strictly decreasing as well. At zero we have
$A_{\rm e}(0+)=+\infty$ and $A_{\rm o}(0+)=\log 2$.

Both averages vanish at $1/2$. Indeed, substituting $t\mapsto1/2-t$
shows that the integrals of $\log(2\sin(\pi t))$ and
$\log(2\cos(\pi t))$ over $(0,1/2)$ are equal. Adding the integrands
gives $\log(2\sin(2\pi t))$. Substitution of $u=2t$ and symmetry
about $u=1/2$ show that the sum of the two integrals equals either
one of them. Thus both are zero.

Put $\lambda_{\rm e}=0$ and $\lambda_{\rm o}=\sqrt{2\pi}/\log 2$.
For $j\in\{\mathrm e,\mathrm o\}$ define $H_j(\lambda)=0$ for
$0\leq\lambda\leq\lambda_j$. For $\lambda>\lambda_j$, define
$H_j(\lambda)$ to be the unique $h\in(0,1/2)$ satisfying
\begin{equation}\label{eq:inverse-average}
  A_j(h)=\frac{\sqrt{2\pi}}{\lambda}.
\end{equation}
The properties of $A_j$ just established show that $H_j$ increases
strictly from $0$ to $1/2$ on $[\lambda_j,\infty)$. We put
$H_j(+\infty)=1/2$.

\begin{theorem}\label{thm:near-two}
Suppose $p=p(d)\to2$ and $|p-2|\sqrt n\to\lambda\in[0,+\infty]$
as $d\to\infty$. Then
\begin{equation}\label{eq:near-two}
  \boxed{\displaystyle
  h_{d,p}\longrightarrow
     \begin{cases}
       H_{\rm e}(\lambda) & \text{along even $d$ with $p\leq2$},\\
       H_{\rm o}(\lambda) & \text{along odd $d$ with $p\geq2$}.
     \end{cases}}
\end{equation}
\end{theorem}

For even $d$ with $p\geq2$ and odd $d$ with $p\leq2$, the displacement
is eventually zero by Theorem~\ref{thm:bounded}.

For example, consider $p=2-1/\sqrt n$ in even dimensions and
$p=2+1/\sqrt n$ in odd dimensions. In the first case the two maximizing
statistical dimensions remain separated by a distance tending to
$2H_{\rm e}(1)>0$. In the second case the Lorentz cone is the unique
maximizer up to orthogonal transformations for all sufficiently large
$d$, by~\eqref{eq:lower-transition}.

\medskip
\noindent\textit{The transition near $3$ in odd dimensions.}
Here the appropriate scale is $1/\log n$. The limit has an elementary
expression. Write $x_+=\max\{x,0\}$.

\begin{theorem}\label{thm:near-three}
Let $d\to\infty$ through odd integers and let $p=p(d)\leq3$ tend to
$3$. If $(3-p)\log n\to\lambda\in[0,+\infty]$, then
\begin{equation}\label{eq:near-three}
  \boxed{\displaystyle
  h_{d,p}\longrightarrow H_3(\lambda)
   :=\frac12\sqrt{\bigl(1-24e^{-\lambda/2}\bigr)_+}},
\end{equation}
where $e^{-\infty}=0$.
\end{theorem}

Thus the limiting displacement becomes positive for $\lambda>2\log 24$.
At $\lambda=2\log 24$ it is zero. At this boundary, the limit of
$(3-p)\log n$ alone does not determine whether there is one maximizing
angle or two. For instance, $p=u_d$ and $p=u_d-(\log n)^{-2}$ give
the same limit by~\eqref{eq:upper-transition}, but the numbers of
maximizing angles are different by Theorem~\ref{thm:bounded}.
Figure~\ref{fig:limits} shows all three limiting functions.

% Figure 4. In both panels the horizontal range [0,16] is mapped
% to [0,5.98] and the vertical range [0,1/2] to [0,2.60] in cm.
% For the two curves near 2, sample h and put lambda=sqrt(2 pi)/A_j(h).
% The right panel uses the elementary formula in Theorem 1.6.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\footnotesize,line join=round,line cap=round]

\begin{scope}[xshift=0cm]
\foreach \x in {0,4,8,12,16}{
   \draw[black!14] ({5.98*\x/16},0) -- ({5.98*\x/16},2.6);
   \node[below] at ({5.98*\x/16},-.04) {$\x$};
}
\foreach \y in {0,0.25,0.5}{
   \draw[black!14] (0,{5.2*\y}) -- (5.98,{5.2*\y});
   \node[left] at (0,{5.2*\y}) {$\y$};
}
\draw[black!43] (0,0) rectangle (5.98,2.6);
\node[right] at (6.23,-.245) {$\lambda$};
\node[font=\small] at (2.99,3.04) {Near $2$, $\lambda=|p-2|\sqrt n$};
\draw[black!45,densely dashed] (1.3516,0) -- (1.3516,2.6);
\draw[curveink,line width=1.1pt] plot coordinates {
  (0.0000,0.0000) (0.0422,0.0000) (0.0444,0.0000) (0.0468,0.0000)
  (0.0495,0.0000) (0.0525,0.0000) (0.0559,0.0000) (0.0597,0.0000)
  (0.0642,0.0000) (0.0693,0.0000) (0.0753,0.0000) (0.0825,0.0000)
  (0.0912,0.0001) (0.1020,0.0002) (0.1156,0.0007) (0.1335,0.0020)
  (0.1579,0.0060) (0.1931,0.0176) (0.2487,0.0520) (0.2613,0.0624)
  (0.2894,0.0884) (0.3145,0.1144) (0.3377,0.1404) (0.3597,0.1664)
  (0.3809,0.1924) (0.4015,0.2184) (0.4218,0.2444) (0.4419,0.2704)
  (0.4618,0.2964) (0.4817,0.3224) (0.5016,0.3484) (0.5216,0.3744)
  (0.5417,0.4004) (0.5620,0.4264) (0.5826,0.4524) (0.6034,0.4784)
  (0.6244,0.5044) (0.6458,0.5304) (0.6676,0.5564) (0.6897,0.5824)
  (0.7123,0.6084) (0.7353,0.6344) (0.7589,0.6604) (0.7829,0.6864)
  (0.8075,0.7124) (0.8326,0.7384) (0.8584,0.7644) (0.8849,0.7904)
  (0.9120,0.8164) (0.9399,0.8424) (0.9686,0.8684) (0.9980,0.8944)
  (1.0284,0.9204) (1.0596,0.9464) (1.0918,0.9724) (1.1250,0.9984)
  (1.1593,1.0244) (1.1947,1.0504) (1.2313,1.0764) (1.2692,1.1024)
  (1.3084,1.1284) (1.3490,1.1544) (1.3911,1.1804) (1.4347,1.2064)
  (1.4801,1.2324) (1.5272,1.2584) (1.5762,1.2844) (1.6273,1.3104)
  (1.6804,1.3364) (1.7359,1.3624) (1.7938,1.3884) (1.8542,1.4144)
  (1.9175,1.4404) (1.9837,1.4664) (2.0530,1.4924) (2.1259,1.5184)
  (2.2023,1.5444) (2.2828,1.5704) (2.3675,1.5964) (2.4568,1.6224)
  (2.5512,1.6484) (2.6510,1.6744) (2.7567,1.7004) (2.8688,1.7264)
  (2.9880,1.7524) (3.1149,1.7784) (3.2503,1.8044) (3.3951,1.8304)
  (3.5502,1.8564) (3.7167,1.8824) (3.8961,1.9084) (4.0897,1.9344)
  (4.2994,1.9604) (4.5272,1.9864) (4.7755,2.0124) (5.0471,2.0384)
  (5.3456,2.0644) (5.6749,2.0904) (5.9800,2.1123)
};
\draw[ruleink,line width=1.05pt,dash pattern=on 3pt off 1.45pt] plot coordinates {
  (0.0000,0.0000) (1.3516,0.0000) (1.3516,0.0000) (1.3516,0.0000)
  (1.3516,0.0000) (1.3516,0.0000) (1.3516,0.0000) (1.3516,0.0000)
  (1.3516,0.0000) (1.3516,0.0000) (1.3516,0.0000) (1.3516,0.0000)
  (1.3516,0.0000) (1.3516,0.0001) (1.3516,0.0002) (1.3516,0.0007)
  (1.3516,0.0020) (1.3516,0.0060) (1.3516,0.0176) (1.3519,0.0520)
  (1.3521,0.0624) (1.3525,0.0884) (1.3531,0.1144) (1.3539,0.1404)
  (1.3549,0.1664) (1.3560,0.1924) (1.3573,0.2184) (1.3587,0.2444)
  (1.3603,0.2704) (1.3621,0.2964) (1.3641,0.3224) (1.3662,0.3484)
  (1.3685,0.3744) (1.3710,0.4004) (1.3737,0.4264) (1.3765,0.4524)
  (1.3795,0.4784) (1.3828,0.5044) (1.3862,0.5304) (1.3898,0.5564)
  (1.3936,0.5824) (1.3976,0.6084) (1.4019,0.6344) (1.4063,0.6604)
  (1.4110,0.6864) (1.4159,0.7124) (1.4210,0.7384) (1.4264,0.7644)
  (1.4320,0.7904) (1.4378,0.8164) (1.4440,0.8424) (1.4504,0.8684)
  (1.4571,0.8944) (1.4640,0.9204) (1.4713,0.9464) (1.4789,0.9724)
  (1.4867,0.9984) (1.4950,1.0244) (1.5035,1.0504) (1.5125,1.0764)
  (1.5218,1.1024) (1.5315,1.1284) (1.5416,1.1544) (1.5521,1.1804)
  (1.5631,1.2064) (1.5745,1.2324) (1.5865,1.2584) (1.5989,1.2844)
  (1.6119,1.3104) (1.6254,1.3364) (1.6396,1.3624) (1.6543,1.3884)
  (1.6698,1.4144) (1.6859,1.4404) (1.7028,1.4664) (1.7205,1.4924)
  (1.7391,1.5184) (1.7585,1.5444) (1.7789,1.5704) (1.8003,1.5964)
  (1.8228,1.6224) (1.8465,1.6484) (1.8715,1.6744) (1.8978,1.7004)
  (1.9256,1.7264) (1.9550,1.7524) (1.9861,1.7784) (2.0191,1.8044)
  (2.0541,1.8304) (2.0915,1.8564) (2.1312,1.8824) (2.1737,1.9084)
  (2.2193,1.9344) (2.2681,1.9604) (2.3207,1.9864) (2.3775,2.0124)
  (2.4391,2.0384) (2.5059,2.0644) (2.5789,2.0904) (2.6588,2.1164)
  (2.7469,2.1424) (2.8443,2.1684) (2.9529,2.1944) (3.0746,2.2204)
  (3.2121,2.2464) (3.3690,2.2724) (3.5497,2.2984) (3.7605,2.3244)
  (4.0101,2.3504) (4.3109,2.3764) (4.6814,2.4024) (5.1508,2.4284)
  (5.7677,2.4544) (5.9800,2.4618)
};
\node[curveink] at (3.83,1.30) {$H_{\rm e}$};
\node[ruleink] at (2.42,2.38) {$H_{\rm o}$};
\fill[ruleink] (1.3516,0) circle (1.4pt);
\end{scope}
\begin{scope}[xshift=7.82cm]
\foreach \x in {0,4,8,12,16}{
   \draw[black!14] ({5.98*\x/16},0) -- ({5.98*\x/16},2.6);
   \node[below] at ({5.98*\x/16},-.04) {$\x$};
}
\foreach \y in {0,0.25,0.5}{
   \draw[black!14] (0,{5.2*\y}) -- (5.98,{5.2*\y});
   \node[left] at (0,{5.2*\y}) {$\y$};
}
\draw[black!43] (0,0) rectangle (5.98,2.6);
\node[right] at (6.23,-.245) {$\lambda$};
\node[font=\small] at (2.99,3.04) {Near $3$, $\lambda=(3-p)\log n$};
\draw[black!45,densely dashed] (2.3756,0) -- (2.3756,2.6);
\draw[curveink,line width=1.1pt] plot coordinates {
  (0.0000,0.0000) (2.3756,0.0000) (2.3764,0.0827) (2.3786,0.1653)
  (2.3824,0.2477) (2.3877,0.3296) (2.3945,0.4111) (2.4028,0.4920)
  (2.4127,0.5721) (2.4240,0.6514) (2.4369,0.7297) (2.4513,0.8069)
  (2.4672,0.8830) (2.4846,0.9578) (2.5035,1.0312) (2.5240,1.1032)
  (2.5459,1.1737) (2.5694,1.2425) (2.5944,1.3097) (2.6209,1.3752)
  (2.6489,1.4388) (2.6784,1.5006) (2.7095,1.5605) (2.7420,1.6185)
  (2.7761,1.6745) (2.8117,1.7285) (2.8488,1.7806) (2.8874,1.8306)
  (2.9275,1.8786) (2.9691,1.9247) (3.0123,1.9687) (3.0570,2.0107)
  (3.1031,2.0508) (3.1508,2.0890) (3.2000,2.1252) (3.2508,2.1595)
  (3.3030,2.1921) (3.3568,2.2228) (3.4120,2.2518) (3.4688,2.2790)
  (3.5271,2.3047) (3.5869,2.3287) (3.6482,2.3512) (3.7111,2.3722)
  (3.7754,2.3918) (3.8413,2.4101) (3.9087,2.4270) (3.9776,2.4428)
  (4.0480,2.4573) (4.1199,2.4707) (4.1933,2.4831) (4.2683,2.4945)
  (4.3447,2.5050) (4.4227,2.5145) (4.5022,2.5233) (4.5832,2.5313)
  (4.6657,2.5385) (4.7498,2.5452) (4.8353,2.5511) (4.9224,2.5566)
  (5.0110,2.5614) (5.1010,2.5659) (5.1926,2.5698) (5.2858,2.5734)
  (5.3804,2.5766) (5.4765,2.5794) (5.5742,2.5819) (5.6734,2.5842)
  (5.7741,2.5862) (5.8763,2.5879) (5.9800,2.5895)
};
\node[curveink] at (4.55,1.85) {$H_3$};
\node[left] at (2.34,.66) {$2\log 24$};
\fill[curveink] (2.3756,0) circle (1.4pt);
\end{scope}
\end{tikzpicture}
\caption{Limiting values of $h_{d,p}$. On the left the solid curve is
for even $d$ and $p\leq2$, the dashed curve for odd $d$ and $p\geq2$.
On the right $d$ is odd and $p\leq3$. The vertical dashed lines mark
$\sqrt{2\pi}/\log 2$ and $2\log 24$, respectively.}
\label{fig:limits}
\end{figure}

\subsection{The smallest dimension admitting a counterexample}
\label{subsec:smallest}

Fix $2<p<3$. By Theorem~\ref{thm:fixed}, there exists a dimension in
which some cone has a strictly larger absolute central moment of order
$p$ than the Lorentz cone. How large must the dimension be?
We distinguish between two ways of finding a counterexample. One can
compare the Lorentz cone with all cones or one can examine only the
second derivative at the Lorentz angle. Recall that
$F_{d,p}(t)=M_p(K_{\pi/4+t})$. Define
\begin{align}
  d_*(p)&=\min\{d\geq2:p\notin\Pd\},
        \label{eq:first-global}\\
  d_{\rm loc}(p)&=\min\{d\geq2:F''_{d,p}(0)>0\}.
        \label{eq:first-local}
\end{align}
The second minimum exists by \cite[Theorem~1.2]{Moments}. The change
of variable from $\cos(2\alpha)$ in that theorem to $t=\alpha-\pi/4$
multiplies the second derivative at the Lorentz cone by $4$, since
the first derivative vanishes there. As $F_{d,p}$ is even, positive
second derivative implies a strict local minimum. Hence
$d_*(p)\leq d_{\rm loc}(p)$. A priori, a circular cone whose half-opening
angle is far from $\pi/4$ could give a counterexample in a smaller
dimension.

\begin{theorem}\label{thm:first}
There exists $\varepsilon>0$ such that, if
$2<p<2+\varepsilon$ or $3-\varepsilon<p<3$, then for every integer
$d\geq2$ the following three statements are equivalent.
\begin{enumerate}
\item[\textup{(a)}] Some nonempty closed convex cone $C\subseteq\R^d$
satisfies $M_p(C)>M_p(\Lambda_d)$.
\item[\textup{(b)}] $F''_{d,p}(0)>0$.
\item[\textup{(c)}] The dimension $d$ is odd and $d\geq d_*(p)$.
\end{enumerate}
In particular, $d_*(p)=d_{\rm loc}(p)$ and this common value is odd.
At the two endpoints we have
\begin{align}
  d_*(p)&\sim\frac{4\pi}{(\log 2)^2}\,\frac{1}{(p-2)^2}
       &&\text{as }p\downarrow2,\label{eq:first-two}\\
  d_*(p)&\sim c_3\,24^{\,2/(3-p)}
       &&\text{as }p\uparrow3,\label{eq:first-three}
\end{align}
where $\gamma$ is Euler's constant, $\zeta(s)=\sum_{k=1}^{\infty}k^{-s}$
for $s>1$, and
\begin{equation}\label{eq:first-constant}
  c_3=\frac{1}{\pi^2}
       \exp\!\left(2-\gamma+2\frac{\zeta'(2)}{\zeta(2)}\right)
       \approx 0.13444536.
\end{equation}
\end{theorem}

The notation $a(p)\sim b(p)$ means that $a(p)/b(p)\to1$. In particular,
\eqref{eq:first-three} specifies the multiplicative constant in the
exponential growth of $d_*(p)$. Why does this require more precision
than~\eqref{eq:upper-transition}? That formula gives
$\log d=2(\log 24)/(3-u_d)+O(1)$. An error of order one in $\log d$
leaves an undetermined factor in $d$. We obtain the refinement
\begin{equation}\label{eq:refined-upper}
  \log d=\frac{2\log 24}{3-u_d}+\log c_3+o(1)
      \qquad(d\to\infty,\ d\text{ odd}).
\end{equation}
To identify the \emph{first} dimension, we must also exclude
counterexamples in every fixed dimension as $p$ approaches either
endpoint. In Lemma~\ref{lem:first-fixed} we show that for each fixed
$d$ there is an $\eta_d>0$ such that $F_{d,p}(0)-F_{d,p}(t)\geq
\eta_dt^2$ for all $|t|\leq\pi/4$ and all $p\in[2,3]$ sufficiently
close to $2$ or $3$. Thus $D=d_*(p)$ tends to infinity at both
endpoints. Comparing the signs of $F''_{d,p}(0)$ in the consecutive
odd dimensions $D-2$ and $D$ gives a common proof
of~\eqref{eq:first-two} and~\eqref{eq:first-three}.

How accurately can we predict the integer $d_*(p)$ itself?
In Theorem~\ref{thm:first-absolute} we give an explicit smooth
function $\Theta:(2,3)\to\R$ such that
\[
 \boxed{\displaystyle
 |d_*(p)-\Theta(p)|\leq1+o(1)
 \qquad\text{as }p\downarrow2\text{ or }p\uparrow3.}
\]
The constant $1$ is optimal among all continuous approximations.
Indeed, a continuous function tending to infinity must pass through
arbitrarily large even integers, whereas $d_*(p)$ is odd near both
endpoints.

\subsection{Absolute central moments as functions of the variance}
\label{subsec:variance}

For a circular cone whose statistical dimension is close to $d/2$,
we can use its variance to specify all its absolute central moments.
To do so, for $0\leq h\leq1/2$ let $\alpha_d(h)\in[\pi/4,\pi/2]$
be the unique angle satisfying
\begin{equation}\label{eq:mean-parameter}
  \delta(K_{\alpha_d(h)})=\frac d2+h.
\end{equation}
Put
\begin{equation}\label{eq:moment-parameter}
  f_{d,p}(h)=M_p(K_{\alpha_d(h)}),\qquad
  v_d(h)=f_{d,2}(h)=\Var(V_{K_{\alpha_d(h)}}).
\end{equation}
By~\eqref{eq:polarity}, the same values are obtained for the circular
cone of statistical dimension $d/2-h$. The variance $v_d(h)$ is
strictly decreasing in $h$ \cite[Theorem~1.6]{Kabluchko}.
Consequently there is a unique function $G_{d,p}$ on the interval
$I_d=[v_d(1/2),v_d(0)]$ such that
\begin{equation}\label{eq:variance-function}
   G_{d,p}\bigl(v_d(h)\bigr)=f_{d,p}(h),\qquad 0\leq h\leq1/2.
\end{equation}
In particular, $G_{d,p}(v_d(0))=M_p(\Lambda_d)$.

\begin{theorem}\label{thm:variance}
For every sufficiently large $d$, the function $v\mapsto G_{d,p}(v)$
on $I_d$ has the properties in the following table, simultaneously
for all $1\leq p\leq3$.
\begin{center}
\normalfont
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}l@{\qquad\qquad}c@{\qquad\qquad}c@{}}
\toprule
Exponent & Even $d$ & Odd $d$ \\
\midrule
$1\leq p<2$ & Strictly concave & Strictly convex \\
$p=2$       & $G_{d,2}(v)=v$  & $G_{d,2}(v)=v$ \\
$2<p\leq3$  & Strictly convex & Strictly concave \\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}

For example, consider three circular cones $C_1,C_2,C_3$ with
$|\delta(C_i)-d/2|\leq1/2$. Suppose their variances are
$v_1<v_2<v_3$ and $v_2=(v_1+v_3)/2$. In the strictly concave cases,
\begin{equation}\label{eq:midpoint-variance}
  M_p(C_2)>\frac{M_p(C_1)+M_p(C_3)}{2}.
\end{equation}
In the strictly convex cases the inequality is reversed.
The restriction to the indicated range of statistical dimensions is
important. It is in this range that we locate all the maximizing cones.

\medskip
\noindent\textit{Why the variance is useful.}
Consider sufficiently large odd $d$ and $2<p<3$. By Theorem~\ref{thm:variance}, the graph
of $G_{d,p}$ is strictly concave. Its maximum is at the right endpoint
$v_d(0)$ if and only if the derivative there from the left is
nonnegative. Even when this derivative is zero, strict concavity
makes $v_d(0)$ the unique maximizer on $I_d$.

To see the connection with~\eqref{eq:first-local}, recall that
$F_{d,p}(t)=M_p(K_{\pi/4+t})$. Near zero,
$F_{d,p}(t)=G_{d,p}(F_{d,2}(t))$ and $F'_{d,2}(0)=0$.
Since $F''_{d,2}(0)<0$ for large $d$, Taylor expansion of the numerator
and denominator gives
\begin{equation}\label{eq:variance-slope}
  G'_{d,p}(v_d(0)-)
    =\lim_{t\to0}\frac{F_{d,p}(t)-F_{d,p}(0)}{F_{d,2}(t)-F_{d,2}(0)}
    =\frac{F''_{d,p}(0)}{F''_{d,2}(0)}.
\end{equation}
Thus, once all maximizers have been located in the interval under
consideration, the sign of a single second derivative decides global
maximality. This explains the equivalence of \textup{(a)} and
\textup{(b)} in Theorem~\ref{thm:first} for large odd $d$.

In the strictly convex cases the maximum on $I_d$ must be at one of
its endpoints. The localization argument excludes $h=1/2$, that is,
the left endpoint $v_d(1/2)$. Only the Lorentz cone remains, up to
orthogonal transformations.

\subsection{Main ideas of the proof and organization of the paper}
\label{subsec:outline}

Why do integers and half-integers play different roles? In
\eqref{eq:moment}, the quantities to which we apply the function
$x\mapsto|x|^p$ are the differences $k-\delta(C)$. At the Lorentz
cone these differences are integers in even dimensions and
half-integers in odd dimensions. A change of the statistical dimension
by $h$ translates all the points of this grid by $-h$. Approximating
the sum by an integral alone would erase the distinction between the
two grids.

\medskip
\noindent\textit{Two contributions to the change of the moment.}
Let $Z$ be a standard normal random variable and put
\[
  m_p=\E|Z|^p=\frac{2^{p/2}\Gamma((p+1)/2)}{\sqrt\pi},
  \qquad b_p=\frac{\sqrt{2\pi}}{2}\,p\,m_p.
\]
We also need the even function of period one given by the absolutely
convergent series
\begin{equation}\label{eq:periodic}
  B_p(x)=-\frac{4\Gamma(p+1)\sin(\pi p/2)}{(2\pi)^{p+1}}
       \sum_{k=1}^\infty\frac{\cos(2\pi kx)}{k^{p+1}}.
\end{equation}
Uniformly for $1\leq p\leq3$ and $0\leq h\leq1/2$, we obtain
\begin{equation}\label{eq:comparison-intro}
\begin{split}
 \sqrt{2\pi n}\,\bigl(f_{d,p}(h)-f_{d,p}(0)\bigr)
   ={}& B_p(d/2+h)-B_p(d/2)\\
      &{}-b_p n^{(p-3)/2}h^2+O(n^{-1}).
\end{split}
\end{equation}
By~\eqref{eq:moment-parameter}, $f_{d,p}(0)=M_p(\Lambda_d)$.

The quadratic term in~\eqref{eq:comparison-intro} favors $h=0$.
Its origin can be seen by approximating the variance by $n-h^2/n$
and the moment by the corresponding normal moment. Indeed,
\[
 \sqrt{2\pi n}\,m_p\bigl((n-h^2/n)^{p/2}-n^{p/2}\bigr)
       =-b_p n^{(p-3)/2}h^2+O(n^{-2})
\]
in the indicated range. The difference of the two values of $B_p$
is the leading correction for replacing a sum by an integral.
It depends on the fractional part of $d/2$, and the sign of its
coefficient in~\eqref{eq:periodic} changes at $p=2$.

For example, increasing $h$ from $0$ to $1/2$ leaves the cosine terms
with even $k$ unchanged and reverses the signs of those with odd $k$.
For $1\leq p<3$ the difference $B_p(d/2+1/2)-B_p(d/2)$ is positive
precisely in the two cases in Theorem~\ref{thm:fixed} in which a polar
pair occurs. For fixed $p$ in these cases, \eqref{eq:fixed-mean-shift}
and~\eqref{eq:comparison-intro} give the leading term of the gain over
the Lorentz cone,
\begin{equation}\label{eq:gain}
 \lim_{d\to\infty}\sqrt{2\pi n}\,
   \bigl(M_p(C_{d,p})-M_p(\Lambda_d)\bigr)
  =\frac{8\Gamma(p+1)|\sin(\pi p/2)|}{(2\pi)^{p+1}}
      \sum_{j=0}^\infty\frac{1}{(2j+1)^{p+1}},
\end{equation}
where the limit is taken through dimensions of the corresponding parity.
For $p=1$ the right-hand side equals $1/4$.

\medskip
\noindent\textit{Why the two scales differ.}
At $p=2$ the periodic term vanishes. For $p$ close to $2$ its size
is of order $|p-2|$ at $h=1/2$, whereas the quadratic term has size
of order $1/\sqrt n$ when $|p-2|=O(1/\sqrt n)$. This gives the scale
in Theorem~\ref{thm:near-two}. At $p=3$ the periodic term does not
vanish. The factor $n^{(p-3)/2}=\exp(-(3-p)\log n/2)$ then explains
the scale in Theorem~\ref{thm:near-three}.

\medskip
\noindent\textit{Why further terms are needed.}
For odd $d$ and $p=1$, the series in~\eqref{eq:periodic} gives
$B_1(1/2+h)-B_1(1/2)=-h^2$. Both displayed contributions on the
right of~\eqref{eq:comparison-intro} are then linear in $h^2$.
Since the variance itself is very close to $n-h^2/n$, these terms
alone cannot explain the strict convexity in Theorem~\ref{thm:variance}.
It is the next term in the expansion that gives the strict inequality.

\medskip
\noindent\textit{The limiting functions.}
For finite $\lambda$ in Theorem~\ref{thm:near-two}, consider either
case in~\eqref{eq:near-two}.
With $j=\mathrm e$ for even $d$ and $j=\mathrm o$ for odd $d$,
\eqref{eq:comparison-intro} gives
\begin{equation}\label{eq:profile-two}
 n\bigl(f_{d,p}(h)-f_{d,p}(0)\bigr)\longrightarrow
 -h^2+\frac{2\lambda}{\sqrt{2\pi}}\int_0^h(h-t)L_j(t)\dd t.
\end{equation}
Indeed, differentiating~\eqref{eq:periodic} with respect to $p$ at $2$
gives a cosine series with coefficients $1/(2\pi^2 k^3)$. Its second
derivative in $x$ on $0<x<1$ is $2\log(2\sin(\pi x))$. The arguments
$x=t$ and $x=1/2+t$, together with the opposite signs of $p-2$, give
the two functions in~\eqref{eq:log-functions}. The derivative of the
limit in~\eqref{eq:profile-two} is $2h(\lambda A_j(h)/\sqrt{2\pi}-1)$
for $0<h<1/2$. This gives the equation~\eqref{eq:inverse-average}
for an interior maximum.

For odd $d$ the calculation at $3$ is particularly simple. We have
$b_3=6$ and $B_3(1/2+h)-B_3(1/2)=h^2/4-h^4/2$.
Thus under the assumptions of Theorem~\ref{thm:near-three} the limit
of the left-hand side of~\eqref{eq:comparison-intro} is
\begin{equation}\label{eq:profile-three}
  \frac{1-24e^{-\lambda/2}}{4}\,h^2-\frac12h^4 .
\end{equation}
As a function of $h^2$ this is a strictly concave polynomial of degree
two. Its maximum over $0\leq h\leq1/2$ is attained at the point
in~\eqref{eq:near-three}.

The convergence in~\eqref{eq:profile-two} for finite $\lambda$ and
in~\eqref{eq:profile-three} for $0\leq\lambda\leq+\infty$ is uniform
for $0\leq h\leq1/2$. In each of these cases, every subsequential
limit of $h_{d,p}$ must maximize the corresponding limiting function.
Since its maximizer is unique, $h_{d,p}$ converges. For $p\to2$ with
$|p-2|\sqrt n\to+\infty$, the normalization in~\eqref{eq:profile-two}
no longer gives a finite limiting function. We treat this case of
Theorem~\ref{thm:near-two} in Subsection~\ref{subsec:location-limits}.

\medskip
\noindent\textit{Organization of the paper.}
Section~2 gives the formulas for circular cones and introduces the
statistical dimension as a parameter. Section~3 studies the difference
between a sum and an integral for absolute powers. Section~4 applies
these estimates to circular cones. In addition to estimates for the
moments, we need estimates for derivatives and for differences between
dimensions $d$ and $d+2$. A bound on the error in the value of the
moment alone would not justify differentiating
\eqref{eq:comparison-intro} or comparing two consecutive odd dimensions.

For exponents in any fixed bounded interval $[1,P]$ and sufficiently
large $d$, Section~5 locates all maximizers in $|\delta(C)-d/2|<1/2$.
Section~6 proves Theorem~\ref{thm:variance}. Section~7 studies the
dependence of the maximizers on the exponent and the dimension.
Section~8 determines their asymptotic locations and proves the
transition results. Section~9 identifies the smallest dimension
admitting a counterexample and proves Theorem~\ref{thm:first}.

\section{Circular cones and their statistical dimensions}
\label{sec:circular-cones}

By~\eqref{eq:fixed-mean}, it suffices to study circular cones. We first
use the half-opening angle to compute the mean and variance of their
intrinsic volume distributions. We then show that, for bounded
exponents, all maximizing angles approach $\pi/4$. To distinguish
between angles very close to $\pi/4$, we shall use the statistical
dimension as our parameter.

\subsection{The intrinsic volumes of circular cones}
\label{subsec:circular-probabilities}

Let $d\geq2$ and let $K_\alpha$ be the cone in~\eqref{eq:circular}.
We retain $n$ from~\eqref{eq:n} and put
\begin{equation}\label{eq:angle-r}
  n=\frac{d-2}{2},\qquad b=\frac d2=n+1,\qquad
  r=-\cos(2\alpha),\qquad \alpha(r)=\frac{\pi}{4}+\frac12\arcsin r.
\end{equation}
As $\alpha$ increases from $0$ to $\pi/2$, the parameter $r$ increases
from $-1$ to $1$. The Lorentz cone corresponds to $r=0$. We have
$\sin^2\alpha=(1+r)/2$ and $\cos^2\alpha=(1-r)/2$.

Put $X_r=V_{K_{\alpha(r)}}-b$. Subtracting $b$ places the possible
values of $X_r$ symmetrically about zero. Its mean is
$\delta(K_{\alpha(r)})-b$, which need not be zero. Write
\begin{equation}\label{eq:shifted-grid}
  \mathcal L_d=
  \begin{cases}
     \Z, & d\text{ even},\\
     \Z+1/2, & d\text{ odd},
  \end{cases}
  \qquad
  q_x(r)=\PP\{X_r=x\}=\upsilon_{b+x}(K_{\alpha(r)})
  \quad(x\in\mathcal L_d,\ |x|\leq b).
\end{equation}
The indices $1,\ldots,d-1$ of the intrinsic volumes correspond to
$|x|\leq n$. For these indices, \cite[Appendix~D, (D.2)]{ALMT} gives
\begin{equation}\label{eq:interior-weights}
 q_x(r)=
 \frac{\Gamma(n+1)(1+r)^{(n+x)/2}(1-r)^{(n-x)/2}}
      {2^{n+1}\Gamma(1+(n+x)/2)\Gamma(1+(n-x)/2)} .
\end{equation}
At $r=\pm1$ we use $0^0=1$.

The probability $q_b(r)=\upsilon_d(K_{\alpha(r)})$ is the fraction
of the surface area of the unit sphere occupied by the cone. The angle
between a uniformly distributed point on the sphere and $e_1$ has
density $c_n\sin^{2n}u$ on $[0,\pi]$. Thus, using polarity for $q_{-b}$,
\begin{align}
  q_b(r)&=Q(r):=c_n\int_0^{\alpha(r)}\sin^{2n}u\dd u,
  \qquad q_{-b}(r)=Q(-r),\label{eq:cap-probabilities}\\
  c_n&=\left(\int_0^\pi\sin^{2n}u\dd u\right)^{-1}
      =\frac{\Gamma(n+1)}{\sqrt\pi\,\Gamma(n+1/2)} .
      \label{eq:cap-normalization}
\end{align}
In particular, $q_x(-r)=q_{-x}(r)$ for every index $x$.

\subsection{The statistical dimension and the variance}
\label{subsec:circular-mean-variance}

All derivatives with respect to $r$ are taken on $(-1,1)$.
Logarithmic differentiation of~\eqref{eq:interior-weights} gives
\begin{equation}\label{eq:weight-derivative}
  (1-r^2)q_x'(r)=(x-nr)q_x(r),\qquad |x|\leq n.
\end{equation}
At $x=b$ the difference between the right- and left-hand sides of
\eqref{eq:weight-derivative} is
\begin{equation}\label{eq:cap-error}
  E(r):=(b-nr)Q(r)-(1-r^2)Q'(r).
\end{equation}
At $x=-b$ the corresponding difference is $-E(-r)$ by reflection.

\begin{lemma}\label{lem:cap-differentiation}
Let $g$ be any real-valued function on $\mathcal L_d\cap[-b,b]$
independent of $r$. Then
\begin{equation}\label{eq:expectation-derivative}
  \E[(X_r-nr)g(X_r)]
  =(1-r^2)\frac{\mathrm d}{\mathrm dr}\E g(X_r)
    +E(r)g(b)-E(-r)g(-b).
\end{equation}
Moreover,
\begin{equation}\label{eq:positive-correction}
  E(r)=\int_{-1}^r\frac{r-u}{1-u}Q'(u)\dd u,
  \qquad 0<E(r)<\frac{1+r}{2}Q(r),\qquad E'(r)>0.
\end{equation}
\end{lemma}

\begin{proof}
Multiply~\eqref{eq:weight-derivative} by $g(x)$, sum over $|x|\leq n$
and add the two endpoint contributions from~\eqref{eq:cap-error}.
This gives~\eqref{eq:expectation-derivative}.

By~\eqref{eq:angle-r} and~\eqref{eq:cap-probabilities},
\begin{equation}\label{eq:cap-q-derivatives}
 Q'(r)=\frac{c_n}{2\sqrt{1-r^2}}\left(\frac{1+r}{2}\right)^n,
 \qquad (1-r^2)Q''(r)=\bigl(n(1-r)+r\bigr)Q'(r).
\end{equation}
Differentiate~\eqref{eq:cap-error} twice, using~\eqref{eq:cap-q-derivatives}
to eliminate $Q''$ at each step. This gives
\begin{equation}\label{eq:cap-e-derivatives}
  E'(r)=(1+r)Q'(r)-nQ(r),\qquad E''(r)=\frac{Q'(r)}{1-r}.
\end{equation}
As $r\downarrow-1$, both $Q(r)$ and $(1+r)Q'(r)$ tend to zero, also
when $n=0$. Hence $E(-1+)=E'(-1+)=0$. Integrating $E''$ twice proves
the integral representation in~\eqref{eq:positive-correction} and
shows that $E'>0$. For $-1<u<r$ the ratio $(r-u)/(1-u)$ lies strictly
between $0$ and $(1+r)/2$. Integrating these bounds proves the
remaining inequalities.
\end{proof}

Put
\begin{equation}\label{eq:shifted-mean}
  H(r):=\E X_r=\delta(K_{\alpha(r)})-b,\qquad
  W(r):=\Var(X_r)=M_2(K_{\alpha(r)}).
\end{equation}
By reflection, $H$ is odd and $W$ is even.

\begin{proposition}\label{prop:mean-variance}
For every $d\geq2$ and $-1<r<1$ we have
\begin{align}
 H(r)&=nr+E(r)-E(-r),\label{eq:mean-identity}\\
 H'(r)&=n+E'(r)+E'(-r)>n,\label{eq:mean-derivative}\\
 W(r)&=(1-r^2)H'(r)+(b-H(r))E(r)+(b+H(r))E(-r).
    \label{eq:variance-identity}
\end{align}
Moreover, in the notation $F_{d,p}(t)=M_p(K_{\pi/4+t})$ of
Subsection~\ref{subsec:smallest}, we have
\begin{equation}\label{eq:strict-variance-curvature}
 F''_{d,2}(0)<0\qquad\text{for every }d\geq2.
\end{equation}
\end{proposition}

\begin{proof}
Take $g(x)=1$ in~\eqref{eq:expectation-derivative} to obtain
\eqref{eq:mean-identity}. Differentiating and using
\eqref{eq:positive-correction} gives~\eqref{eq:mean-derivative}.
For $g(x)=x$ we obtain
\[
  \E X_r^2-nrH(r)=(1-r^2)H'(r)+b\bigl(E(r)+E(-r)\bigr).
\]
Subtract $H(r)(H(r)-nr)$ from both sides and use~\eqref{eq:mean-identity}
to obtain~\eqref{eq:variance-identity}.

To prove~\eqref{eq:strict-variance-curvature}, write
\[
  A=H'(0),\qquad B=2Q'(0)=c_n2^{-n},\qquad
  D=1-2Q(0)=\PP\{|X_0|\leq n\}.
\]
By~\eqref{eq:cap-q-derivatives}--\eqref{eq:cap-e-derivatives},
$E'(0)=B/2-nQ(0)$, $E''(0)=B/2$ and $E'''(0)=(n+1)B/2$.
Consequently $A=nD+B$ and $H'''(0)=(n+1)B$.
For clarity, we rewrite~\eqref{eq:variance-identity} as
\[
 W(r)=(1-r^2)H'(r)+b\bigl(E(r)+E(-r)\bigr)-H(r)(H(r)-nr).
\]
Since $H(0)=0$ and $b=n+1$, two differentiations at zero give
\begin{align*}
 W''(0)&=-2A+H'''(0)+2bE''(0)-2A(A-n)\\
       &=-2\bigl(A(A-n)+n(D-B)\bigr).
\end{align*}
The first term in parentheses is positive by~\eqref{eq:mean-derivative}.
For the second, \eqref{eq:cap-probabilities} gives
\[
 D=c_n\int_{\pi/4}^{3\pi/4}\sin^{2n}u\dd u
     \geq\frac{\pi}{2}c_n2^{-n}=\frac{\pi}{2}B>B.
\]
Thus $W''(0)<0$, including when $n=0$. Finally,
$r=-\cos(2(\pi/4+t))=\sin(2t)$, so
$F''_{d,2}(0)=4W''(0)<0$.
\end{proof}

\subsection{A uniform approximation for absolute central moments}
\label{subsec:uniform-moments}

We first locate the maximizing angles up to an error tending to zero.
For this purpose we need a moment estimate valid over the full range
of angles, including angles tending to $0$ or $\pi/2$. We shall derive
it from a bound on the moment generating function of $X_r$.

\begin{proposition}\label{prop:uniform-moments}
For every $d\geq2$, $-1\leq r\leq1$ and $z\in\R$,
\begin{equation}\label{eq:mgf-comparison}
  \boxed{\displaystyle
  e^{-|z|/2}\leq
    \frac{\E e^{zX_r}}{(\cosh z+r\sinh z)^{(d-1)/2}}
       \leq e^{|z|/2}.}
\end{equation}
Let $Z$ be standard normal and $m_p=\E|Z|^p$. For every fixed $P\geq1$,
\begin{equation}\label{eq:uniform-absolute-moments}
  \lim_{d\to\infty}
  \sup_{\substack{1\leq p\leq P\\0\leq\alpha\leq\pi/2}}
  \left|n^{-p/2}M_p(K_\alpha)-m_p\sin^p(2\alpha)\right|=0 .
\end{equation}
In particular, if $p_d\in[1,P]$ and $K_{\beta_d}$ maximizes $M_{p_d}$
in dimension $d$, then
\begin{equation}\label{eq:first-localization}
  \beta_d\longrightarrow\frac{\pi}{4},\qquad
  \frac{\delta(K_{\beta_d})}{d}\longrightarrow\frac12 .
\end{equation}
\end{proposition}

\begin{proof}
\noindent\textit{The moment generating function.}
For $-1<r<1$, write $r=\tanh a$ and put $\nu=(d-1)/2=n+1/2$.
Since $\mathrm dr/\mathrm da=1-r^2$, the factor on the left of
\eqref{eq:weight-derivative} disappears when we differentiate with
respect to $a$. By~\eqref{eq:weight-derivative} and~\eqref{eq:cap-error},
\begin{equation}\label{eq:log-derivative-a}
 \frac{\mathrm d}{\mathrm da}\log q_x(\tanh a)-x+\nu\tanh a
 =
 \begin{cases}
 r/2, & |x|\leq n,\\
 r/2-E(r)/Q(r), & x=b,\\
 r/2+E(-r)/Q(-r), & x=-b .
 \end{cases}
\end{equation}
The choice of $\nu$ makes all three expressions lie between $-1/2$
and $1/2$, by~\eqref{eq:positive-correction}. Integrate these bounds
from $a$ to $a+z$. Since the derivative of $\log\cosh a$ is $\tanh a$,
we obtain, for either sign of $z$,
\[
 \left|\log\frac{q_x(\tanh(a+z))}{q_x(\tanh a)}
      -zx+\nu\log\frac{\cosh(a+z)}{\cosh a}\right|
 \leq\frac{|z|}{2}.
\]
Put $L=\cosh(a+z)/\cosh a=\cosh z+r\sinh z$. Exponentiation and
rearrangement give
\[
 e^{-|z|/2}q_x(\tanh(a+z))
 \leq \frac{e^{zx}q_x(r)}{L^\nu}
 \leq e^{|z|/2}q_x(\tanh(a+z)).
\]
Summing over $x$ proves~\eqref{eq:mgf-comparison}, since the probabilities
at the new parameter $\tanh(a+z)$ sum to one. Continuity extends
the bounds to $r=\pm1$.

\medskip
\noindent\textit{Centering and passage to the limit.}
For $d\geq3$, put $Y_{d,r}=(X_r-H(r))/\sqrt n$.
Taking logarithms in~\eqref{eq:mgf-comparison}, dividing by $z>0$
and letting $z\downarrow0$ gives
\begin{equation}\label{eq:rough-mean}
   |H(r)-\nu r|\leq1/2 .
\end{equation}
For $u\to0$, uniformly over $-1\leq r\leq1$,
\[
 \log(\cosh u+r\sinh u)=ru+\tfrac12(1-r^2)u^2+O(|u|^3).
\]
Indeed, the argument of the logarithm is at least $e^{-|u|}$, so
the third derivative is bounded on $|u|\leq1$, $|r|\leq1$. Using
$u=z/\sqrt n$ in this expansion and in~\eqref{eq:mgf-comparison},
we obtain, for each fixed $z\in\R$ and uniformly in $r$,
\begin{equation}\label{eq:scaled-log-mgf}
 \begin{aligned}
 \log\E e^{zY_{d,r}}
   &=\frac{z(\nu r-H(r))}{\sqrt n}
      +\frac{\nu}{2n}(1-r^2)z^2+O_z(n^{-1/2})\\
   &=\frac{1-r^2}{2}\,z^2+O_z(n^{-1/2}).
 \end{aligned}
\end{equation}
In the last step we used~\eqref{eq:rough-mean} and $\nu=n+1/2$.

Consider any sequence along which $d\to\infty$, $r\to r_0\in[-1,1]$
and $p\to p_0\in[1,P]$, with $p\in[1,P]$. By the continuity theorem
for moment generating functions, $Y_{d,r}$ converges in distribution to
$\sqrt{1-r_0^2}\,Z$. For $r_0=\pm1$ this limit is the constant zero.
Joint continuity of $(y,p)\mapsto |y|^p$ gives convergence in
distribution of $|Y_{d,r}|^p$ to $(1-r_0^2)^{p_0/2}|Z|^{p_0}$.
The expectations converge as well. Indeed, \eqref{eq:scaled-log-mgf}
at $z=1,-1$ bounds $\E e^{|Y_{d,r}|}$ uniformly, and
$|y|^{2p}\leq 1+|y|^{2P}\leq C_P e^{|y|}$.
Thus $|Y_{d,r}|^p$ has uniformly bounded second moments and is
uniformly integrable.

Since $1-r^2=\sin^2(2\alpha)$ and $p\mapsto m_p$ is continuous,
the difference inside the absolute value in~\eqref{eq:uniform-absolute-moments}
tends to zero along every such sequence. If uniform convergence failed,
we could find a sequence along which the absolute difference stays
bounded away from zero. Compactness of $[-1,1]\times[1,P]$ would
give a subsequence along which $r$ and $p$ both converge, a contradiction.

\medskip
\noindent\textit{The maximizing angles.}
Compare $K_{\beta_d}$ with $K_{\pi/4}$ in~\eqref{eq:uniform-absolute-moments}.
By maximality,
\[
  0\leq m_{p_d}\bigl(1-\sin^{p_d}(2\beta_d)\bigr)=o(1).
\]
The continuous function $p\mapsto m_p$ has a positive minimum on
$[1,P]$. Since $\sin^{p_d}(2\beta_d)\leq\sin(2\beta_d)\leq1$, we
obtain $\sin(2\beta_d)\to1$, hence $\beta_d\to\pi/4$.
Now~\eqref{eq:rough-mean} with $r=-\cos(2\beta_d)\to0$ implies
$H(r)/d\to0$, proving the second assertion of~\eqref{eq:first-localization}.
\end{proof}

\subsection{The statistical dimension as a parameter}
\label{subsec:mean-coordinate}

We now extend~\eqref{eq:mean-parameter} and~\eqref{eq:moment-parameter}
to the full range of statistical dimensions of circular cones. For
$|h|\leq (d-1)/2$, let $\alpha_d(h)$ be the unique angle for which
$\delta(K_{\alpha_d(h)})=d/2+h$. Thus $h$ is signed, whereas the
quantity $h_{d,p}$ in~\eqref{eq:h} is nonnegative. Put
\begin{equation}\label{eq:inverse-parameter}
 r_d(h)=-\cos(2\alpha_d(h)),\qquad
 f_{d,p}(h)=M_p(K_{\alpha_d(h)}),\qquad v_d(h)=f_{d,2}(h).
\end{equation}
By~\eqref{eq:shifted-mean}, $r_d$ is the inverse of $H$ and
$v_d(h)=W(r_d(h))$. The function $r_d$ is odd and $f_{d,p}$ is even.
Since $H(0)=0$ and $H'(r)>n$, we have
\begin{equation}\label{eq:inverse-bound}
   |r_d(h)|\leq |h|/n \qquad(d\geq3).
\end{equation}
For a maximizing angle, \eqref{eq:first-localization} gives $|h|=o(n)$
as long as the exponents stay bounded. Thus it suffices to obtain
precise estimates on intervals $|h|\leq\rho n$ with $0<\rho<1$.

\begin{proposition}\label{prop:parameter-estimates}
Fix $0<\rho<1$. As $d\to\infty$, uniformly for $|h|\leq\rho n$,
\begin{align}
  r_d(h)&=\frac hn+O(e^{-cn}),\label{eq:inverse-exp}\\
  \alpha_d(h)&=\frac{\pi}{4}+\frac12\arcsin\frac hn
                       +O(e^{-cn}),\label{eq:angle-exp}\\
  v_d(h)&=n-\frac{h^2}{n}+O(e^{-cn}).\label{eq:variance-exp}
\end{align}
For every fixed integer $j\geq0$, the $j$th derivative with respect to
$h$ of each of the three remainders is also $O(e^{-cn})$. Here and
below $c$ denotes a positive constant that may depend on $\rho$ and
the orders of differentiation and may decrease from one occurrence
to the next.
\end{proposition}

\begin{proof}
\noindent\textit{The two extreme probabilities.}
For $|r|\leq\rho$, the integrand in~\eqref{eq:cap-probabilities}
is at most $((1+\rho)/2)^n$. Also $c_n=O(\sqrt n)$ by Stirling's
formula. Hence $Q(r)=O(e^{-cn})$. For every fixed $j\geq1$,
differentiating $Q'$ in~\eqref{eq:cap-q-derivatives} another $j-1$
times gives $|Q^{(j)}(r)|\leq C_j n^{j-1/2}((1+\rho)/2)^n$, since
$1+r$ and $1-r^2$ are bounded away from zero. The power of $n$
can be absorbed by decreasing $c$. The same exponential bounds
apply to $Q(-r)$ and, by~\eqref{eq:cap-error}, to $E(r)$ and $E(-r)$.
It follows from~\eqref{eq:mean-identity}--\eqref{eq:variance-identity}
that
\begin{equation}\label{eq:angle-errors}
   H(r)=nr+R(r),\qquad W(r)=n(1-r^2)+S(r),
\end{equation}
where $R,S$ and all their derivatives of any fixed order are
$O(e^{-cn})$ on $[-\rho,\rho]$.

\medskip
\noindent\textit{Inverting the mean.}
By~\eqref{eq:inverse-bound}, $|r_d(h)|\leq\rho$ throughout the
interval in the proposition. Substitution into~\eqref{eq:angle-errors}
gives the exact identity
\begin{equation}\label{eq:inverse-remainder}
  r_d(h)-\frac hn=-\frac1n R(r_d(h)).
\end{equation}
To differentiate the right-hand side we first bound the derivatives
of $r_d$. By~\eqref{eq:mean-derivative},
$0<r_d'(h)=1/H'(r_d(h))\leq1/n$.
For $j\geq2$, differentiating $H(r_d(h))=h$ exactly $j$ times gives
one term $H'(r_d(h))r_d^{(j)}(h)$. Each remaining term contains
a derivative of $H$ of order at least two and only derivatives of
$r_d$ of orders less than $j$. These derivatives of $H$ are
exponentially small by~\eqref{eq:angle-errors}. Induction, dividing
by $H'(r_d(h))\geq n$ at each step, proves that $r_d^{(j)}(h)$ is
exponentially small for every fixed $j\geq2$.

Thus~\eqref{eq:inverse-remainder} proves~\eqref{eq:inverse-exp}
with the stated derivative bounds. To obtain~\eqref{eq:angle-exp},
use $\alpha_d(h)=\alpha(r_d(h))$ and
\[
  \alpha(r_d(h))-\alpha(h/n)
  =\bigl(r_d(h)-h/n\bigr)
    \int_0^1\alpha'\bigl((1-t)h/n+t r_d(h)\bigr)\dd t .
\]
Every derivative of $\alpha$ is bounded on $[-\rho,\rho]$.
Finally, by~\eqref{eq:angle-errors},
\[
  v_d(h)-\left(n-\frac{h^2}{n}\right)
    = S(r_d(h))-n\bigl(r_d(h)-h/n\bigr)\bigl(r_d(h)+h/n\bigr),
\]
which proves~\eqref{eq:variance-exp} with all the required bounds.
\end{proof}

\medskip
\noindent\textit{The change of variance near the Lorentz cone.}
For the proof of Theorem~\ref{thm:variance} we will need to compare
the decrease of the variance with the \emph{square} of the displacement
of the statistical dimension. For $0\leq y\leq1/4$, put
\begin{equation}\label{eq:variance-loss}
   w_d(y)=n\bigl(v_d(0)-v_d(\sqrt y)\bigr).
\end{equation}
For every fixed integer $j\geq0$,
\begin{equation}\label{eq:variance-loss-estimate}
  \sup_{0\leq y\leq1/4}
   \left|\frac{\mathrm d^j}{\mathrm dy^j}\bigl(w_d(y)-y\bigr)\right|
     =O(e^{-cn}).
\end{equation}
The point requiring care is $y=0$. If $U$ is smooth and even on
$[-1/2,1/2]$, then $U'(0)=0$ and
\begin{equation}\label{eq:even-composition}
  \frac{\mathrm d}{\mathrm dy}U(\sqrt y)
   =\frac{U'(\sqrt y)}{2\sqrt y}
   =\frac12\int_0^1 U''(t\sqrt y)\dd t
   \qquad (y>0).
\end{equation}
The integral extends continuously to $y=0$. Iterating the identity
with the even functions $h\mapsto U''(th)$ shows that the $j$th
derivative of $U(\sqrt y)$ is bounded by
$2^{-j}\sup_{|h|\leq1/2}|U^{(2j)}(h)|$, including at zero by
right differentiation. Apply this to
$U(h)=v_d(h)-n+h^2/n$. Since $w_d(y)-y=n(U(0)-U(\sqrt y))$,
Proposition~\ref{prop:parameter-estimates} proves~\eqref{eq:variance-loss-estimate}.
In particular, $w_d(0)=0$ and $w_d'(y)=1+O(e^{-cn})$, so that
$w_d(y)=y(1+O(e^{-cn}))$ even for arbitrarily small positive $y$.

\medskip
\noindent\textit{The sum representing the absolute central moment.}
For $d\geq3$, $|x|\leq n$ and $|h|<n$, define
\begin{equation}\label{eq:weights-h}
 a_n(x,h)=
 \frac{\Gamma(n+1)(1+h/n)^{(n+x)/2}(1-h/n)^{(n-x)/2}}
      {2^{n+1}\Gamma(1+(n+x)/2)\Gamma(1+(n-x)/2)} .
\end{equation}
This formula makes sense for real $x$. At the points $x\in\mathcal L_d$
it gives precisely $q_x(h/n)$. We claim that for every fixed $P\geq1$
and $0<\rho<1$, uniformly for $1\leq p\leq P$ and $|h|\leq\rho n$,
\begin{equation}\label{eq:moment-sum}
  \boxed{\displaystyle
  f_{d,p}(h)=\sum_{\substack{x\in\mathcal L_d\\|x|\leq n}}
         a_n(x,h)|x-h|^p+O(e^{-cn}).}
\end{equation}
The centering in $|x-h|^p$ is exact. Indeed, the mean of $X_{r_d(h)}$
equals $h$. We approximate only the probabilities in the identity
\begin{equation}\label{eq:exact-sum}
  f_{d,p}(h)=\sum_{\substack{x\in\mathcal L_d\\|x|\leq b}}
          q_x(r_d(h))|x-h|^p .
\end{equation}

For later use we prove a bound for the individual coefficients. For
$x\in\mathcal L_d$, $|x|\leq n$, write
$\varepsilon_{n,x}(h)=q_x(r_d(h))-a_n(x,h)$. For every fixed
integer $j\geq0$,
\begin{equation}\label{eq:weight-derivative-errors}
  \left|\frac{\mathrm d^j}{\mathrm dh^j}\varepsilon_{n,x}(h)\right|
      \leq C_j e^{-cn}a_n(x,h)
      \qquad (|x|\leq n,\ |h|\leq\rho n).
\end{equation}
To see this, integrate the logarithmic derivative
in~\eqref{eq:weight-derivative}. With $u_t=(1-t)h/n+t r_d(h)$,
\begin{equation}\label{eq:log-weight-ratio}
 \log\frac{q_x(r_d(h))}{a_n(x,h)}
    =\bigl(r_d(h)-h/n\bigr)\int_0^1
       \frac{x-nu_t}{1-u_t^2}\dd t.
\end{equation}
The integral and each of its fixed-order derivatives in $h$ are
$O(n)$, since $|u_t|\leq\rho$ and the derivatives of $u_t$ are
bounded uniformly in $t$. By~\eqref{eq:inverse-exp}, the logarithm
and its derivatives are exponentially small. Exponentiating gives
the same bounds for $q_x(r_d(h))/a_n(x,h)-1$. Also,
\[
   \frac{\partial}{\partial h}\log a_n(x,h)
       =\frac{x-h}{n(1-h^2/n^2)} .
\]
This expression and its derivatives in $h$ are uniformly bounded, so
$|\partial_h^j a_n(x,h)|\leq C_j a_n(x,h)$. The product rule now
proves~\eqref{eq:weight-derivative-errors}.

The two omitted probabilities $Q(\pm r_d(h))$ and their derivatives
are exponentially small by the proof of
Proposition~\ref{prop:parameter-estimates}. Since the sum of
$a_n(x,h)=q_x(h/n)$ over the interior indices is at most one
and $|x-h|^p\leq d^P$ in~\eqref{eq:exact-sum}, the estimate
\eqref{eq:weight-derivative-errors} with $j=0$ proves~\eqref{eq:moment-sum}.

We bound derivatives of the \emph{coefficients} because $|x-h|^p$
need not be smooth at $h=x$. Take $d$ large enough that $1/2\leq\rho n$.
For $|h|\leq1/2$ the only indices at which this can occur form the set
\[
 J_d=\mathcal L_d\cap[-1/2,1/2]=
 \begin{cases}
 \{0\}, & d\text{ even},\\
 \{-1/2,1/2\}, & d\text{ odd}.
 \end{cases}
\]
On this interval the remainder in~\eqref{eq:moment-sum} can be written
as
\begin{equation}\label{eq:moment-error-decomposition}
  \sum_{x\in J_d}\varepsilon_{n,x}(h)|x-h|^p+R_{d,p}(h),
  \qquad
  \partial_h^j\partial_p^k R_{d,p}(h)=O(e^{-cn})
\end{equation}
for all fixed nonnegative integers $j,k$, uniformly for $1\leq p\leq P$.
Indeed, for the remaining indices $1/2\leq|x-h|\leq d$, so the
derivatives of $|x-h|^p$ grow at most polynomially in $d$.
The bounds on the coefficients therefore give~\eqref{eq:moment-error-decomposition}.

In even dimensions the coefficient of $|h|^p$ in
\eqref{eq:moment-error-decomposition} has an additional property.
The probability $q_0(r)=\PP\{X_r=0\}$ is even in $r$, and $r_d$ is
odd with $r_d(0)=0$. Thus $\varepsilon_{n,0}$ is even and vanishes
at zero. Taylor's formula with integral remainder gives
\begin{equation}\label{eq:central-weight-cancellation}
 \varepsilon_{n,0}(h)|h|^p
 =|h|^{p+2}\int_0^1(1-t)\varepsilon_{n,0}''(th)\dd t .
\end{equation}
By~\eqref{eq:weight-derivative-errors}, the integral and each of its
derivatives of fixed order in $h$ are $O(e^{-cn})$ on $|h|\leq1/2$.

We have thus isolated the factors that may fail to be smooth in $h$.
In Section~3 we study how such factors affect the difference between
a sum and an integral.

\section{The difference between a sum and an integral for absolute powers}
\label{sec:sum-integral}

\subsection{A formula for the difference between a sum and an integral}
\label{subsec:sum-formula}

In~\eqref{eq:moment-sum} put $u=x-h$. Since $x$ runs over points
of $\Z-d/2$, the new variable $u$ runs over points of $\Z-a$ with
$a=d/2+h$. Replacing a sum over $\Z-a$ by an integral over $\R$
loses all information about the fractional part of $a$. We shall
compute the first terms of the resulting error and see how they
depend on $a$.

For a smooth function $g\colon\R\to\R$ with compact support, define
\begin{equation}\label{eq:sum-integral-difference}
 \mathcal D_p(g,a)=
 \sum_{m\in\Z}|m-a|^p g(m-a)-\int_{\R}|u|^p g(u)\dd u,
 \qquad p>0,\quad a\in\R .
\end{equation}
This is a periodic function of $a$ with period one. Recall from
\eqref{eq:periodic} that
\begin{equation}\label{eq:periodic-recalled}
 B_p(a)=-\frac{4\Gamma(p+1)\sin(\pi p/2)}{(2\pi)^{p+1}}
       \sum_{m=1}^\infty\frac{\cos(2\pi ma)}{m^{p+1}} .
\end{equation}
A prime on $B_p$ denotes differentiation in its argument.

\begin{theorem}\label{thm:sum-integral}
Fix $P\geq3$ and an integer $N>P+5$. Let $g$ be as
in~\eqref{eq:sum-integral-difference} and write
\begin{equation}\label{eq:weight-approximation}
   g(u)=c_0+c_1u+c_2u^2+r(u).
\end{equation}
Suppose that, for some $M\geq0$,
\begin{equation}\label{eq:residual-bounds}
   |r^{(j)}(u)|\leq M(1+|u|)^{4-j}
       \qquad (u\in\R,\ 0\leq j\leq N).
\end{equation}
Then, for $1\leq p\leq P$,
\begin{equation}\label{eq:sum-integral-formula}
 \boxed{\displaystyle
 \mathcal D_p(g,a)=c_0B_p(a)-\frac{c_1}{p+2}B_{p+2}'(a)
       +c_2B_{p+2}(a)+\mathcal R_p(r,a).}
\end{equation}
The remainder $\mathcal R_p(r,a)$ is linear in $r$ and periodic in
$a$ with period one. For $I=[-1/2,1/2]$ or $I=[0,1]$ and $a\in I$,
\begin{equation}\label{eq:sum-integral-remainder}
 \mathcal R_p(r,a)=
 \sum_{m\in I\cap\Z}|m-a|^p r(m-a)+R_{p,I}(r,a),
\end{equation}
where $R_{p,I}$ is linear in $r$ and satisfies
\begin{equation}\label{eq:sum-integral-derivatives}
 \sup_{\substack{a\in I\\1\leq p\leq P}}
 \left|\partial_a^j\partial_p^k R_{p,I}(r,a)\right|
 \leq C M
 \qquad (0\leq j\leq4,\ 0\leq k\leq2).
\end{equation}
The constant $C$ depends only on $P$ and $N$.
\end{theorem}

For $|h|\leq1/2$ we may take $a=h$ in even dimensions and $a=1/2+h$
in odd dimensions. With these choices the sum in~\eqref{eq:sum-integral-remainder}
is
\[
 \begin{cases}
 |h|^p r(-h), & d\text{ even},\\
 (1/2+h)^p r(-1/2-h)+(1/2-h)^p r(1/2-h), & d\text{ odd}.
 \end{cases}
\]
In the original variable $x$ these terms correspond to $x=0$ and
$x=\pm1/2$, respectively, as in~\eqref{eq:moment-error-decomposition}.
The full remainder is $O(M)$, but its fourth derivative in $a$
need not exist at integers. This is why we separate the terms
displayed above before estimating derivatives.

In Section~4 the choice of $c_0,c_1,c_2$ will give
$M=C(1+h^2)/n^2$ by~\eqref{eq:weight-norm-difference}. Thus
$M=O(n^{-2})$ for bounded $h$. The power $4$ in~\eqref{eq:residual-bounds}
allows a term of order $u^4/n^2$ in $r(u)$. Varying $h$ changes
both the shift $a$ and the weight $g$.
The derivatives in~\eqref{eq:sum-integral-derivatives} act on the
shift alone. We can estimate the effect of differentiating the
weight by applying the theorem to its derivatives. Similarly,
in passing from $d$ to $d+2$ the shift changes by one. By
periodicity and linearity we can apply~\eqref{eq:sum-integral-derivatives}
directly to the difference of the two functions $r$.

\subsection{Proof of the formula and estimates for the remainder}
\label{subsec:proof-sum-formula}

We first give an estimate for smooth functions. We shall apply it
to the part of the integrand supported away from zero.

\begin{lemma}\label{lem:periodic-mean-zero}
Let $N\geq1$ be an integer. Let $F\colon\R\to\R$ be $N$ times
continuously differentiable and suppose that $F,F',\ldots,F^{(N)}$
decrease faster than every negative power of $|u|$ at infinity. Put
\[
 D_F(a)=\sum_{m\in\Z}F(m-a)-\int_{\R}F(u)\dd u .
\]
For integers $0\leq j<N$,
\begin{equation}\label{eq:mean-zero-estimate}
 \sup_{a\in\R}|D_F^{(j)}(a)|
 \leq\int_{\R}|F^{(N)}(u)|\dd u .
\end{equation}
\end{lemma}

\begin{proof}
Integrating the sum over $0\leq a\leq1$ gives the integral of $F$
over $\R$, since the intervals $[m-1,m]$ cover $\R$ with disjoint
interiors. Thus $D_F$ has mean zero over a period. By periodicity
the same is true of each derivative. Termwise differentiation is
justified by uniform convergence on $[0,1]$.

A continuously differentiable real function $f$ of mean zero on
$[0,1]$ vanishes somewhere on this interval. Hence
$\sup_{[0,1]}|f|\leq\int_0^1|f'(a)|\dd a$. Applying this successively
to $D_F^{(j)},\ldots,D_F^{(N-1)}$ gives
\[
 \sup_{a\in\R}|D_F^{(j)}(a)|
 \leq\int_0^1|D_F^{(N)}(a)|\dd a
 \leq\sum_{m\in\Z}\int_0^1|F^{(N)}(m-a)|\dd a
 =\int_{\R}|F^{(N)}(u)|\dd u .\qedhere
\]
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sum-integral}]
\noindent\textit{Making the separate sums and integrals finite.}
We want to substitute~\eqref{eq:weight-approximation}
into~\eqref{eq:sum-integral-difference} and treat the four terms
separately. For example, for the constant function $1$ both the
sum and the integral would be infinite. We therefore introduce,
for $\varepsilon>0$,
\begin{equation}\label{eq:damped-difference}
 \begin{split}
 \mathcal D_p^\varepsilon(v,a)
 ={}&\sum_{m\in\Z}|m-a|^p v(m-a)e^{-\varepsilon|m-a|}\\
 &-\int_{\R}|u|^p v(u)e^{-\varepsilon|u|}\dd u .
 \end{split}
\end{equation}
We will show that the \emph{difference} has a limit as
$\varepsilon\downarrow0$ for every smooth $v$ satisfying
\eqref{eq:residual-bounds} in place of $r$. This includes the
functions $1,u,u^2$ and $r$. For compactly supported $g$ the limit
is clearly~\eqref{eq:sum-integral-difference}.

\medskip
\noindent\textit{Removing the terms that can fail to be smooth.}
Choose a smooth function $\chi$ equal to one for $|u|\leq1/4$ and
zero for $|u|\geq1/3$. Put
\[
 F_{\varepsilon,p}(u)
   =(1-\chi(u))|u|^p v(u)e^{-\varepsilon|u|}.
\]
For $a\in I$ and $m\in\Z\setminus I$ we have $|m-a|\geq1/2$.
Consequently,
\begin{equation}\label{eq:remove-grid-terms}
 \begin{aligned}
 &\mathcal D_p^\varepsilon(v,a)
   -\sum_{m\in I\cap\Z}|m-a|^p v(m-a)e^{-\varepsilon|m-a|}\\
 &\quad=D_{F_{\varepsilon,p}}(a)
   -\sum_{m\in I\cap\Z}F_{\varepsilon,p}(m-a)
   -\int_{\R}\chi(u)|u|^p v(u)e^{-\varepsilon|u|}\dd u .
 \end{aligned}
\end{equation}
To obtain this identity, observe that every nonzero summand
containing $\chi(m-a)$ has $m\in I\cap\Z$. Subtracting the full
summands for these $m$ leaves the negative sum of their
$F_{\varepsilon,p}$ parts on the right.

The finite sum on the right is smooth even at $a=m$, because
$F_{\varepsilon,p}$ vanishes near zero. In the last integral,
differentiating $k$ times in $p$ introduces the factor
$(\log|u|)^k$, which is integrable near zero. Thus both terms
converge as $\varepsilon\downarrow0$, together with the derivatives
in~\eqref{eq:sum-integral-derivatives}, uniformly on $I\times[1,P]$.
Their limits and these derivatives are bounded by $CM$.

\medskip
\noindent\textit{Estimating the remaining difference.}
For $0\leq k\leq2$, we claim that
\begin{equation}\label{eq:tail-domination}
 \left|\partial_u^N\partial_p^k F_{\varepsilon,p}(u)\right|
 \leq CM(1+|u|)^{P+4-N}\bigl(1+\log^2(2+|u|)\bigr)
\end{equation}
for $1\leq p\leq P$ and $0<\varepsilon\leq1$. On $|u|\leq1$
this follows from the choice of $\chi$. On $|u|\geq1$ each
differentiation of $|u|^p(\log|u|)^k$ lowers the power of $|u|$
by one and does not increase the degree in $\log|u|$. The $\ell$th derivative of the exponential has absolute value
$\varepsilon^\ell e^{-\varepsilon|u|}\leq C_\ell|u|^{-\ell}$.
Together with~\eqref{eq:residual-bounds} for $v$, the product
rule gives~\eqref{eq:tail-domination}.

Since $P+4-N<-1$, the right-hand side of~\eqref{eq:tail-domination}
is integrable. For each fixed $u$ the derivatives on the left
converge uniformly in $p$. By dominated convergence,
\[
 \int_{\R}\sup_{1\leq p\leq P}
 \left|\partial_u^N\partial_p^k
     (F_{\varepsilon,p}-F_{\varepsilon',p})(u)\right|\dd u
 \longrightarrow0
 \qquad(\varepsilon,\varepsilon'\downarrow0).
\]
Apply~\eqref{eq:mean-zero-estimate} to
$\partial_p^k(F_{\varepsilon,p}-F_{\varepsilon',p})$.
Thus $D_{F_{\varepsilon,p}}$ and its derivatives
in~\eqref{eq:sum-integral-derivatives} converge uniformly.
Applying~\eqref{eq:mean-zero-estimate} to $\partial_p^k F_{\varepsilon,p}$
itself bounds the limits by $CM$. For fixed $\varepsilon>0$,
exponential decay and the cutoff near zero justify differentiation
under the sum and integral.

Denote the limit of the right-hand side
of~\eqref{eq:remove-grid-terms} by $R_{p,I}(v,a)$. It is linear
in $v$ and satisfies~\eqref{eq:sum-integral-derivatives}. Adding
back the finite sum on the left gives
\begin{equation}\label{eq:limit-difference}
 \lim_{\varepsilon\downarrow0}\mathcal D_p^\varepsilon(v,a)
 =\sum_{m\in I\cap\Z}|m-a|^p v(m-a)+R_{p,I}(v,a).
\end{equation}
The convergence in~\eqref{eq:limit-difference} is uniform on
$I\times[1,P]$. Away from integer $a$ the derivatives also
converge uniformly on compact subintervals. More generally, on an
exponent interval $[p_0,P]$ with $0<p_0<P$ the same argument
works for $\partial_a^j\partial_p^k$ whenever $N>\max\{j,P+5\}$.
For any fixed $k$, replacing the square of the logarithm in
\eqref{eq:tail-domination} by its $k$th power preserves integrability.

\medskip
\noindent\textit{The constant, linear and quadratic terms.}
The mean of $\mathcal D_p^\varepsilon(1,a)$ over a period is zero.
For $k\in\Z\setminus\{0\}$, substitute $u=m-a$ to obtain
\begin{align*}
 \int_0^1\mathcal D_p^\varepsilon(1,a)e^{-2\pi i k a}\dd a
 &=\int_{\R}|u|^p e^{-\varepsilon|u|}e^{2\pi i k u}\dd u\\
 &=2\Gamma(p+1)\operatorname{Re}
       \bigl[(\varepsilon-2\pi i k)^{-p-1}\bigr].
\end{align*}
Indeed, $\int_0^\infty u^p e^{-zu}\dd u=\Gamma(p+1)z^{-p-1}$
for $z>0$ by substitution, and hence for $\operatorname{Re}z>0$
by analytic continuation, with $-\pi/2<\arg z<\pi/2$.
Apply this at $z=\varepsilon-2\pi i k$ and take twice the real
part. As $\varepsilon\downarrow0$, the coefficient tends to
\[
  \frac{2\Gamma(p+1)}{(2\pi|k|)^{p+1}}\cos\frac{\pi(p+1)}2
  =-\frac{2\Gamma(p+1)\sin(\pi p/2)}{(2\pi|k|)^{p+1}} .
\]
By uniform convergence the limit has these Fourier coefficients.
Pairing $k$ and $-k$ gives~\eqref{eq:periodic-recalled}. By
uniqueness of the Fourier coefficients of a continuous periodic
function,
\begin{equation}\label{eq:constant-difference}
 \lim_{\varepsilon\downarrow0}\mathcal D_p^\varepsilon(1,a)=B_p(a).
\end{equation}

Write $\iota(u)=u$. For $v=1,\iota$ we may use~\eqref{eq:limit-difference}
up to exponent $P+2$, since these functions satisfy~\eqref{eq:residual-bounds}
for every $N$. Taking $N>P+7$ for these two functions gives
$\mathcal D_p^\varepsilon(\iota^2,a)=
\mathcal D_{p+2}^\varepsilon(1,a)\to B_{p+2}(a)$.
For the linear term, differentiate~\eqref{eq:damped-difference} in $a$.
Since $\mathrm d(m-a)/\mathrm da=-1$ and the integrals with
$v=\iota$ vanish by oddness, we get
\[
 \frac{\partial}{\partial a}\mathcal D_{p+2}^\varepsilon(1,a)
 =-(p+2)\mathcal D_p^\varepsilon(\iota,a)
   +\varepsilon\mathcal D_{p+1}^\varepsilon(\iota,a).
\]
Both differences on the right converge uniformly, so the last
term tends to zero and we may differentiate the limit
in~\eqref{eq:constant-difference} for exponent $p+2$. Hence
$\mathcal D_p^\varepsilon(\iota,a)\to-B_{p+2}'(a)/(p+2)$.
Now apply linearity to~\eqref{eq:weight-approximation} and
use~\eqref{eq:limit-difference} for $v=r$.
\end{proof}

\subsection{Properties of the periodic function \texorpdfstring{$B_p$}{Bp}}
\label{subsec:periodic-properties}

By~\eqref{eq:periodic-recalled}, $B_p$ is even, has period one
and has integral zero over $[0,1]$. In particular,
$B_p(1/2+x)=B_p(1/2-x)$. For higher derivatives it is useful to
have a second description of $B_p$, since differentiating its
Fourier series repeatedly can give a divergent series.

\begin{proposition}\label{prop:local-periodic}
For $p>0$ and $|x|\leq1/2$ we have
\begin{equation}\label{eq:local-periodic}
 B_p(x)=|x|^p+S_p(x),
\end{equation}
where $S_p(x)$ is even in $x$ and smooth jointly in $p$ and $x$.
In particular, $B_p(x)$ is smooth for $x\notin\Z$. For
$1\leq p\leq3$ and $0<x\leq1/2$,
\begin{equation}\label{eq:periodic-slope}
 \boxed{\displaystyle
 \frac{B_p'(x)}{px}=x^{p-2}-1+(p-2)C(p,x),}
\end{equation}
where $C$ extends to a smooth function on $[1,3]\times[-1/2,1/2]$
which is even in $x$.
\end{proposition}

\begin{proof}
Take $v=1$ and $I=[-1/2,1/2]$ in~\eqref{eq:limit-difference}.
By~\eqref{eq:constant-difference} the only term to remove from
$B_p(x)$ is $|x|^p$. The proof of~\eqref{eq:limit-difference}
applies with arbitrarily many derivatives because $v=1$ satisfies
\eqref{eq:residual-bounds} for every $N$. It also applies on a
slightly larger interval in $x$, since the terms with $m\ne0$
still have $|m-x|>1/3$ there. This proves~\eqref{eq:local-periodic}
with the stated smoothness.

By evenness, $S_p'(0)=0$. Hence for $x>0$,
\[
 \frac{B_p'(x)}{px}=x^{p-2}-1+U(p,x),\qquad
 U(p,x)=1+\frac1p\int_0^1 S_p''(tx)\dd t .
\]
By~\eqref{eq:periodic-recalled}, $B_2=0$, so $S_2(x)=-x^2$ and
$U(2,x)=0$. Integrating the derivative of $U$ in its first variable
gives~\eqref{eq:periodic-slope} with
\[
 C(p,x)=\int_0^1(\partial_p U)(2+t(p-2),x)\dd t .\qedhere
\]
\end{proof}

Only the term $x^{p-2}$ in~\eqref{eq:periodic-slope} can have
unbounded derivatives in $p$ as $x\downarrow0$. We will use this
in Section~7 with $x=1/2-h$ when the maximizing displacement in
odd dimensions is close to $1/2$.

\medskip
\noindent\textit{The exponents $1$, $2$ and $3$.}
For $p>0$, differentiating~\eqref{eq:periodic-recalled} with exponent
$p+2$ twice gives an absolutely convergent series and yields
\begin{equation}\label{eq:periodic-recurrence}
 B_{p+2}''(x)=(p+2)(p+1)B_p(x).
\end{equation}
For $0\leq x\leq1$ we have
\begin{equation}\label{eq:periodic-special}
 B_1(x)=x(1-x)-\frac16,\qquad
 B_2(x)=0,\qquad
 B_3(x)=\frac1{60}-\frac12 x^2(1-x)^2 .
\end{equation}
Indeed, the proposed polynomial for $B_1$ has integral zero on
$[0,1]$. Two integrations by parts give its Fourier coefficients
$-1/(2\pi^2 k^2)$ for $k\ne0$, in agreement
with~\eqref{eq:periodic-recalled}. The polynomial for $B_3$ has
second derivative $6B_1$ on $(0,1)$, takes equal values at the
endpoints and has integral zero. By~\eqref{eq:periodic-recurrence}
the difference from $B_3$ is affine, so these last two properties
force it to vanish. In particular, for $|h|\leq1/2$,
\begin{equation}\label{eq:periodic-midpoint}
 \begin{aligned}
 B_1(1/2+h)-B_1(1/2)&=-h^2,\\
 B_3(1/2+h)-B_3(1/2)&=\frac{h^2}{4}-\frac{h^4}{2}.
 \end{aligned}
\end{equation}

\medskip
\noindent\textit{Differentiation in the exponent at $2$.}
The series in~\eqref{eq:periodic-recalled} and its derivative in
$p$ converge absolutely and uniformly for $x\in\R$ and $p$ in
a compact subinterval of $(0,\infty)$. Since $\sin(\pi p/2)$
vanishes at $2$, only its derivative contributes, giving
\begin{equation}\label{eq:periodic-p-derivative}
 \left.\frac{\partial}{\partial p}B_p(x)\right|_{p=2}
 =\frac{1}{2\pi^2}\sum_{k=1}^\infty\frac{\cos(2\pi kx)}{k^3}.
\end{equation}
The first derivative in $x$ of the series converges absolutely.
The second converges uniformly on compact subintervals of $(0,1)$
by Dirichlet's test, since the partial sums of $\cos(2\pi kx)$
are uniformly bounded there. Thus for $0<x<1$,
\begin{equation}\label{eq:periodic-log}
 \left.\frac{\partial}{\partial p}B_p''(x)\right|_{p=2}
 =-2\sum_{k=1}^\infty\frac{\cos(2\pi kx)}{k}
 =2\log(2\sin(\pi x)).
\end{equation}
For the last equality take real parts in
$-\sum_{k\geq1}z^k/k=\log(1-z)$ with $z=s e^{2\pi i x}$ and let
$s\uparrow1$. Abel's theorem applies by convergence at $s=1$.
By periodicity, the formula for $x\notin\Z$ is $2\log(2|\sin(\pi x)|)$.
At $x=d/2+t$ with $0<t<1/2$ this gives $-2L_{\rm e}(t)$ for even
$d$ and $2L_{\rm o}(t)$ for odd $d$, by~\eqref{eq:log-functions}.

\subsection{Convexity and concavity as functions of the squared displacement}
\label{subsec:periodic-curvature}

According to~\eqref{eq:variance-loss}--\eqref{eq:variance-loss-estimate},
the decrease of the variance, multiplied by $n$, is very close to
$y=h^2$. We therefore consider the two functions
\begin{equation}\label{eq:two-periodic-functions}
 \Phi_p^{\rm e}(y)=B_p(\sqrt y),\qquad
 \Phi_p^{\rm o}(y)=B_p(1/2+\sqrt y),
 \qquad 0\leq y\leq1/4 .
\end{equation}
The superscripts refer to even and odd dimensions. We write
$A\asymp B$ for nonnegative quantities if $cB\leq A\leq CB$
for some positive constants $c,C$ independent of the parameters
in the indicated ranges.

\begin{proposition}\label{prop:periodic-curvature}
On $[0,1/4]$ the functions in~\eqref{eq:two-periodic-functions}
have the following properties.
\begin{center}
\normalfont
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}l@{\qquad\qquad}c@{\qquad\qquad}c@{}}
\toprule
Exponent & $\Phi_p^{\rm e}$ & $\Phi_p^{\rm o}$\\
\midrule
$p=1$      & Strictly concave & Affine\\
$1<p<2$    & Strictly concave & Strictly convex\\
$p=2$      & Identically zero & Identically zero\\
$2<p\leq3$ & Strictly convex  & Strictly concave\\
\bottomrule
\end{tabular}
\end{center}
More precisely, uniformly for $1\leq p\leq3$ and $0<h<1/2$,
\begin{align}
 \left|(\Phi_p^{\rm e})''(h^2)\right|
 &\asymp |p-2|h^{p-4},\label{eq:periodic-even-curvature}\\
 \left|(\Phi_p^{\rm o})''(h^2)\right|
 &\asymp (p-1)|p-2|
 \left(1+\int_{1/2-h}^{1/2}u^{p-3}\dd u\right).
 \label{eq:periodic-odd-curvature}
\end{align}
Both second derivatives are taken with respect to $y$.
\end{proposition}

For the proof we need the sign and size of $B_p'''(x)$ for
$0<x<1/2$. We obtain both from a series of positive terms.

\begin{lemma}\label{lem:positive-series}
For $0<x<1/2$ and $0<q\leq2$, put
\begin{equation}\label{eq:positive-series}
 T_q(x)=\sum_{m=0}^\infty
 \left(\frac1{(m+x)^q}-\frac1{(m+1-x)^q}\right).
\end{equation}
Define $T_0(x)=1-2x$. Then
\begin{align}
 B_p'''(x)&=p(p-1)(p-2)T_{3-p}(x)
           &&(1\leq p\leq3),\label{eq:periodic-third}\\
 (1-2x)x^{-q}&\leq T_q(x)\leq5(1-2x)x^{-q}
           &&(0\leq q\leq2).\label{eq:positive-series-bounds}
\end{align}
\end{lemma}

\begin{proof}
\noindent\textit{Computing the third derivative.}
For $1\leq p<3$ we first compute the \emph{fourth} derivative.
This choice makes the resulting series absolutely convergent.
By~\eqref{eq:constant-difference} and the convergence of derivatives
proved after~\eqref{eq:limit-difference}, we can differentiate
$\mathcal D_p^\varepsilon(1,x)$ four times and pass to the limit
on compact subintervals of $(0,1)$. The integral
in~\eqref{eq:damped-difference} is independent of $x$.
For the summands, the product rule gives
\[
 \left|\frac{\mathrm d^4}{\mathrm du^4}
       \bigl(|u|^p e^{-\varepsilon|u|}\bigr)\right|
 \leq C_p |u|^{p-4}\qquad(u\ne0),
\]
since $(\varepsilon|u|)^j e^{-\varepsilon|u|}$ is bounded for
$0\leq j\leq4$. As $p-4<-1$, dominated convergence gives
\begin{equation}\label{eq:periodic-fourth}
 B_p^{(4)}(x)=p(p-1)(p-2)(p-3)
                 \sum_{m\in\Z}|m-x|^{p-4},\qquad 0<x<1 .
\end{equation}

Symmetry gives $B_p'''(1/2)=0$. Integrate~\eqref{eq:periodic-fourth}
from $x$ to $1/2$, pairing the indices $-m$ and $m+1$ for each
$m\geq0$. The two integrals join to give
\[
 \int_x^{1/2}\bigl((m+t)^{p-4}+(m+1-t)^{p-4}\bigr)\dd t
 =\int_{m+x}^{m+1-x}u^{p-4}\dd u .
\]
Multiplying by $3-p$ gives the $m$th summand
of~\eqref{eq:positive-series} with $q=3-p$.
This proves~\eqref{eq:periodic-third} for $p<3$. At $p=3$ we use
\eqref{eq:periodic-special} directly, obtaining
$B_3'''(x)=6(1-2x)$. This explains the separate definition of $T_0$.

\medskip
\noindent\textit{Bounding the series.}
For $q>0$ the $m$th summand of~\eqref{eq:positive-series} is
\[
 \int_{m+x}^{m+1-x}q u^{-q-1}\dd u .
\]
The integrand is decreasing. Its average over this initial part of
$[m+x,m+1+x]$ is at least its average over the full interval.
Thus the summand is at least $1-2x$ times the integral over the
full interval. Summing gives the lower bound in
\eqref{eq:positive-series-bounds}.

For the upper bound, the term with $m=0$ satisfies
\[
 x^{-q}\left(1-\left(\frac{x}{1-x}\right)^q\right)
 \leq x^{-q}\left(1-\left(\frac{x}{1-x}\right)^2\right)
 =x^{-q}\frac{1-2x}{(1-x)^2}\leq4(1-2x)x^{-q}.
\]
The sum over $m\geq1$ is at most
\[
 (1-2x)\sum_{m=1}^\infty q(m+x)^{-q-1}
 \leq(1-2x)\int_x^\infty q u^{-q-1}\dd u=(1-2x)x^{-q}.
\]
This also proves convergence. For $q=0$ the bounds follow from the
definition of $T_0$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:periodic-curvature}]
We first consider $1<p\leq3$ with $p\ne2$. For $h=\sqrt y>0$,
differentiating twice gives
\begin{equation}\label{eq:squared-displacement}
 \frac{\mathrm d^2}{\mathrm dy^2}f(\sqrt y)
 =\frac{hf''(h)-f'(h)}{4h^3}
 =\frac1{4h^3}\int_0^h t f'''(t)\dd t ,
\end{equation}
where the last equality holds if $tf''(t)-f'(t)\to0$ as
$t\downarrow0$. Indeed, the derivative of this expression is
$t f'''(t)$. For $f(t)=B_p(t)$ the limit follows
from~\eqref{eq:local-periodic}, since $p>1$ and $S_p$ is even.
For $f(t)=B_p(1/2+t)$ it follows from smoothness and symmetry
about $1/2$.

By~\eqref{eq:periodic-third} the sign of $B_p'''(t)$ is the sign
of $p-2$ for $0<t<1/2$. By reflection,
$B_p'''(1/2+t)=-B_p'''(1/2-t)$ has the opposite sign.
Thus~\eqref{eq:squared-displacement} gives the two signs asserted
in the table. Strict convexity or concavity extends to the closed
interval by continuity, since equality on any nontrivial chord
would imply affinity on an interior subinterval.

\medskip
\noindent\textit{Even dimensions.}
Use~\eqref{eq:periodic-third} and~\eqref{eq:positive-series-bounds}
at $x=t$ in~\eqref{eq:squared-displacement}. This gives
\[
 |(\Phi_p^{\rm e})''(h^2)|
 \asymp\frac{(p-1)|p-2|}{h^3}
                \int_0^h t^{p-2}(1-2t)\dd t .
\]
The factor $p-1$ is important when $p$ approaches $1$. In fact,
\[
 (p-1)\int_0^h t^{p-2}(1-2t)\dd t
 =h^{p-1}\left(1-\frac{2h(p-1)}p\right).
\]
The factor in parentheses lies between $1/p$ and $1$, proving
\eqref{eq:periodic-even-curvature} uniformly.

\medskip
\noindent\textit{Odd dimensions.}
Apply~\eqref{eq:positive-series-bounds} at $x=1/2-t$. The factor
$1-2x$ now equals $2t$. Writing $w(t)=(1/2-t)^{p-3}$, we obtain
\[
 |(\Phi_p^{\rm o})''(h^2)|
 \asymp\frac{(p-1)|p-2|}{h^3}\int_0^h t^2 w(t)\dd t .
\]
Since $w$ is nondecreasing, $[h/2,h]$ contributes at least half
of $\int_0^h w(t)\dd t$. Thus
\[
 \frac1{8h}\int_0^h w(t)\dd t
 \leq\frac1{h^3}\int_0^h t^2w(t)\dd t
 \leq\frac1h\int_0^h w(t)\dd t .
\]
For $h\leq1/4$ we have $1\leq w(t)\leq16$ on $[0,h]$. For $h>1/4$
we have $2<1/h<4$ and $\int_0^h w(t)\dd t\geq h>1/4$.
In both cases
\[
 \frac1h\int_0^h w(t)\dd t
 \asymp 1+\int_0^h w(t)\dd t
 =1+\int_{1/2-h}^{1/2}u^{p-3}\dd u .
\]
This proves~\eqref{eq:periodic-odd-curvature}.

For $p=2$ both functions vanish. For $p=1$,
\eqref{eq:periodic-special} gives
\[
 \Phi_1^{\rm e}(y)=\sqrt y-y-\frac16,\qquad
 \Phi_1^{\rm o}(y)=\frac1{12}-y .
\]
Their second derivatives at $y=h^2$ are $-1/(4h^3)$ and $0$,
respectively, as claimed.
\end{proof}

\medskip
\noindent\textit{Why the quadratic term in the weight is needed.}
Compare Proposition~\ref{prop:periodic-curvature} with
Theorem~\ref{thm:variance}. For odd $d$ and $p=1$, the function
$\Phi_1^{\rm o}$ is affine, whereas the moment as a function of the
variance is strictly convex for large $d$. Where does the strict
inequality come from?

For bounded $h$ and $u$ we shall see in Section~4 that the weight
in~\eqref{eq:weights-h} satisfies
\[
 \sqrt{2\pi n}\,a_n(h+u,h)
 =1-\frac1n\left(\frac14+\frac{u^2}{2}\right)+O(n^{-2}).
\]
We will also need estimates for large $|u|$ and for derivatives.
In~\eqref{eq:sum-integral-formula} the polynomial in $u$ contributes
\begin{equation}\label{eq:two-periodic-terms}
 \left(1-\frac1{4n}\right)B_p(a)-\frac1{2n}B_{p+2}(a).
\end{equation}
Take $p=1$, $|h|\leq1/2$ and $a=1/2+h$.
By~\eqref{eq:periodic-midpoint}, the first term
of~\eqref{eq:two-periodic-terms} is affine in $y=h^2$.
The change in the second term from its value at $h=0$ is
\[
 -\frac{B_3(1/2+h)-B_3(1/2)}{2n}
 =-\frac{y}{8n}+\frac{y^2}{4n},\qquad y=h^2.
\]
The term $y^2/(4n)$ has second derivative $1/(2n)$. To deduce
strict convexity we will need to control the remaining terms on
this scale, including the effect of replacing $y$ by the scaled
decrease of the variance in~\eqref{eq:variance-loss}.

\section{Uniform asymptotic expansions for circular cones}
\label{sec:expansions}

\subsection{Statements of the uniform asymptotic expansions}
\label{subsec:expansion-statements}

Recall from~\eqref{eq:inverse-parameter} that $f_{d,p}(h)$ is the
absolute central moment of order $p$ of the intrinsic volume
distribution of the circular cone of statistical dimension $d/2+h$.
We first state the expansion for $|h|\leq1/2$ that we will use to
distinguish between the Lorentz cone and a polar pair. We then give
an expansion on a larger interval. It will allow us to show that
every maximizing cone satisfies $|h|<1/2$.

Throughout this section, put
\begin{equation}\label{eq:expansion-notation}
 n=\frac{d-2}{2},\qquad a=\frac d2+h,\qquad
 b_p=\frac{\sqrt{2\pi}}{2}\,p\,m_p,\qquad m_p=\E|Z|^p ,
\end{equation}
where $Z$ is standard normal. For any family $U_d$ we write
$\Delta_2 U_d=U_{d+2}-U_d$, keeping $h$ and $p$ fixed. This
replaces $n$ by $n+1$ and $a$ by $a+1$, so that $B_p(a)$ is
unchanged. Recall also the scaled decrease of the variance
$w_d(y)=n(v_d(0)-v_d(\sqrt y))$ from~\eqref{eq:variance-loss}.

\begin{theorem}\label{thm:expansion-central}
For all sufficiently large $d$ there is an even function $A_d(h)$,
independent of $p$, with the following properties. Put
\begin{align}
 \kappa_p&=\frac{(p-2)(7p-4)}{36},\qquad
 \lambda_{n,p}=b_p n^{(p-3)/2}\left(1-\frac{\kappa_p}{n}\right),
 \label{eq:quadratic-coefficient}\\
 P_{d,p}(h)&=\left(1-\frac1{4n}+A_d(h)\right)B_p(a)
                  -\frac1{2n}B_{p+2}(a).
 \label{eq:periodic-contribution}
\end{align}
Uniformly for $1\leq p\leq3$ and $|h|\leq1/2$,
\begin{equation}\label{eq:expansion-central}
 \boxed{\begin{aligned}
 \sqrt{2\pi n}\,\bigl(f_{d,p}(h)-f_{d,p}(0)\bigr)
   &={}P_{d,p}(h)-P_{d,p}(0)\\
   &\quad{}-\lambda_{n,p}w_d(h^2)+R^*_{d,p}(h).
 \end{aligned}}
\end{equation}
The remainder $R^*_{d,p}$ in this formula is even in $h$ and
$R^*_{d,p}(0)=0$. Both $A_d$ and $R^*_{d,p}$ have four continuous
derivatives in $h$. For $0\leq j\leq4$,
\begin{align}
 |\partial_h^j A_d(h)|+n|\partial_h^j\Delta_2 A_d(h)|
      &\leq\frac{C}{n^2},\label{eq:central-amplitude-bounds}\\
 |\partial_h^j R^*_{d,p}(h)|+n|\partial_h^j\Delta_2 R^*_{d,p}(h)|
      &\leq\frac{C|p-2|}{n^2}.\label{eq:central-error-bounds}
\end{align}
For $0\leq j\leq4$ and $k=1,2$ the mixed derivatives are continuous
and satisfy
\begin{equation}\label{eq:central-exponent-bounds}
 |\partial_h^j\partial_p^k R^*_{d,p}(h)|
 +n|\partial_h^j\partial_p^k\Delta_2 R^*_{d,p}(h)|
 \leq\frac{C(1+\log^k n)}{n^2}.
\end{equation}
\end{theorem}

Each difference in~\eqref{eq:central-amplitude-bounds}--\eqref{eq:central-exponent-bounds}
has a bound smaller by a factor $1/n$ than the corresponding bound
in a single dimension. For example,
\[
 |R^*_{d,p}(h)|\leq\frac{C|p-2|}{n^2},\qquad
 |R^*_{d+2,p}(h)-R^*_{d,p}(h)|\leq\frac{C|p-2|}{n^3}.
\]

There are two reasons for the form of~\eqref{eq:expansion-central}.
First, all terms that may fail to be smooth in $h$ are included
in~\eqref{eq:periodic-contribution}. For example, when $d$ is
even and $p=1$, $f_{d,1}$ has a corner at zero. The first term
of~\eqref{eq:periodic-contribution} accounts for the entire jump
of its derivative after multiplication by $\sqrt{2\pi n}$.

Second, the term $-\lambda_{n,p}w_d(h^2)$ is affine in the
variance. Its second derivative with respect to the variance is zero,
a fact we shall use in the proof of Theorem~\ref{thm:variance}.
At $p=2$ we have $B_2=B_4=0$ and
$\lambda_{n,2}=\sqrt{2\pi/n}$, so that
\begin{equation}\label{eq:variance-exact-central}
 \sqrt{2\pi n}\,\bigl(f_{d,2}(h)-f_{d,2}(0)\bigr)
   =-\lambda_{n,2}w_d(h^2).
\end{equation}
This exact identity will give the factor $|p-2|$
in~\eqref{eq:central-error-bounds}.

\medskip
\noindent\textit{The expansion on a larger interval.}
Throughout the proof we shall use the parameters
\begin{equation}\label{eq:large-parameters}
 t=\frac1n,\qquad s=\frac hn,\qquad q=s^2.
\end{equation}
The shift $a=d/2+h$ records the position of the statistical
dimension relative to the integers. The variable $s$ measures its
displacement from $d/2$ on the scale of $n$.

\begin{theorem}\label{thm:expansion-large}
Fix $P\geq3$ and $0<\rho<1$. For all sufficiently large $d$,
uniformly for $1\leq p\leq P$ and $|h|\leq\rho n$,
\begin{equation}\label{eq:expansion-large}
 \boxed{\displaystyle
 \sqrt{2\pi n}\,f_{d,p}(h)
 =n^{(p+1)/2} I_p(t,q)+P_{d,p}(h)+E_{d,p}(h),}
\end{equation}
where $P_{d,p}$ is given by~\eqref{eq:periodic-contribution}.
The function $I_p(t,q)$ is smooth jointly in $p,t,q$ on
$[1,P]\times[0,t_0]\times[0,\rho^2]$ for some $t_0>0$, with
derivatives at the boundary understood by continuity. We have
\begin{equation}\label{eq:integral-first-correction}
 I_p(t,q)=\sqrt{2\pi}\,m_p(1-q)^{p/2}
 \left(1+t\,\frac{p(p-2)((2p+1)q-3)}{36(1-q)}
                  +t^2K_p(t,q)\right),
\end{equation}
where $K_p(t,q)$ is smooth on the same set. For $t_0$ sufficiently
small there exists $c>0$ such that throughout this set
\begin{equation}\label{eq:integral-decreasing}
 \partial_q I_p(t,q)\leq-c .
\end{equation}
Here $A_d$ extends the function in Theorem~\ref{thm:expansion-central}
to $|h|\leq\rho n$. Both $A_d$ and $E_{d,p}$ are even in $h$. For
$0\leq j\leq4$ and $0\leq k\leq2$ the following derivatives
are continuous and satisfy
\begin{align}
 |\partial_h^j A_d(h)|+n|\partial_h^j\Delta_2 A_d(h)|
 &\leq C\frac{1+h^2}{n^2},\label{eq:large-amplitude-bounds}\\
 |\partial_h^j\partial_p^k E_{d,p}(h)|
 +n|\partial_h^j\partial_p^k\Delta_2 E_{d,p}(h)|
 &\leq C\frac{1+h^2}{n^2}.\label{eq:large-error-bounds}
\end{align}
The constants may depend on $P$ and $\rho$.
\end{theorem}

For example, consider replacing $h$ by $h+1$ at fixed $d$.
Both $B_p(a)$ and $B_{p+2}(a)$ in~\eqref{eq:periodic-contribution}
are unchanged. Thus the change in $P_{d,p}$ comes entirely from
$A_d(h+1)-A_d(h)$. In Section~5 we will compare this small change
with that of the integral using~\eqref{eq:integral-decreasing}.

We prove Theorem~\ref{thm:expansion-large} first. The integral in
\eqref{eq:sum-integral-difference} will give $I_p$, while the
difference between the sum and the integral will give the two
terms involving $B_p$ and $B_{p+2}$. Theorem~\ref{thm:expansion-central}
will then follow by expanding in $q$ at zero.

\subsection{A smooth representation of the intrinsic volumes of circular cones}
\label{subsec:smooth-weights}

Fix $P$ and $\rho$ as in Theorem~\ref{thm:expansion-large}.
In~\eqref{eq:weights-h} write $x=h+u$, so $x/n=s+tu$.
We shall use the same weight twice. In the integral we need to
consider $u$ of order $\sqrt n$. In the difference between the sum
and the integral, Theorem~\ref{thm:sum-integral} requires a polynomial
approximation near $u=0$ and bounds on its error for all $u$.
To compare $n$ and $n+1$ we shall let $t$ vary continuously.

\medskip
\noindent\textit{The remainder in Stirling's formula.}
We give the details that justify differentiating with respect to $t$
at zero.

\begin{lemma}\label{lem:smooth-stirling}
There is a smooth function $U$ on $[0,\infty)$ with $U(0)=1/12$
such that for $z>0$,
\begin{equation}\label{eq:stirling-smooth}
 \log\Gamma(z+1)=\left(z+\frac12\right)\log z-z
       +\frac12\log(2\pi)+\frac1z U(1/z).
\end{equation}
\end{lemma}

\begin{proof}
For $v>0$ put
\[
 \xi(v)=\frac1v\left(\frac1{e^v-1}-\frac1v+\frac12\right),
 \qquad D(v)=\frac{1-e^{-v}}v=\int_0^1e^{-rv}\dd r .
\]
The power series of $e^v$ gives a removable singularity of $\xi$
at zero, with $\xi(0)=1/12$. The function $\xi$ and all its derivatives
are bounded on $[0,\infty)$, as is seen for $v\geq1$ by writing
$1/(e^v-1)=e^{-v}/(1-e^{-v})$. Thus
\[
 U(t)=\int_0^\infty e^{-w}\xi(tw)\dd w
\]
is smooth up to $t=0$ by differentiation under the integral sign.
Put $S(z)=z^{-1}U(1/z)=\int_0^\infty e^{-zv}\xi(v)\dd v$.
Since $(1-e^{-v})\xi(v)=D'(v)+D(v)/2$, integration by parts gives
\begin{align*}
 S(z)-S(z+1)
 &=-1+\left(z+\frac12\right)\int_0^\infty e^{-zv}D(v)\dd v\\
 &=-1+\left(z+\frac12\right)\log(1+1/z).
\end{align*}
In the last step we integrated $1/(z+r)$ over $0\leq r\leq1$.
Let $S_0(z)=\log\Gamma(z+1)-(z+1/2)\log z+z-\frac12\log(2\pi)$.
Substitution of $\Gamma(z+2)=(z+1)\Gamma(z+1)$ gives
$S_0(z)-S_0(z+1)=S(z)-S(z+1)$. Thus $S_0-S$ has period one.
By Stirling's formula $S_0(z)\to0$ as $z\to\infty$, and $S(z)\to0$
because $U$ is continuous at zero. Hence $S_0=S$.
\end{proof}

\medskip
\noindent\textit{The weight as a function of $t,s,u$.}
Choose $\rho<\rho_1<\rho_2<1$ and a smooth even function $\chi$
with values in $[0,1]$, equal to one on $[-\rho_1,\rho_1]$ and
zero for $|y|\geq\rho_2$. For $|y|<1$ set
\begin{align}
 V(t,y)&=U(t)-\frac{2}{1+y}U\left(\frac{2t}{1+y}\right)
              -\frac{2}{1-y}U\left(\frac{2t}{1-y}\right),
    \label{eq:stirling-ratio}\\
 L(t,y)&=\frac{\chi(y)}{\sqrt{1-y^2}}\,\exp\bigl(tV(t,y)\bigr).
    \label{eq:stirling-factor}
\end{align}

For $|s|\leq\rho$ and $|s+v|<1$, put
\begin{equation}\label{eq:phase-integral}
 J(s,v)=\int_0^1\frac{1-r}{1-(s+rv)^2}\dd r .
\end{equation}
Define, for $t\geq0$ and $u\in\R$,
\begin{equation}\label{eq:single-weight}
 \boxed{\displaystyle
 g_{t,s}(u)=L(t,s+tu)\exp\bigl(-tu^2J(s,tu)\bigr),}
\end{equation}
where the whole expression is set equal to zero for
$|s+tu|\geq\rho_2$. This gives a smooth function, since the
derivatives of $\chi$ of all orders vanish at $\pm\rho_2$.
For $t>0$ the function of $u$ has compact support.

We claim that for $t=1/n$, $s=h/n$ and $|x|\leq n$,
\begin{equation}\label{eq:cutoff-weight}
 g_{t,s}(x-h)=\sqrt{2\pi n}\,\chi(x/n)\,a_n(x,h).
\end{equation}
To see this, put $y=x/n$. For $|y|<1$, applying
\eqref{eq:stirling-smooth} to the three Gamma factors
in~\eqref{eq:weights-h} gives
\begin{align}
 \sqrt{2\pi n}\,a_n(x,h)
 &=\frac{\exp\{tV(t,y)-nD_s(y)\}}{\sqrt{1-y^2}},
     \label{eq:weight-entropy}\\
 D_s(y)&=\frac{1+y}{2}\log\frac{1+y}{1+s}
        +\frac{1-y}{2}\log\frac{1-y}{1-s}.\notag
\end{align}

\medskip
\noindent Indeed, the three arguments $z$ in~\eqref{eq:stirling-smooth}
are $n,n(1+y)/2,n(1-y)/2$. The terms with $\tfrac12\log z$
give the factor $1/\sqrt{1-y^2}$ after normalization,
and the terms with $z\log z$ combine with the powers
in~\eqref{eq:weights-h} to give $-nD_s(y)$ in the exponent.
Since $D_s(s)=D_s'(s)=0$ and $D_s''(y)=1/(1-y^2)$, Taylor's
formula with integral remainder yields
\[
 D_s(s+v)=v^2J(s,v),\qquad nD_s(s+tu)=tu^2J(s,tu).
\]
This proves~\eqref{eq:cutoff-weight}. At $|x|=n$ both sides vanish.

\medskip
\noindent\textit{Error in the individual probabilities.}
For $x\in\mathcal L_d$ as in~\eqref{eq:shifted-grid}, write
\begin{equation}\label{eq:probability-cutoff-error}
 e_{d,x}(h)=\sqrt{2\pi n}\,q_x(r_d(h))-g_{t,s}(x-h),
\end{equation}
with $q_x=0$ outside $[-d/2,d/2]$. We claim that for every fixed
integer $j\geq0$, uniformly for $|h|\leq\rho n$,
\begin{equation}\label{eq:probability-cutoff-error-bound}
 \sum_{x\in\mathcal L_d}|\partial_h^j e_{d,x}(h)|=O(e^{-cn}).
\end{equation}
Here $c>0$ may decrease from one occurrence to the next.

First, the probabilities $q_x(s)$ with $|x|\geq\rho_1 n$
have exponentially small sum. Indeed, for small fixed $z>0$,
\eqref{eq:mgf-comparison} and Markov's inequality give
\[
 \PP\{X_s\geq\rho_1 n\}
 \leq\exp\left(-z\rho_1 n+\frac z2
      +(n+1/2)\log(\cosh z+s\sinh z)\right).
\]
Uniformly for $|s|\leq\rho$, the logarithm is at most
$\rho z+O(z^2)$. Choosing $z$ sufficiently small gives the claim
for the upper tail. Reflection gives the lower tail.

For $|x|\leq n$ we have $a_n(x,h)=q_x(s)$. By
\eqref{eq:cutoff-weight}, the error in~\eqref{eq:probability-cutoff-error}
divided by $\sqrt{2\pi n}$ is
\[
  \bigl(q_x(r_d(h))-a_n(x,h)\bigr)
       +\bigl(1-\chi(x/n)\bigr)a_n(x,h).
\]
The derivatives of the first term are bounded
by~\eqref{eq:weight-derivative-errors}. In the second term
the cutoff is independent of $h$ at fixed $x$, and
$|\partial_h^j a_n(x,h)|\leq C_j a_n(x,h)$ by the proof of
\eqref{eq:weight-derivative-errors}. We can therefore use the tail
bound just proved. For $x=\pm d/2$, the estimates follow from
the proof of Proposition~\ref{prop:parameter-estimates}.
Summing proves~\eqref{eq:probability-cutoff-error-bound}.

\medskip
\noindent\textit{Separating the integral from the sum.}
We have $\mathcal L_d-h=\Z-a$. Thus the exact
formula~\eqref{eq:exact-sum}, together
with~\eqref{eq:sum-integral-difference}, gives
\begin{equation}\label{eq:master-decomposition}
 \begin{aligned}
 \sqrt{2\pi n}\, f_{d,p}(h)
 ={}&\int_{\R}|u|^p g_{t,s}(u)\dd u
       +\mathcal D_p(g_{t,s},a)\\
    &+\sum_{x\in\mathcal L_d} e_{d,x}(h)|x-h|^p .
 \end{aligned}
\end{equation}
The last sum is exponentially small. We retain it explicitly
because its derivatives may fail to exist at $h=x$.

\subsection{The integral and its first correction}
\label{subsec:expansion-integral}

We compute the first term in~\eqref{eq:master-decomposition}.
Since $J(s,0)=1/(2(1-s^2))$, the exponential
in~\eqref{eq:single-weight} suggests the substitution
$u=\sqrt{n(1-s^2)}\,z$. Put $\sigma=\sqrt{1-s^2}$ and introduce
an auxiliary real variable $\varepsilon$ of either sign. Define
\begin{equation}\label{eq:rescaled-density}
 \mathcal W(\varepsilon,s,z)
  =\sigma L(\varepsilon^2,s+\varepsilon\sigma z)
    \exp\bigl(-\sigma^2 z^2 J(s,\varepsilon\sigma z)\bigr),
\end{equation}
with the same convention about the cutoff as
in~\eqref{eq:single-weight}. For $\varepsilon=\sqrt t$ the
substitution gives
\begin{align}
 \int_{\R}|u|^p g_{t,s}(u)\dd u
   &=n^{(p+1)/2}I_p(t,q),\label{eq:integral-scaling}\\
 I_p(t,q)&=\sigma^p\int_{\R}|z|^p \mathcal W(\varepsilon,s,z)\dd z,
 \qquad t=\varepsilon^2,\quad q=s^2 .
 \label{eq:integral-definition}
\end{align}

\medskip
\noindent\textit{Smoothness at $t=0$ and $q=0$.}
On the support of the cutoff we have
$|s+r\varepsilon\sigma z|\leq\rho_2$ for every $0\leq r\leq1$.
Thus all derivatives of $J$ appearing upon differentiation
of~\eqref{eq:rescaled-density} are bounded, and $J\geq1/2$.
For any fixed numbers of derivatives in $\varepsilon$ and $s$,
the absolute value of the resulting derivative of $\mathcal W$ is bounded by
\[
 C(1+|z|)^M\exp\left(-\tfrac12(1-\rho^2)z^2\right)
\]
for some $C,M$, uniformly for $|\varepsilon|\leq1$ and $|s|\leq\rho$.
Derivatives in $p$ introduce powers of $\log\sigma$ and $\log|z|$.
Since $\sigma$ is bounded away from zero and
$|z|^p\bigl|\log |z|\bigr|^k$ is integrable near zero, these
bounds justify differentiation under the integral sign.

By evenness of $L$ in its second variable and the identity
$J(-s,-v)=J(s,v)$,
\[
 \mathcal W(-\varepsilon,s,z)=\mathcal W(\varepsilon,s,-z)
                   =\mathcal W(\varepsilon,-s,z).
\]
Changing $z$ to $-z$ in~\eqref{eq:integral-definition} shows that
the integral is even in each of $\varepsilon$ and $s$ separately.
Applying~\eqref{eq:even-composition} first to $\varepsilon$ and
then to $s$ proves that $I_p(t,q)$ is well defined and smooth
jointly in $p,t,q$, up to $t=0$ and $q=0$.

\medskip
\noindent\textit{The first two coefficients.}
Since $\chi(s)=1$ and $\sigma^2J(s,0)=1/2$, we have
$\mathcal W(0,s,z)=e^{-z^2/2}$. Consequently,
\begin{equation}\label{eq:integral-at-zero}
 I_p(0,q)=\sqrt{2\pi}\,m_p(1-q)^{p/2}.
\end{equation}
To find $\partial_t I_p(0,q)$ we need the coefficient of
$\varepsilon^2$ in $\mathcal W$. We compute the derivatives at zero for
each fixed $z$. The bounds just proved justify integrating these
derivatives, so we do not need a Taylor expansion of $\log \mathcal W$
uniform in $z$.

For fixed $z$ the cutoff equals one when $|\varepsilon|$ is small.
Put $v=\varepsilon\sigma z$. From~\eqref{eq:stirling-ratio} and
\eqref{eq:phase-integral}, using $U(0)=1/12$, we obtain
\begin{align*}
 V(0,s)&=\frac1{12}\left(1-\frac4{\sigma^2}\right)
              =-\frac{3+q}{12\sigma^2},\\
 \log\frac{\sigma}{\sqrt{1-(s+v)^2}}
       &=\frac{s}{\sigma^2}v+\frac{1+q}{2\sigma^4}v^2+O(v^3),\\
 J(s,v)&=\frac{1}{2\sigma^2}
       +\frac{s}{3\sigma^4}v+\frac{1+3q}{12\sigma^6}v^2+O(v^3).
\end{align*}
For the last line, expand $1/(1-(s+rv)^2)$ at $v=0$ and use
$\int_0^1(1-r)r^j\dd r=1/((j+1)(j+2))$ for $j=0,1,2$.
Substitution into~\eqref{eq:rescaled-density} gives
\[
 \log \mathcal W(\varepsilon,s,z)=-\frac{z^2}{2}
       +\varepsilon D_1+\varepsilon^2D_2+O(\varepsilon^3),
\]
where
\[
 D_1=\frac{s}{\sigma}\left(z-\frac{z^3}{3}\right),\qquad
 D_2=\frac1{\sigma^2}
 \left(-\frac{3+q}{12}+\frac{1+q}{2}z^2-\frac{1+3q}{12}z^4\right).
\]
The term linear in $\varepsilon$ integrates to zero by oddness.
Upon exponentiation the coefficient of $\varepsilon^2$ becomes
$e^{-z^2/2}(D_2+D_1^2/2)$. Collecting powers of $z$ yields
\begin{equation}\label{eq:integral-polynomials}
 D_2+\frac{D_1^2}{2}=
 \frac1{1-q}\left(-\frac{1-3q}{12}H_4(z)
                         +\frac q{18}H_6(z)\right),
\end{equation}
where
\[
 H_4(z)=z^4-6z^2+3,\qquad
 H_6(z)=z^6-15z^4+45z^2-15 .
\]
By $m_{p+2}=(p+1)m_p$, we have
\begin{align*}
 \E[|Z|^pH_4(Z)]&=m_{p+4}-6m_{p+2}+3m_p=p(p-2)m_p,\\
 \E[|Z|^pH_6(Z)]&=m_{p+6}-15m_{p+4}+45m_{p+2}-15m_p\\
                &=p(p-2)(p-4)m_p .
\end{align*}

Consequently, by~\eqref{eq:integral-definition}
and~\eqref{eq:integral-polynomials},
\begin{align*}
 \frac{\partial_t I_p(0,q)}{I_p(0,q)}
 &=\frac{p(p-2)}{1-q}
       \left(-\frac{1-3q}{12}+\frac{q(p-4)}{18}\right)\\
 &=\frac{p(p-2)((2p+1)q-3)}{36(1-q)}.
\end{align*}
Taylor's formula in $t$ with integral remainder now proves
\eqref{eq:integral-first-correction}, including the smoothness of
$K_p$. Finally, differentiating~\eqref{eq:integral-at-zero} gives
\[
 \partial_q I_p(0,q)=-b_p(1-q)^{p/2-1}.
\]
The right-hand side is strictly negative on the compact set
$[1,P]\times[0,\rho^2]$. Continuity gives the uniform bound
\eqref{eq:integral-decreasing} for sufficiently small $t_0$.

\subsection{The periodic terms and the smooth remainder}
\label{subsec:expansion-periodic}

It remains to evaluate the last two terms in~\eqref{eq:master-decomposition}.
We shall first choose the polynomial in~\eqref{eq:weight-approximation}
and check~\eqref{eq:residual-bounds}. We shall then account for
every summand that may fail to be smooth in $h$ by adjusting the
coefficient of $B_p(a)$.

\medskip
\noindent\textit{Bounds on the weight.}
For all nonnegative integers $i,j$ and $0\leq k\leq2$, we have
\begin{equation}\label{eq:uniform-weight-estimates}
 |\partial_u^j\partial_s^i\partial_t^k g_{t,s}(u)|
 \leq C_{i,j,k}(1+|u|)^{2k-j},
 \qquad 0\leq t\leq t_0,\quad |s|\leq\rho,\quad u\in\R .
\end{equation}
To verify this bound, write
\[
 G(t,s,v,w)=L(t,s+v)e^{-wJ(s,v)},\qquad
 g_{t,s}(u)=G(t,s,tu,tu^2).
\]
As before, $G$ is extended by zero for $|s+v|\geq\rho_2$.
On its support $|v|\leq\rho+\rho_2$ and $J(s,v)\geq1/2$.
Hence every fixed partial derivative of $G$ is bounded, for
$w\geq0$, by a polynomial in $w$ times $e^{-w/2}$. The bound
remains finite after multiplication by any fixed power of $w$.

At fixed $u$, differentiation in $t$ acts on $G$ as
$\partial_t+u\partial_v+u^2\partial_w$. Thus
$\partial_s^i\partial_t^k g_{t,s}(u)$ is a sum of terms
$u^\ell F(t,s,tu,tu^2)$ with $0\leq\ell\leq2k$ and $F$ a partial
derivative of $G$, up to constant factors. For $|u|\geq1$ use
\[
 u\partial_u\bigl(u^\ell F(t,s,tu,tu^2)\bigr)
 =u^\ell(\ell F+v\partial_v F+2w\partial_w F)(t,s,tu,tu^2).
\]
Every fixed number of applications of $u\partial_u$ therefore
preserves the bound $C|u|^{2k}$. Since
$u^j\partial_u^j=\prod_{\ell=0}^{j-1}(u\partial_u-\ell)$,
division by $|u|^j$ proves~\eqref{eq:uniform-weight-estimates} for
$|u|\geq1$. On $|u|\leq1$ it follows by smoothness and compactness.

\medskip
\noindent\textit{The polynomial approximation at fixed displacement.}
The quantity $s$ varies with $t$ when we keep $h$ fixed. We
therefore expand the function $t\mapsto g_{t,th}(u)$ at $t=0$.
By~\eqref{eq:stirling-ratio}--\eqref{eq:single-weight},
\[
 L(0,0)=1,\quad \partial_tL(0,0)=-\frac14,\quad
 \partial_yL(0,0)=0,\quad J(0,0)=\frac12 .
\]
In particular $\partial_s g_{0,0}(u)=0$. Using $\partial_tg_{t,s}(u)|_{t=s=0}=-1/4-u^2/2$, we obtain
\begin{equation}\label{eq:weight-polynomial}
 g_{t,th}(u)=1-t\left(\frac14+\frac{u^2}{2}\right)+r(t,h,u).
\end{equation}
For $0\leq v\leq t$ we have $|vh|\leq\rho$. Taylor's formula gives
the exact representation
\begin{equation}\label{eq:weight-integral-remainder}
 r(t,h,u)=\int_0^t(t-v)
 \left[(\partial_t^2+2h\partial_t\partial_s+h^2\partial_s^2)
        g_{t,s}(u)\right]_{t=v,\,s=vh}\dd v .
\end{equation}
This step explains why a polynomial of degree two suffices
in Theorem~\ref{thm:sum-integral} even though we allow $h$ of
order $n$. All the dependence on $h$ in~\eqref{eq:weight-polynomial}
is in the remainder, and its size will be allowed to grow with $h$.

Fix an integer $N>P+5$ as in Theorem~\ref{thm:sum-integral}. To
express the bounds in~\eqref{eq:residual-bounds} concisely, write
\[
 \|v\|_N=\max_{0\leq \ell\leq N}\sup_{u\in\R}
              (1+|u|)^{\ell-4}|v^{(\ell)}(u)|.
\]
Below this norm is always taken in $u$. Put $r_n(h,u)=r(1/n,h,u)$.
For every fixed integer $j\geq0$,
\begin{equation}\label{eq:weight-norm-difference}
 \|\partial_h^j r_n(h,\cdot)\|_N+
 n\|\partial_h^j(r_{n+1}-r_n)(h,\cdot)\|_N
 \leq C_j\frac{1+h^2}{n^2}.
\end{equation}
Indeed, by~\eqref{eq:uniform-weight-estimates} the expression in
square brackets in~\eqref{eq:weight-integral-remainder} has norm
at most $C(1+h^2)$. Each differentiation in $h$ acts either on the
coefficients $2h,h^2$ or on the second argument of the weight by
$v\partial_s$. Thus the same bound, with a different constant,
holds after $j$ differentiations. Here we use Taylor's formula
for each fixed $u$. For each $0\leq\ell\leq N$ we differentiate
under the integral sign in $h$ and $u$, bound the integral after
multiplication by $(1+|u|)^{\ell-4}$, and only then take the
supremum in $u$. This gives
\[
 \|\partial_h^j r(t,h,\cdot)\|_N\leq C_j t^2(1+h^2),\qquad
 \|\partial_t\partial_h^j r(t,h,\cdot)\|_N\leq C_j t(1+h^2),
\]
since differentiation in $t$ removes the factor $t-v$ and the
boundary term vanishes. Now integrate the second estimate from
$t'=1/(n+1)$ to $t=1/n$. The interval has length
\begin{equation}\label{eq:dimension-step}
 t-t'=\frac{1}{n(n+1)}\leq t^2.
\end{equation}
This proves~\eqref{eq:weight-norm-difference}. In particular, the
extra power of $1/n$ in the estimate of the difference comes from
varying the reciprocal of $n$ at fixed $h$.

\medskip
\noindent\textit{Separating the nonsmooth factors.}
Apply Theorem~\ref{thm:sum-integral} to~\eqref{eq:weight-polynomial}.
In the notation of that theorem,
\begin{equation}\label{eq:first-discrete-expansion}
 \mathcal D_p(g_{t,th},a)
  =\left(1-\frac1{4n}\right)B_p(a)-\frac1{2n}B_{p+2}(a)
           +\mathcal R_p(r_n(h,\cdot),a).
\end{equation}
By~\eqref{eq:sum-integral-remainder}, the terms of
$\mathcal R_p$ that may fail to be smooth contain $|m-a|^p$.
We now use~\eqref{eq:local-periodic} to put all these terms into
the coefficient of $B_p(a)$.

Choose a smooth even function $\eta$ equal to one on $[-1/4,1/4]$
and zero for $|u|\geq1/3$. For $u\in\R$ put
\begin{equation}\label{eq:smooth-power}
 \omega_p(u)=|u|^p-\eta(u)B_p(u).
\end{equation}
For $|u|\leq1/4$ this is exactly $-S_p(u)$
from~\eqref{eq:local-periodic}. For $|u|\geq1/3$ it is $|u|^p$.
Thus $\omega_p(u)$ is smooth jointly in $p>0$ and $u\in\R$. Each fixed
mixed derivative is bounded by a polynomial in $1+|u|$ uniformly
for $1\leq p\leq P$.

For a remainder $v$ as in~\eqref{eq:weight-approximation}, define
\begin{align}
 \mathcal A(v,a)&=\sum_{m\in\Z}\eta(m-a)v(m-a),
       \label{eq:amplitude-functional}\\
 \mathcal E_p(v,a)&=\mathcal R_p(v,a)-\mathcal A(v,a)B_p(a).
       \label{eq:smooth-functional}
\end{align}
At most one summand in~\eqref{eq:amplitude-functional} can be
nonzero. For $a\in I$ as in Theorem~\ref{thm:sum-integral}, every
$m\in\Z\setminus I$ has $|m-a|\geq1/2$, so only $m\in I\cap\Z$ contribute. Since $B_p(m-a)=B_p(a)$,
\eqref{eq:sum-integral-remainder} gives
\begin{equation}\label{eq:smooth-functional-local}
 \mathcal E_p(v,a)
  =R_{p,I}(v,a)+\sum_{m\in I\cap\Z}\omega_p(m-a)v(m-a).
\end{equation}

\medskip
\noindent Both $\mathcal A$ and $\mathcal E_p$ are linear in $v$ and
periodic in $a$. The interiors of $[-1/2,1/2]$, $[0,1]$ and their
integer translates cover $\R$. Thus the local formulas and
\eqref{eq:sum-integral-derivatives} give continuous derivatives with
\begin{equation}\label{eq:smooth-functional-bounds}
 |\partial_a^j\mathcal A(v,a)|
 +|\partial_a^j\partial_p^k\mathcal E_p(v,a)|
 \leq C\|v\|_N,\qquad
 0\leq j\leq4,\quad 0\leq k\leq2 .
\end{equation}
This holds even at integer $a$. In particular, we have obtained a
bound there without differentiating either $|m-a|^p$ or $B_p(a)$
separately.

For $v=r_n(h,\cdot)$ and $a=d/2+h$, a derivative in $h$ acts on
both arguments. For example,
\[
 \frac{\mathrm d}{\mathrm dh}\mathcal A(r_n(h,\cdot),a)
 =\mathcal A(\partial_h r_n(h,\cdot),a)
     +\partial_a\mathcal A(r_n(h,\cdot),a).
\]

The same rule applies to $\mathcal E_p$ and its derivatives.
Indeed, for fixed $n$ the supports of $g_{t,th}$ lie in a
common compact interval in $u$ as $h$ varies over the indicated interval,
and the polynomial in~\eqref{eq:weight-polynomial} is independent
of $h$. Hence the difference quotients in $h$ converge in
$\|\cdot\|_N$, and~\eqref{eq:smooth-functional-bounds} permits
passage to the limit. Repeated differentiation and
\eqref{eq:weight-norm-difference} now give a bound
$C(1+h^2)/n^2$ for the resulting derivatives through order four
in $h$ and two in $p$.

When $d$ increases by two, $a$ increases by one. Thus by periodicity
and linearity, for example,
\[
 \mathcal E_p(r_{n+1}(h,\cdot),a+1)-\mathcal E_p(r_n(h,\cdot),a)
 =\mathcal E_p((r_{n+1}-r_n)(h,\cdot),a).
\]
Using~\eqref{eq:weight-norm-difference} again gives the bound
$C(1+h^2)/n^3$ for these differences and their derivatives.

\medskip
\noindent\textit{Returning to the exact probabilities.}
For every $x\in\mathcal L_d$ the number $d/2+x$ is an integer,
so $B_p(x-h)=B_p(a)$. By~\eqref{eq:smooth-power},
\[
 |x-h|^p=\eta(x-h)B_p(a)+\omega_p(x-h).
\]
Using this identity in the last sum of~\eqref{eq:master-decomposition},
we define
\begin{align}
 A_d(h)&=\mathcal A(r_n(h,\cdot),a)
     +\sum_{x\in\mathcal L_d}e_{d,x}(h)\eta(x-h),
       \label{eq:amplitude-exact}\\
 E_{d,p}(h)&=\mathcal E_p(r_n(h,\cdot),a)
     +\sum_{x\in\mathcal L_d}e_{d,x}(h)\omega_p(x-h).
       \label{eq:large-error-exact}
\end{align}
By~\eqref{eq:probability-cutoff-error-bound}, both sums and all
their required derivatives are $O(e^{-cn})$. Indeed, the nonzero
terms have $|x-h|\leq d$ and the derivatives of $\omega_p$ grow at most
polynomially there. The same exponential bound holds for the
differences of the sums in dimensions $d+2$ and $d$. This proves
\eqref{eq:large-amplitude-bounds} and~\eqref{eq:large-error-bounds}.

Combining~\eqref{eq:master-decomposition}, \eqref{eq:integral-scaling},
\eqref{eq:first-discrete-expansion} and~\eqref{eq:smooth-functional}
now gives~\eqref{eq:expansion-large}. To see the symmetry of $A_d$
directly, use~\eqref{eq:probability-cutoff-error} and
\eqref{eq:weight-polynomial} in~\eqref{eq:amplitude-exact} to obtain
\begin{equation}\label{eq:amplitude-probability}
 A_d(h)=\sum_{x\in\mathcal L_d}\eta(x-h)
 \left(\sqrt{2\pi n}\,q_x(r_d(h))-1+\frac1{4n}
                      +\frac{(x-h)^2}{2n}\right).
\end{equation}
This expression is independent of $p$ and of the cutoff $\chi$.
It is unchanged when $h$ is replaced by $-h$ and $x$ by $-x$,
by~\eqref{eq:shifted-grid} and reflection of the probabilities.
Since $B_p(d/2+h)=B_p(d/2-h)$, all other terms
in~\eqref{eq:expansion-large} are even in $h$, so $E_{d,p}$ is
even as well. This completes the proof of
Theorem~\ref{thm:expansion-large}.

\subsection{Displacements of at most one half and comparisons between dimensions}
\label{subsec:expansion-central-proof}

We now prove Theorem~\ref{thm:expansion-central} and derive
\eqref{eq:comparison-intro}. Throughout this subsection,
$1\leq p\leq3$ and $|h|\leq1/2$. Apply
Theorem~\ref{thm:expansion-large}, for example with $P=3$ and
$\rho=1/2$. It already gives~\eqref{eq:central-amplitude-bounds}.
We need a more precise estimate for the change in the integral
as $h$ moves away from zero.

\medskip
\noindent\textit{The coefficient of $h^2$.}
Recall that $q=t^2h^2$. Differentiating~\eqref{eq:integral-first-correction}
in $q$ at zero gives
\begin{equation}\label{eq:integral-q-derivative}
 \partial_q I_p(t,0)
 =-b_p(1-\kappa_p t)+t^2 U_p(t)
\end{equation}
for a smooth function $U_p(t)$. To verify the coefficient of $t$,
observe that
\[
 \left.\frac{\mathrm d}{\mathrm dq}
 \left((1-q)^{p/2-1}\bigl((2p+1)q-3\bigr)\right)\right|_{q=0}
 =3\left(\frac p2-1\right)+2p+1=\frac{7p-4}{2}.
\]
Multiplying by $\sqrt{2\pi}\,m_p p(p-2)/36$ gives $b_p\kappa_p$,
as in~\eqref{eq:quadratic-coefficient}.

Taylor's formula in $q$ gives, with
$V_p(t,q)=\int_0^1(1-r)\partial_q^2I_p(t,rq)\dd r$,
\[
 I_p(t,q)-I_p(t,0)
   =-b_p(1-\kappa_p t)q+t^2qU_p(t)+q^2 V_p(t,q).
\]
Thus
\begin{align}
 n^{(p+1)/2}\bigl(I_p(t,t^2h^2)-I_p(t,0)\bigr)
   &=-\lambda_{n,p}h^2+\Theta_p(t,h),\label{eq:integral-increment}\\
 \Theta_p(t,h)&=t^{(7-p)/2}
       \bigl(h^2U_p(t)+h^4V_p(t,t^2h^2)\bigr).
 \label{eq:central-integral-error}
\end{align}
In particular, the expression in parentheses in~\eqref{eq:central-integral-error}
and each fixed mixed
derivative in $t,h,p$ are bounded uniformly down to $t=0$.

\medskip
\noindent\textit{Derivatives and differences.}
We again compare $t=1/n$ with $t'=1/(n+1)$. For $0\leq j\leq4$,
$0\leq k\leq2$ and $\ell=0,1$, the product rule
in~\eqref{eq:central-integral-error} yields
\[
 |\partial_t^\ell\partial_h^j\partial_p^k \Theta_p(t,h)|
 \leq C t^{(7-p)/2-\ell}\bigl(1+|\log t|^k\bigr).
\]
Each derivative in $p$ of the power of $t$ introduces a factor
$-(\log t)/2$. Integrating the estimate for $\ell=1$ over $[t',t]$,
using $t/2\leq t'\leq t$ and~\eqref{eq:dimension-step}, gives
\begin{equation}\label{eq:central-integral-estimates}
 \begin{aligned}
 &|\partial_h^j\partial_p^k \Theta_p(t,h)|
 +n\left|\partial_h^j\partial_p^k
              \bigl(\Theta_p(t',h)-\Theta_p(t,h)\bigr)\right|\\
 &\hspace{35mm}\leq C n^{(p-7)/2}\bigl(1+\log^k n\bigr).
 \end{aligned}
\end{equation}

\medskip
\noindent\textit{Using the variance and the cancellation at $p=2$.}
Subtract~\eqref{eq:expansion-large} at $h=0$ from the same
identity at $h$. By~\eqref{eq:integral-increment}, we obtain
\eqref{eq:expansion-central} with
\begin{equation}\label{eq:central-error-exact}
 \begin{aligned}
 R^*_{d,p}(h)={}&\Theta_p(t,h)+E_{d,p}(h)-E_{d,p}(0)\\
              &+\lambda_{n,p}\bigl(w_d(h^2)-h^2\bigr).
 \end{aligned}
\end{equation}
This remainder is even and vanishes at zero. The last term, its
derivatives of the required orders and their differences between
dimensions $d$ and $d+2$ are exponentially small. Indeed,
\eqref{eq:variance-loss-estimate} applies in both dimensions, and
$\lambda_{n,p}$ and its first two derivatives in $p$ grow at most
as a constant times $1+\log^2 n$.

Since $(p-7)/2\leq-2$, estimates~\eqref{eq:central-integral-estimates}
and~\eqref{eq:large-error-bounds} prove~\eqref{eq:central-exponent-bounds}.
For $k=0$ they give
\begin{equation}\label{eq:central-unfactored}
 |\partial_h^j R^*_{d,p}(h)|
 +n|\partial_h^j\Delta_2 R^*_{d,p}(h)|
 \leq Cn^{-2},\qquad 0\leq j\leq4.
\end{equation}

It remains to gain the factor $|p-2|$. By
\eqref{eq:variance-exact-central} and $P_{d,2}=0$, the remainder
$R^*_{d,2}$ vanishes identically in every dimension under consideration.
The same is true of its derivatives in $h$ and of their differences
between dimensions. When $|p-2|\leq1/2$, we have
$(p-7)/2\leq-9/4$, so
\[
 n^{(p-7)/2}(1+\log n)\leq C n^{-2}.
\]
Thus~\eqref{eq:central-integral-estimates} with $k=1$ and
\eqref{eq:large-error-bounds} give the bound in
\eqref{eq:central-unfactored} also for the first derivative in $p$
on this smaller interval. The mean value theorem between $2$ and $p$
proves~\eqref{eq:central-error-bounds}. For $|p-2|\geq1/2$ it follows
directly from~\eqref{eq:central-unfactored}. This completes the proof
of Theorem~\ref{thm:expansion-central}.

A consequence useful for arbitrarily small displacements is
\begin{equation}\label{eq:central-error-small-h}
 |R^*_{d,p}(h)|+n|\Delta_2 R^*_{d,p}(h)|
 \leq C |p-2|\frac{h^2}{n^2}.
\end{equation}
Indeed, both remainders vanish at zero and are even in $h$, so their
first derivatives vanish at zero as well. Integrate the bounds for
$j=2$ in~\eqref{eq:central-error-bounds} twice.

\medskip
\noindent\textit{The expansion in the introduction.}
The series in~\eqref{eq:periodic-recalled} bounds $B_p$ and
$B_{p+2}$ uniformly for $1\leq p\leq3$. Hence
\eqref{eq:periodic-contribution} and~\eqref{eq:central-amplitude-bounds}
give $P_{d,p}(h)=B_p(d/2+h)+O(n^{-1})$. Also,
$n^{(p-3)/2}\leq1$, so by~\eqref{eq:variance-loss-estimate},
\[
 \lambda_{n,p}w_d(h^2)=b_p n^{(p-3)/2}h^2+O(n^{-1}).
\]
Substitution into~\eqref{eq:expansion-central} yields
\[
 \sqrt{2\pi n}\,\bigl(f_{d,p}(h)-f_{d,p}(0)\bigr)
 =B_p(d/2+h)-B_p(d/2)-b_p n^{(p-3)/2}h^2+O(n^{-1}),
\]
as asserted in~\eqref{eq:comparison-intro}. In the next section we
return to the larger interval in Theorem~\ref{thm:expansion-large}
to prove that every maximizing cone $C$ satisfies
$|\delta(C)-d/2|<1/2$ for all sufficiently large $d$, uniformly
for $p$ in any fixed bounded interval $[1,P]$.

\section{Localization of all maximizing cones}
\label{sec:localization}

\subsection{The localization theorem and the choice of a competing cone}
\label{subsec:localization}

For bounded exponents, \eqref{eq:first-localization} gives
$\delta(C)=d/2+o(d)$ for maximizing circular cones. We now locate the
statistical dimensions of all maximizers in an open interval of length one.

\begin{theorem}\label{thm:localization}
Fix $P\geq3$. There exists an integer $D(P)$ such that for every
$d\geq D(P)$ and $p\in[1,P]$, every nonempty closed convex cone
$C\subseteq\R^d$ maximizing $M_p$ is circular and satisfies
\[
 \boxed{\displaystyle \left|\delta(C)-\frac d2\right|<\frac12.}
\]
\end{theorem}

By~\eqref{eq:fixed-mean} and its equality criterion, every maximizing
cone is circular. Recall from~\eqref{eq:inverse-parameter} that
$f_{d,p}(h)$ is the moment of the circular cone of statistical
dimension $d/2+h$. By~\eqref{eq:polarity}, $f_{d,p}$ is even, so
we may restrict attention to $0\leq h\leq(d-1)/2$.

Suppose that $h>1/2$. Which circular cone should we compare with
$K_{\alpha_d(h)}$? The expansion~\eqref{eq:expansion-large} suggests
choosing a smaller displacement for which the two periodic functions
in~\eqref{eq:periodic-contribution} have exactly the same values.
To do so, put
\[
 \widehat h=\min_{m\in\Z}|h-m|,\qquad
 a=\frac d2+h,\qquad \widehat a=\frac d2+\widehat h .
\]
Thus $\widehat h$ is the distance from $h$ to the nearest integer.
For example, both $h=7/4$ and $h=9/4$ give $\widehat h=1/4$.
In general, $0\leq\widehat h\leq1/2<h$, and either $h-\widehat h$
or $h+\widehat h$ is an integer. It follows that either
$a-\widehat a$ or $a+\widehat a=d+h+\widehat h$ is an integer.
Evenness and periodicity give
\[
 B_p(\widehat a)=B_p(a),\qquad B_{p+2}(\widehat a)=B_{p+2}(a)
\]
in both even and odd dimensions. Replacing $h$ by $\widehat h$
decreases $q=h^2/n^2$. By~\eqref{eq:integral-decreasing}, this increases the
integral in~\eqref{eq:expansion-large} whenever the expansion applies. We shall show that the moment increases and
estimate the gain over the full range of displacements.

\begin{proposition}\label{prop:localization-gain}
Fix $P\geq3$. For all sufficiently large $d$, uniformly for
$1\leq p\leq P$ and $1/2<h\leq(d-1)/2$,
\begin{equation}\label{eq:localization-gain}
 \boxed{\displaystyle
 f_{d,p}(\widehat h)-f_{d,p}(h)
 \asymp n^{(p-4)/2}(h^2-\widehat h^2),\qquad n=\frac{d-2}{2}.}
\end{equation}
The two positive constants implicit in $\asymp$ depend only on $P$.
\end{proposition}

\subsection{Comparison of the moments and exclusion of the endpoints}
\label{subsec:localization-proof}

\begin{proof}[Proof of Proposition~\ref{prop:localization-gain}]
\noindent\textit{The range $1/2<h\leq n/2$.}
Apply Theorem~\ref{thm:expansion-large} with $\rho=1/2$.
By~\eqref{eq:periodic-contribution} and the choice of $\widehat h$,
\[
 P_{d,p}(\widehat h)-P_{d,p}(h)
 =\bigl(A_d(\widehat h)-A_d(h)\bigr)B_p(a).
\]
As $h$ decreases to $1/2$, the difference $h^2-\widehat h^2$ tends
to zero. We retain this factor in the error estimate. We claim that
\begin{equation}\label{eq:localization-errors}
 |A_d(\widehat h)-A_d(h)|+|E_{d,p}(\widehat h)-E_{d,p}(h)|
 \leq C\,\frac{h^2-\widehat h^2}{n^2}.
\end{equation}

If $1/2<h\leq1$, then $\widehat h=1-h$ and
$h^2-\widehat h^2=h-\widehat h$. On $[0,1]$ the first derivatives
of $A_d$ and $E_{d,p}$ are bounded in absolute value by $C/n^2$,
by~\eqref{eq:large-amplitude-bounds} and~\eqref{eq:large-error-bounds}.
The mean value theorem gives~\eqref{eq:localization-errors}.
If $h\geq1$, then $\widehat h^2\leq1/4\leq h^2/4$, so
$1+h^2\leq(8/3)(h^2-\widehat h^2)$. In this case the bounds for
the functions themselves in~\eqref{eq:large-amplitude-bounds}
and~\eqref{eq:large-error-bounds} give~\eqref{eq:localization-errors}.

The series~\eqref{eq:periodic-recalled} bounds $B_p(a)$ uniformly
for $1\leq p\leq P$. Subtracting~\eqref{eq:expansion-large} at $h$
from the same identity at $\widehat h$ and using~\eqref{eq:localization-errors},
we obtain
\[
 \begin{aligned}
 &\sqrt{2\pi n}\,\bigl(f_{d,p}(\widehat h)-f_{d,p}(h)\bigr)\\
 &\quad=n^{(p+1)/2}
 \left(I_p\left(\frac1n,\frac{\widehat h^2}{n^2}\right)
            -I_p\left(\frac1n,\frac{h^2}{n^2}\right)\right)
       +O\left(\frac{h^2-\widehat h^2}{n^2}\right).
 \end{aligned}
\]
Apply the mean value theorem to the second argument of $I_p$.
For some $\xi$ between $\widehat h^2/n^2$ and $h^2/n^2$ we obtain
\begin{equation}\label{eq:localization-ratio}
 \frac{\sqrt{2\pi n}\,\bigl(f_{d,p}(\widehat h)-f_{d,p}(h)\bigr)}
 {n^{(p-3)/2}(h^2-\widehat h^2)}
 =-\partial_q I_p(1/n,\xi)+O\bigl(n^{-(p+1)/2}\bigr).
\end{equation}
For $0\leq\xi\leq1/4$, estimate~\eqref{eq:integral-decreasing}
gives $-\partial_q I_p(1/n,\xi)\geq c>0$. Smoothness on the compact
set in Theorem~\ref{thm:expansion-large} gives a uniform upper bound.
As $p\geq1$, the error is $O(n^{-1})$. Recalling that
$n^{(p-3)/2}/\sqrt n=n^{(p-4)/2}$, we obtain~\eqref{eq:localization-gain}
in the first range.

\medskip
\noindent\textit{The range $n/2<h\leq(d-1)/2$.}
By~\eqref{eq:inverse-exp}, $r_d(n/2)=1/2+O(e^{-cn})$.
Monotonicity of $r_d$ and~\eqref{eq:inverse-bound} give, for large $d$,
\[
 r_d(h)\geq r_d(n/2)\geq\frac13,\qquad
 0\leq r_d(\widehat h)\leq\frac1{2n}.
\]
Since $\sin^2(2\alpha_d(h))=1-r_d(h)^2$, the uniform approximation
\eqref{eq:uniform-absolute-moments} gives
\[
 \begin{aligned}
 n^{-p/2}f_{d,p}(\widehat h)&=m_p+o(1),\\
 n^{-p/2}f_{d,p}(h)&\leq m_p(8/9)^{p/2}+o(1)
                  \leq m_p\sqrt{8/9}+o(1).
 \end{aligned}
\]
The continuous function $p\mapsto m_p$ has a positive minimum and
a finite maximum on $[1,P]$. Thus the difference of the two normalized
moments is bounded above and below by positive constants. As
$h^2-\widehat h^2\asymp n^2$, this proves~\eqref{eq:localization-gain}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:localization}]
Proposition~\ref{prop:localization-gain} excludes every $h>1/2$.
To exclude $h=1/2$, apply the same proposition with
$h=1/2+\varepsilon$ for $0<\varepsilon<1/2$. Then
$\widehat h=1/2-\varepsilon$ and $h^2-\widehat h^2=2\varepsilon$.
Consequently,
\[
 \frac{f_{d,p}(1/2+\varepsilon)-f_{d,p}(1/2-\varepsilon)}
      {2\varepsilon}
 \leq -c n^{(p-4)/2}.
\]
For fixed $d,p$, both one-sided derivatives exist by the finite
sum~\eqref{eq:exact-sum}. Subtracting and adding $f_{d,p}(1/2)$
in the numerator and letting $\varepsilon\downarrow0$ gives
\begin{equation}\label{eq:localization-symmetric}
 \frac{f'_{d,p}(1/2-)+f'_{d,p}(1/2+)}2
 \leq -c n^{(p-4)/2}.
\end{equation}
In~\eqref{eq:exact-sum} each summand $q_x(r_d(h))|x-h|^p$
is differentiable at $h=1/2$ unless $p=1$ and $x=1/2$.
This index occurs only for odd $d$. In that case the right derivative
of the exceptional summand exceeds its left derivative by
$2q_{1/2}(r_d(1/2))$, since the coefficient of $|1/2-h|$ is smooth
and positive there. Thus in all cases $f'_{d,p}(1/2-)\leq f'_{d,p}(1/2+)$.
By~\eqref{eq:localization-symmetric},
\begin{equation}\label{eq:localization-endpoint}
 f'_{d,p}(1/2-)\leq -c n^{(p-4)/2}<0.
\end{equation}
It follows that $f_{d,p}(1/2-\varepsilon)>f_{d,p}(1/2)$ for all
sufficiently small $\varepsilon>0$. Evenness excludes the negative
endpoint as well.
\end{proof}

\subsection{Exponents greater than or equal to three}
\label{subsec:exponents-at-least-three}

For $3\leq p\leq P$ we can now determine the maximizer. In this
range the Fourier series for $B_p$ can be differentiated twice, and
we can compare its second derivative directly with the contribution
of the integral in~\eqref{eq:expansion-large}.

\begin{theorem}\label{thm:exponents-at-least-three}
Fix $P>3$. There exist $c_P>0$ and an integer $D(P)$ such that
for every $d\geq D(P)$ and every $3\leq p\leq P$,
\begin{equation}\label{eq:large-p-concavity}
 f''_{d,p}(h)\leq-c_P n^{(p-4)/2},\qquad |h|\leq1/2.
\end{equation}
The Lorentz cone is the unique maximizer of $M_p$ up to orthogonal
transformations. Moreover, every nonempty closed convex cone
$C\subseteq\R^d$ satisfies
\begin{equation}\label{eq:large-p-loss}
 \boxed{\displaystyle
 M_p(\Lambda_d)-M_p(C)
 \geq c_P n^{(p-4)/2}\left(\delta(C)-\frac d2\right)^2.}
\end{equation}
\end{theorem}

\begin{proof}
\noindent\textit{The second derivative on $[-1/2,1/2]$.}
We first show that, uniformly for $3\leq p\leq P$ and $|h|\leq1/2$,
\begin{equation}\label{eq:large-p-derivative}
 \sqrt{2\pi}\,n^{(4-p)/2}f''_{d,p}(h)
 =-2b_p+n^{(3-p)/2}B_p''(d/2+h)+O(n^{-1}).
\end{equation}
Differentiate~\eqref{eq:expansion-large} twice in $h$ and multiply
by $n^{(3-p)/2}$. Since $t=1/n$ and $q=h^2/n^2$, the contribution
of the integral is
\[
 n^2\frac{\mathrm d^2}{\mathrm dh^2}I_p(t,h^2/n^2)
 =2\partial_q I_p(t,q)+4q\partial_q^2 I_p(t,q).
\]
By~\eqref{eq:integral-at-zero}, $\partial_q I_p(0,0)=-b_p$.
The smoothness in Theorem~\ref{thm:expansion-large} and
$0\leq q\leq1/(4n^2)$ therefore give $-2b_p+O(n^{-1})$
for this contribution.

For $3\leq p\leq P+2$, the terms of~\eqref{eq:periodic-recalled}
and their first two derivatives in the argument of $B_p$ are bounded
in absolute value by $C_P/m^2$, where $m$ is the summation index.
Thus $B_p,B_p',B_p''$ are bounded and continuous jointly in $p$
and the argument, including at integers. Differentiating
\eqref{eq:periodic-contribution}, with $a=d/2+h$, gives
\[
 \begin{aligned}
 P''_{d,p}(h)
 &=\left(1-\frac1{4n}+A_d(h)\right)B_p''(a)
       -\frac1{2n}B_{p+2}''(a)\\
 &\quad +2A_d'(h)B_p'(a)+A_d''(h)B_p(a)\\
 &=B_p''(a)+O(n^{-1}),
 \end{aligned}
\]
by~\eqref{eq:large-amplitude-bounds}. Also
$E''_{d,p}(h)=O(n^{-2})$ by~\eqref{eq:large-error-bounds}.
Since $n^{(3-p)/2}\leq1$, these estimates prove~\eqref{eq:large-p-derivative}.

\medskip
\noindent\textit{Why the second derivative is strictly negative.}
At $p=3$ we have $b_3=6$. By~\eqref{eq:periodic-recalled},
\[
 B_3''(a)=-\frac{6}{\pi^2}\sum_{m=1}^\infty
                    \frac{\cos(2\pi ma)}{m^2},\qquad
 \max_{a\in[0,1]}|B_3''(a)|=\frac{6}{\pi^2}\sum_{m=1}^\infty\frac1{m^2}=1.
\]
Equality in the bound for $|B_3''|$ is attained at $a=0$. Thus the
first two terms on the right of~\eqref{eq:large-p-derivative}
have sum at most $-12+1=-11$ at $p=3$.

By continuity on a compact set, there is an $\varepsilon\in(0,P-3)$
such that for $3\leq p\leq3+\varepsilon$,
\[
 2b_p\geq10,\qquad \max_{a\in[0,1]}|B_p''(a)|\leq2 .
\]
Thus the right-hand side of~\eqref{eq:large-p-derivative} is at most
$-8+O(n^{-1})$ on this interval. For $3+\varepsilon\leq p\leq P$,
\[
 n^{(3-p)/2}|B_p''(a)|\leq C_P n^{-\varepsilon/2},
\]
whereas $b_p$ has a positive minimum on $[3,P]$. This proves
\eqref{eq:large-p-concavity} throughout the required range.
Since $f_{d,p}$ is even and strictly concave on $[-1/2,1/2]$,
its unique maximum there is at zero. By Theorem~\ref{thm:localization}
every maximizing cone is therefore an orthogonal image of
$K_{\alpha_d(0)}=\Lambda_d$.

\medskip
\noindent\textit{The loss for an arbitrary cone.}
Let $c_1>0$ be a constant for which~\eqref{eq:large-p-concavity}
holds. Since $f'_{d,p}(0)=0$, integration twice gives
\begin{equation}\label{eq:large-p-loss-central}
 f_{d,p}(0)-f_{d,p}(h)
 =-\int_0^h(h-u)f''_{d,p}(u)\dd u
 \geq \frac{c_1}{2}n^{(p-4)/2}h^2,\qquad 0\leq h\leq1/2.
\end{equation}
For $1/2<h\leq(d-1)/2$ we compare $f_{d,p}(h)$ first with
$f_{d,p}(\widehat h)$ and then with $f_{d,p}(0)$. Let $c_2>0$
denote the constant in the lower bound in~\eqref{eq:localization-gain}.
Together with~\eqref{eq:large-p-loss-central} this gives
\[
 \begin{aligned}
 f_{d,p}(0)-f_{d,p}(h)
   &={}f_{d,p}(0)-f_{d,p}(\widehat h)
       +f_{d,p}(\widehat h)-f_{d,p}(h)\\
   &\geq n^{(p-4)/2}
       \left(\frac{c_1}{2}\widehat h^2+c_2(h^2-\widehat h^2)\right)\\
   &\geq c_0 n^{(p-4)/2}h^2,
 \end{aligned}
\]
where $c_0=\min\{c_1/2,c_2\}$. This proves the same lower bound
for every $0\leq h\leq(d-1)/2$.

Now let $C\subseteq\R^d$ be a nonempty closed convex cone other than
$\{0\}$ and $\R^d$. Put $h=|\delta(C)-d/2|$. Then $h\leq(d-1)/2$
and $M_p(C)\leq f_{d,p}(h)$ by~\eqref{eq:fixed-mean} and~\eqref{eq:polarity}.
Consequently,
\[
 M_p(\Lambda_d)-M_p(C)
 \geq f_{d,p}(0)-f_{d,p}(h)
 \geq c_0 n^{(p-4)/2}h^2 .
\]

For $C=\{0\}$ or $C=\R^d$ we have $M_p(C)=0$ and $h=d/2$.
Applying the estimate for circular cones to the halfspace, whose
statistical dimension is $d-1/2$, gives
\[
 M_p(\Lambda_d)\geq f_{d,p}(0)-f_{d,p}((d-1)/2)
 \geq c_0 n^{(p-4)/2}\left(\frac{d-1}{2}\right)^2.
\]
Since $(d-1)/2\geq d/4$, we can take $c_P=c_0/4$ in
both~\eqref{eq:large-p-concavity} and~\eqref{eq:large-p-loss}.
\end{proof}

\medskip
\noindent\textit{The order of the loss for circular cones.}
The lower bound in~\eqref{eq:large-p-loss} is sharp up to a constant
factor throughout the full range of statistical dimensions of circular
cones. Indeed, uniformly for $3\leq p\leq P$,
\begin{equation}\label{eq:large-p-loss-two-sided}
 f_{d,p}(0)-f_{d,p}(h)\asymp n^{(p-4)/2}h^2,
 \qquad 0\leq h\leq(d-1)/2 .
\end{equation}
To see the upper bound, observe that~\eqref{eq:large-p-derivative}
also gives $|f''_{d,p}(h)|\leq C_P n^{(p-4)/2}$ for $|h|\leq1/2$.
Integrating as in~\eqref{eq:large-p-loss-central} proves the upper
bound for $0\leq h\leq1/2$. For $h>1/2$, apply this bound at
$\widehat h$ and add the upper bound in~\eqref{eq:localization-gain}.
The sum is at most
$C_P n^{(p-4)/2}(\widehat h^2+h^2-\widehat h^2)=C_P n^{(p-4)/2}h^2$
after increasing $C_P$ if needed.

\medskip
It remains to determine the maximizing cones for $1\leq p<3$.
By Theorem~\ref{thm:localization} it suffices to study
$f_{d,p}$ on $[0,1/2]$, and we already know that $1/2$ cannot
be a maximizer. In the next section we use the variance $v_d(h)$
as the independent variable on this interval.

\section{Absolute central moments as functions of the variance}
\label{sec:variance}

\subsection{A quantitative form of Theorem~\ref{thm:variance}}
\label{subsec:variance-quantitative}

Fix $P>3$ and take $d$ sufficiently large. By
Theorem~\ref{thm:localization} and polarity, it suffices to maximize
$f_{d,p}(h)$ over $0\leq h\leq1/2$. Theorem~\ref{thm:exponents-at-least-three}
settles the case $3\leq p\leq P$. For $1\leq p\leq3$ we use the
variance $v_d(h)$ as the independent variable. By~\eqref{eq:variance-function},
\[
 G_{d,p}(v_d(h))=f_{d,p}(h),\qquad 0\leq h\leq1/2.
\]
As $h$ increases from $0$ to $1/2$, the variance decreases from the
right endpoint of $I_d=[v_d(1/2),v_d(0)]$ to its left endpoint.

Why is it useful to change the variable? The term
$-\lambda_{n,p}w_d(h^2)$ in~\eqref{eq:expansion-central} is affine
in the variance, since $w_d(h^2)=n(v_d(0)-v_d(h))$. Thus it
disappears when we differentiate twice with respect to the variance.
We shall see that the two periodic terms in~\eqref{eq:periodic-contribution}
then determine the sign of the second derivative.

Put $n=(d-2)/2$ and $y=h^2$. For any $s>0$ we write
\[
 \Phi_s(y)=B_s(d/2+\sqrt y),\qquad 0\leq y\leq1/4 .
\]
This is $\Phi_s^{\rm e}$ for even $d$ and $\Phi_s^{\rm o}$ for odd
$d$, in the notation of~\eqref{eq:two-periodic-functions}.
Derivatives of $\Phi_s$ are taken with respect to $y$, and
derivatives of $G_{d,p}$ with respect to the variance.

\begin{theorem}\label{thm:variance-quantitative}
Uniformly for $1\leq p\leq3$ and $0<h<1/2$, as $d\to\infty$,
\begin{equation}\label{eq:variance-second-expansion}
 \boxed{\begin{aligned}
 \frac{\sqrt{2\pi}}{n^{3/2}}G_{d,p}''(v_d(h))
  &={}\left(1-\frac1{4n}+O(n^{-2})\right)\Phi_p''(h^2)\\
  &\quad{}-\left(\frac1{2n}+O(n^{-2})\right)\Phi_{p+2}''(h^2).
 \end{aligned}}
\end{equation}
In particular, for all sufficiently large $d$, all $1\leq p\leq3$
and every $v$ in the interior of $I_d$,
\begin{align}
 \operatorname{sgn}G_{d,p}''(v)
   &=(-1)^d\operatorname{sgn}(p-2),\label{eq:variance-second-sign}\\
 |G_{d,p}''(v)|&\geq c\sqrt n\,|p-2|\label{eq:variance-second-lower}
\end{align}
with an absolute constant $c>0$.
\end{theorem}

The following table gives the signs of the two second derivatives
in~\eqref{eq:variance-second-expansion}, including the minus sign
in front of $\Phi_{p+2}''$. We prove these assertions in
Lemma~\ref{lem:variance-periodic}.
\begin{center}
\renewcommand{\arraystretch}{1.06}
\begin{tabular}{@{}l@{\qquad}cc@{\qquad}cc@{}}
\toprule
&\multicolumn{2}{c}{Even $d$}&\multicolumn{2}{c}{Odd $d$}\\
\cmidrule(r){2-3}\cmidrule(l){4-5}
Exponent & $\Phi_p''$ & $-\Phi_{p+2}''$ & $\Phi_p''$ & $-\Phi_{p+2}''$\\
\midrule
$p=1$      & $-$ & $-$ & $0$ & $+$\\
$1<p<2$    & $-$ & $-$ & $+$ & $+$\\
$p=2$      & $0$ & $0$ & $0$ & $0$\\
$2<p\leq3$ & $+$ & $+$ & $-$ & $-$\\
\bottomrule
\end{tabular}
\end{center}
Consider the case of odd $d$ and $p=1$. By~\eqref{eq:periodic-midpoint},
\[
 \Phi_1(y)-\Phi_1(0)=-y,\qquad
 \Phi_3(y)-\Phi_3(0)=\frac y4-\frac{y^2}2 .
\]
Thus $\Phi_1''=0$ and $\Phi_3''=-1$. The first term
in~\eqref{eq:variance-second-expansion} vanishes identically.
The second gives
\begin{equation}\label{eq:variance-mad-odd}
 G_{d,1}''(v)=\frac{\sqrt n}{2\sqrt{2\pi}}\bigl(1+O(n^{-1})\bigr)
 \qquad \bigl(v_d(1/2)<v<v_d(0)\bigr).
\end{equation}
This explains the strict convexity in the case left open by the
leading term in~\eqref{eq:two-periodic-terms}. It also shows that
the factor $\sqrt n$ in the uniform lower bound
\eqref{eq:variance-second-lower} has the correct order.

\subsection{The relation between the two periodic terms}
\label{subsec:variance-periodic}

We express $\Phi_{p+2}''$ as an integral of $\Phi_p'$. The same
identity gives the signs in the table and the bounds needed to
control the errors in~\eqref{eq:variance-second-expansion}.

\begin{lemma}\label{lem:variance-periodic}
For $1\leq p\leq3$ and $0<y<1/4$,
\begin{equation}\label{eq:variance-periodic-integral}
 \boxed{\displaystyle
 \Phi_{p+2}''(y)=\frac{(p+1)(p+2)}2
                  \int_0^1 t^2\Phi_p'(t^2y)\dd t .}
\end{equation}
For $p\ne2$, put $\sigma=(-1)^d\operatorname{sgn}(p-2)$. Then
\begin{equation}\label{eq:variance-periodic-signs}
 \sigma\Phi_p''(y)\geq0,\qquad -\sigma\Phi_{p+2}''(y)>0 .
\end{equation}
The function $y\mapsto|\Phi_{p+2}''(y)|$ is nonincreasing and
\begin{align}
 |\Phi_{p+2}''(y)|&\geq\frac{(p+1)(p+2)}6|\Phi_p'(y)|,
       \label{eq:variance-periodic-slope}\\
 |\Phi_{p+2}''(y)|&\geq c|p-2|.\label{eq:variance-periodic-lower}
\end{align}
In particular, uniformly for $1\leq p\leq3$ and $0<y<1/4$,
\begin{equation}\label{eq:variance-periodic-control}
 |p-2|+|\Phi_p(y)|+|\Phi_p'(y)|+|\Phi_{p+2}'(y)|
 \leq C|\Phi_{p+2}''(y)|.
\end{equation}
\end{lemma}

\begin{proof}
\noindent\textit{The integral identity.}
Put $h=\sqrt y$ and $g(t)=B_{p+2}(d/2+t)$. By~\eqref{eq:periodic-recurrence},
$g$ is twice continuously differentiable and
$g''(t)=(p+1)(p+2)B_p(d/2+t)$. Also $g$ is even, so $g'(0)=0$.
Thus $tg''(t)-g'(t)\to0$ as $t\downarrow0$, and
\eqref{eq:squared-displacement} gives
\[
 \begin{aligned}
 \Phi_{p+2}''(h^2)
 &=\frac{1}{4h^3}\int_0^h t g'''(t)\dd t\\
 &=\frac{(p+1)(p+2)}{4h^3}\int_0^h t B_p'(d/2+t)\dd t\\
 &=\frac{(p+1)(p+2)}{2h^3}\int_0^h t^2\Phi_p'(t^2)\dd t .
 \end{aligned}
\]
Only derivatives at $0<t<h$ occur in the integrals.
By~\eqref{eq:local-periodic} and symmetry, $B_p'(d/2+t)$ stays
bounded as $t\downarrow0$, even at $p=1$. Hence the integrals
converge. Substituting $t=hu$ proves~\eqref{eq:variance-periodic-integral}.

\medskip
\noindent\textit{Signs and monotonicity.}
For $p=2$ both $\Phi_2$ and $\Phi_4$ vanish. Suppose $p\ne2$.
By Proposition~\ref{prop:periodic-curvature}, $\sigma\Phi_p''\geq0$.
Moreover, $\Phi_p'(1/4-)=0$ whenever $B_p$ is differentiable at
$d/2+1/2$, by symmetry about this point. In these cases
$\sigma\Phi_p'$ is strictly increasing to zero. The only exception
is odd $d$ and $p=1$, when $\sigma=1$ and $\Phi_1'=-1$.
Thus $-\sigma\Phi_p'(y)=|\Phi_p'(y)|$ is positive and nonincreasing
for every $p\ne2$. By~\eqref{eq:variance-periodic-integral} the same holds
for $-\sigma\Phi_{p+2}''(y)$. This proves~\eqref{eq:variance-periodic-signs}.
Since $|\Phi_p'(t^2y)|\geq|\Phi_p'(y)|$ for $0<t<1$, integration
of $t^2$ gives~\eqref{eq:variance-periodic-slope}.

\medskip
\noindent\textit{The lower bound.}
It suffices to evaluate $|\Phi_{p+2}''|$ at $y=1/4$. Differentiating
$\Phi_{p+2}(h^2)=B_{p+2}(d/2+h)$ twice in $h$ gives
\[
 2\Phi_{p+2}'(y)+4y\Phi_{p+2}''(y)=(p+1)(p+2)\Phi_p(y).
\]
Since $\Phi_{p+2}'(1/4)=0$, we get
$\Phi_{p+2}''(1/4)=(p+1)(p+2)\Phi_p(1/4)$.
Here $\Phi_p(1/4)$ is $B_p(0)$ for odd $d$ and $B_p(1/2)$ for even
$d$. Separating even and odd indices in~\eqref{eq:periodic-recalled} gives
\[
 B_p(1/2)=-(1-2^{-p})B_p(0),\qquad
 \sup_{x\in\R}|B_p(x)|=|B_p(0)|\asymp |p-2|.
\]
Indeed, $|\sin(\pi p/2)|\asymp |p-2|$ on $[1,3]$ and the remaining
factors in $|B_p(0)|$ are bounded above and away from zero.
Since $1-2^{-p}\geq1/2$, we obtain~\eqref{eq:variance-periodic-lower}
and $|\Phi_p|\leq C|\Phi_{p+2}''|$.
Finally, monotonicity gives
$|\Phi_{p+2}'(y)|\leq(1/4-y)|\Phi_{p+2}''(y)|$ by integration up to
$1/4$. Together with~\eqref{eq:variance-periodic-slope} this proves
\eqref{eq:variance-periodic-control}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:variance-quantitative}}
\label{subsec:variance-second-proof}

Write
\[
 \mathcal V_d(y)=v_d(\sqrt y)=v_d(0)-\frac{w_d(y)}{n},\qquad
 \widetilde A_d(y)=A_d(\sqrt y),\qquad
 \widetilde R_{d,p}(y)=R^*_{d,p}(\sqrt y).
\]
By~\eqref{eq:variance-loss-estimate}, $w_d'(y)=1+O(e^{-cn})$ and
$w_d''(y)=O(e^{-cn})$. In particular, $\mathcal V_d'(y)<0$ for large
$d$. For $0<h<1/2$ none of the factors $|x-h|^p$ in~\eqref{eq:exact-sum}
vanishes. Thus $f_{d,p}$ is smooth there, and $G_{d,p}$ is smooth
in the interior of $I_d$.

For $j=0,1,2$ and $0\leq y\leq1/4$, we have
\[
 |\widetilde A_d^{(j)}(y)|\leq Cn^{-2},\qquad
 |\widetilde R_{d,p}^{(j)}(y)|\leq C|p-2|n^{-2}.
\]
Indeed, $A_d$ and $R^*_{d,p}$ are even. By~\eqref{eq:even-composition},
applied twice for $j=2$, the $j$th derivative after substitution of
$\sqrt y$ is bounded by $2^{-j}$ times the supremum of the derivative
of order $2j$ in $h$. Thus~\eqref{eq:central-amplitude-bounds}
and~\eqref{eq:central-error-bounds} suffice even at $y=0$.

Put
\[
 T_{d,p}(y)=\left(1-\frac1{4n}+\widetilde A_d(y)\right)\Phi_p(y)
            -\frac1{2n}\Phi_{p+2}(y)+\widetilde R_{d,p}(y).
\]
By~\eqref{eq:periodic-contribution} and~\eqref{eq:expansion-central},
\begin{equation}\label{eq:variance-expansion-y}
 \sqrt{2\pi n}\,\bigl(G_{d,p}(\mathcal V_d(y))-G_{d,p}(\mathcal V_d(0))\bigr)
 =T_{d,p}(y)-T_{d,p}(0)-\lambda_{n,p}w_d(y).
\end{equation}
For $0<y<1/4$ define
\begin{equation}\label{eq:variance-slope-definition}
 \boxed{\displaystyle
 \mathcal S_{d,p}(y)=\frac{\sqrt{2\pi n}}{w_d'(y)}
                       \frac{\mathrm d}{\mathrm dy} f_{d,p}(\sqrt y).}
\end{equation}
Dividing the derivative of~\eqref{eq:variance-expansion-y} by $w_d'(y)$
and using $\mathcal V_d'=-w_d'/n$, we obtain
\begin{equation}\label{eq:variance-slope-identities}
 \mathcal S_{d,p}(y)
 =-\sqrt{\frac{2\pi}{n}}G_{d,p}'(\mathcal V_d(y))
 =\frac{T_{d,p}'(y)}{w_d'(y)}-\lambda_{n,p}.
\end{equation}
The term $\lambda_{n,p}$ is independent of $y$. One more
differentiation, followed by division by $w_d'(y)$, therefore gives
\begin{equation}\label{eq:variance-chain}
 \frac{\sqrt{2\pi}}{n^{3/2}}G_{d,p}''(\mathcal V_d(y))
 =\frac{T_{d,p}''(y)}{w_d'(y)^2}
 -\frac{w_d''(y)T_{d,p}'(y)}{w_d'(y)^3}.
\end{equation}

At $p=2$ the assertions follow from $G_{d,2}(v)=v$ and $\Phi_2=\Phi_4=0$.
Let $p\ne2$ and $\sigma=(-1)^d\operatorname{sgn}(p-2)$. By~\eqref{eq:variance-periodic-control},
$|T_{d,p}'|\leq C|\Phi_{p+2}''|$. For the second derivative we have
\[
 \begin{aligned}
 T_{d,p}''
 &=\left(1-\frac1{4n}+\widetilde A_d\right)\Phi_p''
      -\frac1{2n}\Phi_{p+2}''
      +2\widetilde A_d'\Phi_p'+\widetilde A_d''\Phi_p
      +\widetilde R_{d,p}'' .
 \end{aligned}
\]
The last three terms are bounded in absolute value by
$Cn^{-2}(|\Phi_p'|+|\Phi_p|+|p-2|)\leq Cn^{-2}|\Phi_{p+2}''|$
by~\eqref{eq:variance-periodic-control}. The term involving $w_d''$
in~\eqref{eq:variance-chain} is $O(e^{-cn}|\Phi_{p+2}''|)$. Hence
\[
 \frac{\sqrt{2\pi}}{n^{3/2}}G_{d,p}''(\mathcal V_d(y))
 =\frac{1-1/(4n)+\widetilde A_d}{(w_d')^2}\Phi_p''
 -\frac{\Phi_{p+2}''}{2n(w_d')^2}
 +O\bigl(n^{-2}|\Phi_{p+2}''|\bigr).
\]
Since $\Phi_{p+2}''\ne0$ by~\eqref{eq:variance-periodic-lower}, we can
include the error in its coefficient. Now $\widetilde A_d=O(n^{-2})$
and $(w_d')^{-2}=1+O(e^{-cn})$ give~\eqref{eq:variance-second-expansion}.

For all sufficiently large $d$, the coefficient of $\Phi_p''$ in
\eqref{eq:variance-second-expansion} is positive and the coefficient
of $-\Phi_{p+2}''$ is at least $1/(4n)$. Consequently, by
\eqref{eq:variance-periodic-signs} and~\eqref{eq:variance-periodic-lower},
\[
 \sigma\,\frac{\sqrt{2\pi}}{n^{3/2}}G_{d,p}''(\mathcal V_d(y))
 \geq\frac1{4n}|\Phi_{p+2}''(y)|
 \geq \frac{c}{n}|p-2|.
\]
This proves~\eqref{eq:variance-second-sign} and~\eqref{eq:variance-second-lower},
completing the proof of Theorem~\ref{thm:variance-quantitative}.

Theorem~\ref{thm:variance} follows. Indeed, $G_{d,p}$ is continuous
on $I_d$ by~\eqref{eq:variance-function} and strict monotonicity of
$v_d$ on $[0,1/2]$. Strict convexity or concavity on the interior
extends to the closed interval, since equality at an interior point
of a nontrivial chord would force affinity on the whole chord.

\subsection{A criterion for the maximizing statistical dimension}
\label{subsec:variance-maximizer}

We now use $\mathcal S_{d,p}$ to decide whether the maximizing
displacement is larger than a prescribed $h$. By~\eqref{eq:variance-slope-definition},
for $0<h<1/2$,
\[
 f_{d,p}'(h)=\frac{2h\,w_d'(h^2)}{\sqrt{2\pi n}}\,\mathcal S_{d,p}(h^2).
\]
Thus $\mathcal S_{d,p}(h^2)$ has the sign of $f_{d,p}'(h)$.
By~\eqref{eq:variance-slope-identities},
\[
 \mathcal S_{d,p}'(y)
 =\frac{\sqrt{2\pi}}{n^{3/2}}w_d'(y)G_{d,p}''(\mathcal V_d(y)).
\]
Since $w_d'>0$, Theorem~\ref{thm:variance-quantitative} gives the
following behavior of $\mathcal S_{d,p}$ on $(0,1/4)$.
\begin{center}
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{@{}l@{\qquad\qquad}c@{\qquad\qquad}c@{}}
\toprule
Exponent & Even $d$ & Odd $d$\\
\midrule
$1\leq p<2$ & Strictly decreasing & Strictly increasing\\
$p=2$ & Constant & Constant\\
$2<p\leq3$ & Strictly increasing & Strictly decreasing\\
\bottomrule
\end{tabular}
\end{center}
In every case, the left limit at $1/4$ is strictly negative. Indeed,
by~\eqref{eq:localization-endpoint},
\[
 \mathcal S_{d,p}(1/4-)
 =\frac{\sqrt{2\pi n}}{w_d'(1/4)}f_{d,p}'(1/2-)<0 .
\]
Here the derivative from the left is the limit of the derivatives
for $h<1/2$, as follows term by term from~\eqref{eq:exact-sum}.

\begin{corollary}\label{cor:variance-maximizer}
For all sufficiently large $d$ and every $1\leq p\leq3$, all cones
$C$ maximizing $M_p$ have the same absolute displacement
$h_{d,p}=|\delta(C)-d/2|$. For every $0\leq h<1/2$,
\begin{equation}\label{eq:displacement-test}
 \boxed{\displaystyle
 h_{d,p}>h\quad\Longleftrightarrow\quad\mathcal S_{d,p}(h^2)>0,}
\end{equation}
where $\mathcal S_{d,p}(0)$ denotes the right limit, possibly $+\infty$.
More precisely,
\begin{enumerate}
\item[\textup{(a)}] If $d$ is even, then $0<h_{d,p}<1/2$ for
$1\leq p<2$ and $h_{d,p}=0$ for $2\leq p\leq3$.
\item[\textup{(b)}] If $d$ is odd, then $h_{d,p}=0$ for
$1\leq p\leq2$ and for $p=3$.
\end{enumerate}
For odd $d$ and $2<p<3$,
\begin{equation}\label{eq:odd-curvature-test}
 \boxed{\displaystyle
 h_{d,p}>0\quad\Longleftrightarrow\quad F_{d,p}''(0)>0,}
\end{equation}
where $F_{d,p}(t)=M_p(K_{\pi/4+t})$.
Whenever $h_{d,p}>0$, it is the unique solution $h\in(0,1/2)$ of
\begin{equation}\label{eq:maximizer-equation}
 \mathcal S_{d,p}(h^2)=0 .
\end{equation}
In this case the maximizing cones form a polar pair and $F_{d,p}$
has a strict local minimum at zero. If $h_{d,p}=0$, the Lorentz
cone is the unique maximizer up to orthogonal transformations.
For each such $d$, the function $p\mapsto h_{d,p}$ is continuous
on $[1,3]$.
\end{corollary}

\begin{proof}
\noindent\textit{The sign of the derivative.}
By Theorem~\ref{thm:localization} it suffices to find all maximizers
of $f_{d,p}$ on $[0,1/2]$. If $\mathcal S_{d,p}$ is increasing or
constant, its negative limit at $1/4$ makes it strictly negative
throughout $(0,1/4)$. Then $f_{d,p}$ is strictly decreasing.

Suppose $\mathcal S_{d,p}$ is strictly decreasing. If
$\mathcal S_{d,p}(0+)\leq0$, then again $f_{d,p}$ is strictly
decreasing, including when the limit is zero. If
$\mathcal S_{d,p}(0+)>0$, continuity and the negative limit at
$1/4$ give a unique zero $y_*$ in $(0,1/4)$. In this case $f_{d,p}$
is strictly increasing on $[0,\sqrt{y_*}]$ and strictly decreasing
on $[\sqrt{y_*},1/2]$.

Thus in every case there is a unique maximizing displacement.
The sign of $\mathcal S_{d,p}(h^2)$ is positive precisely for
$0\leq h<h_{d,p}$, proving~\eqref{eq:displacement-test}
and~\eqref{eq:maximizer-equation}. By polarity and strict monotonicity
of $\alpha\mapsto\delta(K_\alpha)$, a positive displacement gives
exactly two complementary maximizing angles, with a strict local
minimum at $\pi/4$. Displacement zero gives only $\pi/4$.

\medskip
\noindent\textit{The limit at zero in even dimensions.}
For $2\leq p\leq3$ the table gives $h_{d,p}=0$. By~\eqref{eq:exact-sum},
$f_{d,p}$ is even and twice continuously differentiable near zero.
Thus $f_{d,p}'(h)/(2h)\to f_{d,p}''(0)/2$, so $\mathcal S_{d,p}(0+)$ is finite.
For $1\leq p<2$ the summand $q_0(r_d(h))|h|^p$ has a smooth even
coefficient with $q_0(0)>0$ by~\eqref{eq:interior-weights}.
Thus $q_0(r_d(h))=q_0(0)+O_d(h^2)$ and its derivative is $O_d(h)$.
The sum over $x\ne0$ is smooth and even near zero. Its derivative
is therefore $O_{d,p}(h)$. Differentiating for $h>0$ gives
\[
 \frac{f_{d,p}'(h)}{2h}
 =\frac p2 q_0(0)h^{p-2}+O_{d,p}(1)\longrightarrow+\infty .
\]
Since $w_d'(0)>0$, this gives $\mathcal S_{d,p}(0+)=+\infty$,
proving~\textup{(a)}.

\medskip
\noindent\textit{The limit at zero in odd dimensions.}
All indices in~\eqref{eq:exact-sum} are half-integers, so $f_{d,p}$ is
smooth and even near zero for all $1\leq p\leq3$. Hence $f_{d,p}(\sqrt y)$
is smooth up to $y=0$ by~\eqref{eq:even-composition}. Since
$\mathcal V_d'(0)<0$, the function $G_{d,p}$ is smooth up to
$v_d(0)$ from the left. By~\eqref{eq:variance-slope-identities}
and the Taylor expansion used in~\eqref{eq:variance-slope},
\[
 \mathcal S_{d,p}(0+)
 =-\sqrt{\frac{2\pi}{n}}\,\frac{F_{d,p}''(0)}{F_{d,2}''(0)}.
\]
By~\eqref{eq:strict-variance-curvature} the denominator is strictly
negative. This proves~\eqref{eq:odd-curvature-test} for $2<p<3$.
For $1\leq p\leq2$ the table gives $h_{d,p}=0$, and for $p=3$
this follows from Theorem~\ref{thm:exponents-at-least-three}.

\medskip
\noindent\textit{Continuity in the exponent.}
Fix $d$ and let $p_j\to p$ in $[1,3]$. Every subsequence of
$h_{d,p_j}$ has a further subsequence converging to some
$h_*\in[0,1/2]$. For any $h\in[0,1/2]$, pass to the limit along
this subsequence in
\[
 f_{d,p_j}(h_{d,p_j})\geq f_{d,p_j}(h).
\]
Joint continuity in the exponent and displacement follows from
the finite sum~\eqref{eq:exact-sum}. Hence $h_*$ maximizes $f_{d,p}$,
so $h_*=h_{d,p}$ by uniqueness. This proves $h_{d,p_j}\to h_{d,p}$.
\end{proof}

\medskip
\noindent\textit{What happens when the second derivative vanishes?}
Let $d$ be sufficiently large and odd, and suppose $2<p<3$ and
$F_{d,p}''(0)=0$. By~\eqref{eq:odd-curvature-test} the Lorentz cone
is the unique maximizer up to orthogonal transformations. We can
also determine the first nonzero term in the change of the moment
as the angle moves away from $\pi/4$.

By~\eqref{eq:variance-slope}, $G_{d,p}'(v_d(0)-)=0$. Since
$F_{d,2}(t)-v_d(0)=F_{d,2}''(0)t^2/2+o(t^2)$, Taylor's formula
from the left at $v_d(0)$ gives
\[
 F_{d,p}(t)-F_{d,p}(0)
 =G_{d,p}(F_{d,2}(t))-G_{d,p}(v_d(0))
 =\frac18 G_{d,p}''(v_d(0)-)\bigl(F_{d,2}''(0)\bigr)^2t^4+o(t^4).
\]
Since $F_{d,p}$ is smooth and even near zero, the coefficient of
$t^4$ is $F_{d,p}^{(4)}(0)/24$. Hence
\begin{equation}\label{eq:fourth-at-transition}
 \boxed{\displaystyle
 F_{d,p}^{(4)}(0)=3G_{d,p}''(v_d(0)-)\bigl(F_{d,2}''(0)\bigr)^2<0.}
\end{equation}
Indeed, by~\eqref{eq:variance-second-sign} and~\eqref{eq:variance-second-lower},
$G_{d,p}''(v)\leq-c\sqrt n\,(p-2)$ throughout the interior of $I_d$.
The bound persists in the limit $v\uparrow v_d(0)$, and
$F_{d,2}''(0)\ne0$ by~\eqref{eq:strict-variance-curvature}.

In the next section we shall identify the two zeros of
$p\mapsto F_{d,p}''(0)$ in $(2,3)$ with the transition exponents
$\ell_d$ and $u_d$ in Theorem~\ref{thm:bounded}. Thus
\eqref{eq:fourth-at-transition} applies at both transitions.

\section{Dependence of the maximizing cones on the exponent and the dimension}
\label{sec:motion}

\subsection{A criterion for comparing the maximizing displacement with a
prescribed number}\label{subsec:motion-criterion}

Throughout this section $d$ is sufficiently large and $1\leq p\leq3$,
unless otherwise specified. Fix $0\leq h<1/2$. For which exponents
$p$ is the maximizing displacement $h_{d,p}$ larger than $h$? In
Figure~\ref{fig:motion} we are asking where the upper curve lies
above the horizontal line at height $h$. For $h=0$ we are asking
when the Lorentz cone fails to maximize $M_p$.

By Corollary~\ref{cor:variance-maximizer}, we need only consider
the following ranges, in which we include $p=2$ for comparison.
\begin{equation}\label{eq:motion-ranges}
 \begin{array}{lll}
 d\text{ even},&1\leq p\leq2,&0<h<1/2,\\
 d\text{ odd}, &2\leq p\leq3,&0\leq h<1/2.
 \end{array}
\end{equation}
For even $d$ the answer at $h=0$ is already known from
Corollary~\ref{cor:variance-maximizer}\textup{(a)}.
In this case $h_{d,p}>0$ precisely for $1\leq p<2$.

Put $n=(d-2)/2$ and $y=h^2$. Recall the notation of
Subsection~\ref{subsec:variance-second-proof},
\[
 \Phi_p(y)=B_p(d/2+\sqrt y),\qquad
 \widetilde A_d(y)=A_d(\sqrt y),\qquad
 \widetilde R_{d,p}(y)=R^*_{d,p}(\sqrt y).
\]
With primes denoting derivatives in $y$, put
\begin{align}
 N_d(p,h)&=\frac1p\left[
 \left(1-\frac1{4n}+\widetilde A_d(y)\right)\Phi_p'(y)
              -\frac1{2n}\Phi_{p+2}'(y)\right],\label{eq:motion-N}\\
 D_d(p,h)&=\frac1p\left[
 \lambda_{n,p}w_d'(y)-\widetilde A_d'(y)\Phi_p(y)
                  -\widetilde R_{d,p}'(y)\right].\label{eq:motion-D}
\end{align}
We have grouped the two derivatives $\Phi_p'$ and $\Phi_{p+2}'$
in $N_d$ because both vanish at $y=1/4$. Since $w_d'$ differs from one by an exponentially small quantity
by~\eqref{eq:variance-loss-estimate}, the leading term in $D_d$ is
$\lambda_{n,p}/p$, independent of $h$. The factor $1/p$ allows
us to use~\eqref{eq:periodic-slope} directly. By~\eqref{eq:variance-slope-identities},
\begin{equation}\label{eq:motion-difference}
 \frac{w_d'(h^2)}p\,\mathcal S_{d,p}(h^2)=N_d(p,h)-D_d(p,h).
\end{equation}
At $h=0$ in odd dimensions the identity holds by continuity.
We shall prove that $D_d(p,h)>0$. Since $w_d'>0$, it follows
from~\eqref{eq:displacement-test} that
\begin{equation}\label{eq:motion-criterion}
 \boxed{\displaystyle
 \mathcal Q_d(p,h):=\frac{N_d(p,h)}{D_d(p,h)},\qquad
 h_{d,p}>h\ \Longleftrightarrow\ \mathcal Q_d(p,h)>1.}
\end{equation}
For $h>0$, the proof of Corollary~\ref{cor:variance-maximizer}
also gives
\begin{equation}\label{eq:motion-equality}
 h_{d,p}=h\quad\Longleftrightarrow\quad\mathcal Q_d(p,h)=1.
\end{equation}

\begin{theorem}\label{thm:motion-quotient}
For all sufficiently large $d$, the quotient in~\eqref{eq:motion-criterion}
has the following properties in the ranges~\eqref{eq:motion-ranges}.

\smallskip
\noindent\textup{(a)} For even $d$ and each fixed $h$, the function
$p\mapsto\mathcal Q_d(p,h)$ is strictly decreasing on $[1,2]$.

\smallskip
\noindent\textup{(b)} For odd $d$ and each fixed $h$, this function
has exactly one stationary point $p_d(h)\in(2,3)$. It is strictly
increasing on $[2,p_d(h)]$ and strictly decreasing on $[p_d(h),3]$.
Moreover, $\partial_p^2\mathcal Q_d(p_d(h),h)<0$.

\smallskip
\noindent\textup{(c)} Uniformly for $p\ne2$ in~\eqref{eq:motion-ranges},
\begin{equation}\label{eq:motion-dimension}
 \boxed{\displaystyle
 \frac{\mathcal Q_{d+2}(p,h)}{\mathcal Q_d(p,h)}
 =1+\frac{3-p}{2n}+O(n^{-2}).}
\end{equation}
\end{theorem}

For example, in odd dimensions Theorem~\ref{thm:motion-quotient}\textup{(b)}
implies that the set of exponents for which $h_{d,p}>h$ is an
interval or is empty. We will first use this observation at $h=0$
and then at every positive height below the largest displacement.

\subsection{Estimates for the numerator and denominator}
\label{subsec:motion-estimates}

Put
\[
 z=\frac12-h,\qquad L=\frac12\log n .
\]
The number $z$ is the distance from $h$ to the right endpoint of
the interval of displacements. Both terms in~\eqref{eq:motion-N}
vanish there. We keep track of $z$ because we shall need estimates
even when $h$ is arbitrarily close to $1/2$.

\begin{lemma}\label{lem:motion-estimates}
Uniformly in~\eqref{eq:motion-ranges}, as $d\to\infty$,
\begin{align}
 D_d(p,h)&=\frac{b_p}{p}n^{(p-3)/2}\bigl(1+O(n^{-1})\bigr),
   \label{eq:motion-D-size}\\
 \frac{\partial_p D_d}{D_d}&=L+O(1),\qquad
 \frac{\partial_p^2 D_d}{D_d}=L^2+O(L),
   \label{eq:motion-D-derivatives}\\
 N_d(p,h)&=\frac{\Phi_p'(h^2)}p\bigl(1+O(n^{-1})\bigr)
           \ \geq\ c|p-2|z .
   \label{eq:motion-N-size}
\end{align}
The second derivative of the numerator with respect to the exponent
satisfies
\begin{equation}\label{eq:motion-N-derivatives}
 \boxed{\begin{aligned}
 \partial_p^2 N_d(p,h)&\geq -Cz &&\text{for even }d,\\
 \partial_p^2 N_d(p,h)&\leq  Cz &&\text{for odd }d .
 \end{aligned}}
\end{equation}
Finally, keeping $p$ and $h$ fixed, we have
\begin{align}
 \frac{D_{d+2}(p,h)}{D_d(p,h)}
    &=1+\frac{p-3}{2n}+O(n^{-2}),\label{eq:motion-D-diff}\\
 \frac{N_{d+2}(p,h)}{N_d(p,h)}
    &=1+O(n^{-2})\qquad(p\ne2).\label{eq:motion-N-diff}
\end{align}
\end{lemma}

\begin{proof}
\noindent\textit{The denominator.}
Put $r=(p-3)/2$. Substituting~\eqref{eq:quadratic-coefficient}
into~\eqref{eq:motion-D}, we obtain
\begin{equation}\label{eq:motion-D-expansion}
 D_d(p,h)=\frac{b_p}p n^r\left(1-\frac{\kappa_p}{n}\right)+E_d(p,h),
 \qquad
 E_d=\frac{\lambda_{n,p}(w_d'-1)-\widetilde A_d'\Phi_p
                         -\widetilde R_{d,p}'}p .
\end{equation}
For $k=0,1,2$,
\begin{equation}\label{eq:motion-D-error}
 |\partial_p^k E_d|\leq C\frac{(1+L)^k}{n^2},
 \qquad |\Delta_2 E_d|\leq \frac C{n^3}.
\end{equation}
Indeed, $w_d'-1$ is exponentially small by~\eqref{eq:variance-loss-estimate}.
In~\eqref{eq:periodic-recalled} the series for $\Phi_p$ and its first
two derivatives in $p$ are bounded in absolute value by a constant
times $\sum_{m\geq1}(1+\log^2m)/m^2$. The function $\Phi_p$ is
unchanged when $d$ increases by two. Applying~\eqref{eq:even-composition}
to~\eqref{eq:central-amplitude-bounds}--\eqref{eq:central-exponent-bounds}
gives
\[
 |\widetilde A_d'|+n|\Delta_2\widetilde A_d'|\leq Cn^{-2},\qquad
 |\partial_p^k\widetilde R_{d,p}'|
 +n|\Delta_2\partial_p^k\widetilde R_{d,p}'|
 \leq C(1+L)^k n^{-2}.
\]
Substitution in~\eqref{eq:motion-D-expansion} proves~\eqref{eq:motion-D-error}.

Since $n^r\geq n^{-1}$ and $b_p/p$ is positive and smooth on $[1,3]$,
we obtain~\eqref{eq:motion-D-size}. In particular, $D_d\asymp n^r$.
Each differentiation of $n^r$ in $p$ contributes a factor $L$.
The product rule in~\eqref{eq:motion-D-expansion} gives, for $k=1,2$,
\[
 \partial_p^k D_d-L^kD_d
 =O\bigl(n^r L^{k-1}+L^k n^{-2}\bigr)=O(n^r L^{k-1}).
\]
Division by $D_d$ proves~\eqref{eq:motion-D-derivatives}.
To compare dimensions, use
\[
 (n+1)^r=n^r\left(1+\frac r n+O(n^{-2})\right),\qquad
 \frac{\kappa_p}{n+1}-\frac{\kappa_p}n=O(n^{-2}).
\]
Thus $\Delta_2 D_d=(r/n)D_d+O(n^{r-2})$, since both $\Delta_2 E_d$
and $E_d/n$ are $O(n^{-3})$. This proves~\eqref{eq:motion-D-diff}.

\medskip
\noindent\textit{The numerator.}
In both ranges~\eqref{eq:motion-ranges} we have $\Phi_p'(1/4)=0$
by symmetry. By Proposition~\ref{prop:periodic-curvature} and
\eqref{eq:periodic-even-curvature}--\eqref{eq:periodic-odd-curvature},
$-\Phi_p''(u)\geq c|p-2|$ for $0<u<1/4$. In the odd case we have
used $p-1\geq1$. Consequently,
\begin{equation}\label{eq:motion-Phi-lower}
 \Phi_p'(h^2)=\int_{h^2}^{1/4}(-\Phi_p''(u))\dd u
 \geq c|p-2|(1/4-h^2)\geq c'|p-2|z .
\end{equation}

We next show that
\begin{equation}\label{eq:motion-Phi-upper}
 |\Phi_{p+2}'(h^2)|\leq C|p-2|z,\qquad
 |\partial_p^k\Phi_{p+2}'(h^2)|\leq Cz\quad(k=1,2).
\end{equation}
Write $g_p(t)=B_{p+2}(d/2+t)$. By~\eqref{eq:periodic-recurrence},
$g_p''(t)=(p+1)(p+2)B_p(d/2+t)$, so $g_p''$ and its first two
derivatives in $p$ are uniformly bounded. Since $g_p'(0)=g_p'(1/2)=0$,
integration from the nearer endpoint gives
\[
 |\partial_p^k g_p'(h)|\leq C\min(h,z)\qquad(k=0,1,2).
\]
For $0<h\leq1/4$ we have $z\geq1/4$, while for $1/4\leq h<1/2$
we have $1/h\leq4$. Thus in both cases
\[
 |\partial_p^k\Phi_{p+2}'(h^2)|
 =\frac{|\partial_p^k g_p'(h)|}{2h}
 \leq C\frac{\min(h,z)}h\leq4Cz .
\]
In odd dimensions this
extends to $h=0$ by~\eqref{eq:even-composition}. Since $\Phi_4=0$,
the mean value theorem in $p$ gives the extra factor $|p-2|$ for
$k=0$. This proves~\eqref{eq:motion-Phi-upper}.

By~\eqref{eq:motion-Phi-lower} and~\eqref{eq:motion-Phi-upper},
$|\Phi_{p+2}'(h^2)|\leq C\Phi_p'(h^2)$. Substitution
into~\eqref{eq:motion-N} proves~\eqref{eq:motion-N-size}. Moreover,
$\Delta_2\widetilde A_d=O(n^{-3})$ by~\eqref{eq:central-amplitude-bounds}.
When $d$ increases by two, the argument $d/2+h$ increases by one.
Periodicity therefore gives the exact difference
\[
 p\,\Delta_2 N_d
 =\left(\frac1{4n(n+1)}+\Delta_2\widetilde A_d\right)\Phi_p'(h^2)
  +\frac{\Phi_{p+2}'(h^2)}{2n(n+1)}.
\]
It follows that $|\Delta_2 N_d|\leq Cn^{-2}\Phi_p'(h^2)$.
For $p\ne2$, division by $N_d$ now gives~\eqref{eq:motion-N-diff}.

\medskip
\noindent\textit{Why the two one-sided estimates hold.}
In~\eqref{eq:motion-N} the coefficient of $\Phi_p'(y)/p$ is positive,
bounded and independent of $p$. By~\eqref{eq:motion-Phi-upper}, the
second derivative in $p$ of the other term is $O(z/n)$. Thus it
suffices to prove~\eqref{eq:motion-N-derivatives} for $\Phi_p'(h^2)/p$.

In even dimensions, \eqref{eq:periodic-slope} gives
\begin{equation}\label{eq:motion-even-slope}
 \frac{\Phi_p'(h^2)}p
 =\frac12\bigl(h^{p-2}-1+(p-2)C(p,h)\bigr).
\end{equation}
For $h\leq1/4$, differentiating twice in $p$ gives
$h^{p-2}\log^2h/2+O(1)$ by the smoothness of $C$. The first term
can be arbitrarily large, but it is nonnegative. Since $z\geq1/4$,
the required lower bound follows. For $h\geq1/4$,
the left-hand side is smooth up to $h=1/2$ and vanishes there for
every $p$. Its second derivative in $p$ is therefore $O(z)$.

In odd dimensions, reflection about the nearest integer gives
$B_p'(d/2+h)=-B_p'(z)$. Thus for $h>0$,
\begin{equation}\label{eq:motion-odd-slope}
 \frac{\Phi_p'(h^2)}p
 =\frac{z}{2h}\bigl(1-z^{p-2}-(p-2)C(p,z)\bigr).
\end{equation}
For $h\geq1/4$, differentiating the term $-z^{p-1}/(2h)$ twice
in $p$ gives $-z^{p-1}\log^2z/(2h)\leq0$. The other terms contribute
$O(z)$. For $h\leq1/4$, the arguments $1/2+h$ stay
away from the integers. Smoothness and~\eqref{eq:even-composition}
give a uniform bound, which suffices since $z\geq1/4$.
\end{proof}

\subsection{Dependence on the exponent for a fixed displacement}
\label{subsec:motion-fixed-h}

By~\eqref{eq:motion-D-size}, $D_d(p,h)>0$ for large $d$. This
justifies~\eqref{eq:motion-criterion} and~\eqref{eq:motion-equality}.
Combining~\eqref{eq:motion-D-size} and~\eqref{eq:motion-N-size}
also gives the approximation
\begin{equation}\label{eq:motion-approximation}
 \boxed{\displaystyle
 \mathcal Q_d(p,h)=\frac{\Phi_p'(h^2)}{b_p}\,
              n^{(3-p)/2}\bigl(1+O(n^{-1})\bigr).}
\end{equation}
We will use~\eqref{eq:motion-approximation} to locate the transition
exponents and the largest displacement. To determine the signs of
derivatives we use the bounds in Lemma~\ref{lem:motion-estimates}.

\begin{proof}[Proof of Theorem~\ref{thm:motion-quotient}]
Part~\textup{(c)} follows by dividing~\eqref{eq:motion-N-diff}
by~\eqref{eq:motion-D-diff}. For parts~\textup{(a)} and~\textup{(b)}
fix $d$ and $h$ and write $N(p)=N_d(p,h)$, $D(p)=D_d(p,h)$ and
$Q(p)=N(p)/D(p)$. In this proof primes denote derivatives in $p$.

\medskip
\noindent\textit{An estimate for both parities.}
We have $N(2)=0$ since $\Phi_2=\Phi_4=0$. Let $p\ne2$ and put
$q=p-2$. Taylor's formula gives, for some $\xi$ between $2$ and $p$,
\[
 0=N(2)=N(p)-qN'(p)+\frac{q^2}{2}N''(\xi).
\]
For even $d$ we have $q<0$ and use the lower bound on $N''$ in
\eqref{eq:motion-N-derivatives}. For odd $d$ we have $q>0$ and use
the upper bound. In either case $qN''(\xi)\leq C|q|z$.
Since $N(p)\geq c|q|z$ by~\eqref{eq:motion-N-size}, it follows that
\[
 \frac{N'(p)}{N(p)}
 =\frac1q+\frac{qN''(\xi)}{2N(p)}
 \leq\frac1{p-2}+C.
\]
Subtracting $D'(p)/D(p)$ and using~\eqref{eq:motion-D-derivatives},
we obtain
\begin{equation}\label{eq:motion-log-slope}
 \boxed{\displaystyle
 \frac{Q'(p)}{Q(p)}\leq\frac1{p-2}-L+C.}
\end{equation}
For $1\leq p<2$ this is strictly negative for all sufficiently large
$d$. Since $Q(2)=0$ and $Q(p)>0$ for $p\ne2$, this proves~\textup{(a)}.

\medskip
\noindent\textit{Every stationary point in odd dimensions is a strict maximum.}
For odd $d$, \eqref{eq:motion-N-size} gives $N'(2)\geq cz>0$ by
right differentiation. Thus $Q'(2)>0$, whereas $Q'(3)<0$
by~\eqref{eq:motion-log-slope}. At any stationary point $p\in(2,3)$,
\begin{equation}\label{eq:motion-stationary}
 p-2\leq\frac1{L-C},\qquad \frac{N'(p)}{N(p)}=\frac{D'(p)}{D(p)}=L+O(1).
\end{equation}
We claim that $N(p)\geq c'z/L$ at any such point. The estimate
$N(p)\geq c(p-2)z$ alone would be insufficient if $p-2$ were much
smaller than $1/L$. Instead, apply it at $p+1/L$, which is less
than $3$ for large $d$ by~\eqref{eq:motion-stationary}. We can
compare the two values of $N$ since we know $N'(p)/N(p)$. By
\eqref{eq:motion-N-size}, Taylor's formula and~\eqref{eq:motion-N-derivatives},
\[
 \frac{cz}{L}\leq N(p+1/L)
 \leq N(p)+\frac{N'(p)}L+\frac{Cz}{L^2}
 =\bigl(2+O(L^{-1})\bigr)N(p)+\frac{Cz}{L^2}.
\]
For large $L$, the last term is at most $cz/(2L)$. This proves the
claim. Consequently $N''(p)/N(p)\leq C'L$ by~\eqref{eq:motion-N-derivatives},
whereas $D''(p)/D(p)=L^2+O(L)$ by~\eqref{eq:motion-D-derivatives}. Differentiating
$N=QD$ twice and using $Q'(p)=0$ now gives
\begin{equation}\label{eq:motion-stationary-curvature}
 \frac{Q''(p)}{Q(p)}
 =\frac{N''(p)}{N(p)}-\frac{D''(p)}{D(p)}
 \leq -L^2+O(L)<0 .
\end{equation}
There is at least one stationary point by the endpoint signs.
Between two strict local maxima there would be an interior minimum,
contradicting~\eqref{eq:motion-stationary-curvature}. Hence the derivative
is positive to the left of the unique stationary point and negative to
its right. This proves~\textup{(b)}.
\end{proof}

\subsection{The two transition exponents in odd dimensions}
\label{subsec:motion-transitions}

\begin{proof}[Proof of Theorem~\ref{thm:bounded}]
Fix $P>3$ and take $d$ sufficiently large. Theorem~\ref{thm:exponents-at-least-three}
settles $3\leq p\leq P$. By Corollary~\ref{cor:variance-maximizer},
it remains to decide when $h_{d,p}>0$ for odd $d$ and $2<p<3$.

\medskip
\noindent\textit{The equation for the transition exponents.}
For odd $d$ we have $\Phi_p'(0)=B_p''(1/2)/2$
by~\eqref{eq:even-composition}. Hence~\eqref{eq:motion-approximation}
becomes
\begin{equation}\label{eq:motion-origin}
 \mathcal Q_d(p,0)=a(p)n^{(3-p)/2}\bigl(1+O(n^{-1})\bigr),
 \qquad a(p):=\frac{B_p''(1/2)}{2b_p}.
\end{equation}
By Proposition~\ref{prop:local-periodic} the function $a$ is smooth
on $[2,3]$. It is positive on $(2,3]$ by~\eqref{eq:motion-Phi-lower}.
Since $b_2=\sqrt{2\pi}$ and $b_3=6$, we have
\begin{equation}\label{eq:motion-origin-values}
 a(2)=0,\qquad
 a'(2)=\frac{\log2}{\sqrt{2\pi}},\qquad a(3)=\frac1{24}.
\end{equation}
Indeed, $B_2=0$, the derivative in $p$ of $B_p''(1/2)$ at $2$ is
$2\log2$ by~\eqref{eq:periodic-log}, and $B_3''(1/2)=1/2$
by~\eqref{eq:periodic-midpoint}.

Thus $\mathcal Q_d(2,0)=0$, $\mathcal Q_d(3,0)\to1/24$ and
$\mathcal Q_d(p,0)\to\infty$ for each fixed $2<p<3$.
In particular, for all sufficiently large odd $d$,
\[
 \mathcal Q_d(2,0)<1,\qquad
 \mathcal Q_d(5/2,0)>1,\qquad
 \mathcal Q_d(3,0)<1 .
\]
By Theorem~\ref{thm:motion-quotient}\textup{(b)}, the equation
$\mathcal Q_d(p,0)=1$ has precisely two solutions
$2<\ell_d<5/2<u_d<3$. One lies to the left of $p_d(0)$ and the
other to its right. The derivative in $p$ is therefore positive at
$\ell_d$ and negative at $u_d$.
By~\eqref{eq:motion-criterion} and Corollary~\ref{cor:variance-maximizer}\textup{(b)},
\begin{equation}\label{eq:motion-interval}
 h_{d,p}>0\quad\Longleftrightarrow\quad
 \ell_d<p<u_d\qquad(d\text{ odd},\ 1\leq p\leq3).
\end{equation}
Every fixed $p\in(2,3)$ eventually belongs to this interval, so
$\ell_d\to2$ and $u_d\to3$. This proves~\eqref{eq:bounded}.
The assertions about the maximizing cones, including uniqueness
at the endpoints and~\eqref{eq:half-bound}, follow from
Corollary~\ref{cor:variance-maximizer}.

\medskip
\noindent\textit{The lower endpoint.}
For fixed $s>0$, substitution of $p=2+s/\sqrt n$
into~\eqref{eq:motion-origin} gives
\[
 \mathcal Q_d(2+s/\sqrt n,0)
 =\left(a'(2)s+O(n^{-1/2})\right)e^{-sL/\sqrt n}
       \bigl(1+O(n^{-1})\bigr)\longrightarrow a'(2)s .
\]
Taking $s>1/a'(2)$ gives $0<\ell_d-2<s/\sqrt n$ for large $d$.
Thus $e^{-(\ell_d-2)L}=1+O(L/\sqrt n)$. Returning
to~\eqref{eq:motion-origin} at $p=\ell_d$ and expanding $a$ at $2$,
we obtain
\[
 1=a'(2)\sqrt n\,(\ell_d-2)+O(L/\sqrt n),\qquad
 \ell_d=2+\frac{\sqrt{2\pi}}{(\log2)\sqrt n}
                   +O\left(\frac{\log n}{n}\right).
\]
This proves~\eqref{eq:lower-transition}.

\medskip
\noindent\textit{The upper endpoint.}
Put $q=3-u_d$. Taking logarithms in~\eqref{eq:motion-origin}
at $p=u_d$ gives
\begin{equation}\label{eq:motion-upper-log}
 qL=-\log a(3-q)+O(n^{-1})
    =\log24+q(\log a)'(3)+O(q^2+n^{-1}).
\end{equation}
Since $q\to0$, we first obtain $qL\to\log24$. Substituting
$q=O(L^{-1})$ into the right-hand side gives
\[
 q=\frac{\log24}{L}+O(L^{-2}),\qquad
 u_d=3-\frac{2\log24}{\log n}
          +O\left(\frac1{(\log n)^2}\right),
\]
proving~\eqref{eq:upper-transition}. We also record the next term
for Section~9. Divide~\eqref{eq:motion-upper-log} by $q$. The
error becomes $O(q+1/(nq))=o(1)$. Since $2L=\log n$ and
$\log d=\log n+\log2+o(1)$, we get
\begin{equation}\label{eq:motion-upper-refined}
 \boxed{\displaystyle
 \log d=\frac{2\log24}{3-u_d}+\log2+2(\log a)'(3)+o(1).}
\end{equation}
We will evaluate the constant in~\eqref{eq:motion-upper-refined}
when proving~\eqref{eq:refined-upper}.
\end{proof}

\medskip
\noindent\textit{How the displacement depends on the exponent.}
We now prove the monotonicity assertions of Theorem~\ref{thm:motion}.
By Corollary~\ref{cor:variance-maximizer}, $p\mapsto h_{d,p}$ is
continuous. Suppose first that $d$ is even. For $1\leq p_1<p_2<2$
take $h=h_{d,p_2}>0$. By Theorem~\ref{thm:motion-quotient}\textup{(a)}
and~\eqref{eq:motion-equality},
\[
 \mathcal Q_d(p_1,h)>\mathcal Q_d(p_2,h)=1 .
\]
Hence $h_{d,p_1}>h_{d,p_2}$ by~\eqref{eq:motion-criterion}.
Since $h_{d,p}=0$ on $[2,3]$, this proves
Theorem~\ref{thm:motion}\textup{(a)}.

Suppose now that $d$ is odd. Put
\[
 h_d^{\max}=\max_{2\leq p\leq3}h_{d,p}.
\]
By continuity, \eqref{eq:motion-interval} and
Corollary~\ref{cor:variance-maximizer}, $0<h_d^{\max}<1/2$.
Taking $h=h_d^{\max}$ in~\eqref{eq:motion-criterion} and~\eqref{eq:motion-equality},
we see that $\mathcal Q_d(p,h_d^{\max})\leq1$ for every $p\in[2,3]$, with
equality precisely when $h_{d,p}=h_d^{\max}$. By
Theorem~\ref{thm:motion-quotient}\textup{(b)}, equality holds at a
unique exponent
\[
 p_d^*=p_d(h_d^{\max})\in(\ell_d,u_d).
\]

For each $0<h<h_d^{\max}$, the function $p\mapsto\mathcal Q_d(p,h)$
exceeds one at $p_d^*$ and is less than one at $\ell_d$ and $u_d$.
By Theorem~\ref{thm:motion-quotient}\textup{(b)}, it takes the value
one exactly once on each side of $p_d^*$. Hence every horizontal
line at height $h\in(0,h_d^{\max})$ meets the graph of $p\mapsto h_{d,p}$
exactly once on each of $[\ell_d,p_d^*]$ and $[p_d^*,u_d]$.
By continuity and the endpoint values, the displacement is strictly
increasing on the first interval and strictly decreasing on the second.

\medskip
\noindent\textit{How the two angles separate at a transition.}
Keep the sufficiently large odd dimension $d$ fixed. We show that
there are positive constants $c_d^-$ and $c_d^+$ such that
\begin{equation}\label{eq:motion-square-root}
 \boxed{\begin{aligned}
 h_{d,p}&\sim c_d^-\sqrt{p-\ell_d} &&\text{as }p\downarrow\ell_d,\\
 h_{d,p}&\sim c_d^+\sqrt{u_d-p} &&\text{as }p\uparrow u_d .
 \end{aligned}}
\end{equation}
Recall that $F_{d,p}(t)=M_p(K_{\pi/4+t})$. By
\eqref{eq:variance-slope}, \eqref{eq:variance-slope-identities}
and~\eqref{eq:motion-difference}, for $2<p<3$ we have
\begin{equation}\label{eq:motion-simple-zeros}
 -\sqrt{\frac{2\pi}{n}}\,\frac{F_{d,p}''(0)}{F_{d,2}''(0)}
 =\mathcal S_{d,p}(0)
 =\frac{pD_d(p,0)}{w_d'(0)}\bigl(\mathcal Q_d(p,0)-1\bigr).
\end{equation}
Write $j(p)=F_{d,p}''(0)$. Since $F_{d,2}''(0)<0$ and
$D_d(p,0)>0$, the only zeros of $j$ in $(2,3)$ are $\ell_d$
and $u_d$. Both are simple since the derivative of
$\mathcal Q_d(p,0)$ in $p$ is nonzero at each.

Let $p$ tend to $p_0\in\{\ell_d,u_d\}$ from within $(\ell_d,u_d)$.
Then $t=\alpha^+_{d,p}-\pi/4$ tends to zero since $h_{d,p}\to0$.
For angles $\pi/4+s$ close to $\pi/4$, all the differences
$k-\delta(K_{\pi/4+s})$ stay away from zero because $d/2$ is a
half-integer. Thus~\eqref{eq:moment} gives joint smoothness of
$F_{d,p}(s)$ in $p,s$ near $(p_0,0)$. At the maximizing angle we
have $F_{d,p}'(t)=0$. Expanding the odd function $s\mapsto F_{d,p}'(s)$
at $s=0$ and evaluating at $s=t$ gives
\[
 0=\frac{F_{d,p}'(t)}t
 =j(p)+\left(\frac16 F_{d,p_0}^{(4)}(0)+o(1)\right)t^2.
\]
By~\eqref{eq:fourth-at-transition}, $F_{d,p_0}^{(4)}(0)<0$.
Since $j(p)>0$ inside the interval and $j'(p_0)\ne0$, we have
$j(p)\sim |j'(p_0)|\,|p-p_0|$. Finally, \eqref{eq:angle-r},
\eqref{eq:shifted-mean} and~\eqref{eq:mean-derivative} give
$h_{d,p}=H(\sin(2t))\sim2H'(0)t$. It follows that
\begin{equation}\label{eq:motion-square-root-constant}
 \lim_{\substack{p\to p_0\\ \ell_d<p<u_d}}\frac{h_{d,p}}{\sqrt{|p-p_0|}}
 =2H'(0)\left(\frac{6|j'(p_0)|}
                  {-F_{d,p_0}^{(4)}(0)}\right)^{1/2}>0 .
\end{equation}
Taking $p_0=\ell_d$ and $p_0=u_d$ gives $c_d^-$ and $c_d^+$,
respectively, in~\eqref{eq:motion-square-root}.

\subsection{The exponent at which the maximizing cones are farthest apart}
\label{subsec:motion-peak}

Let $d$ be odd. At $h=h_d^{\max}$ the quotient
$\mathcal Q_d(p,h)$ has its maximum at $p_d^*$. Hence
\eqref{eq:motion-stationary} gives $p_d^*-2=O(1/\log n)$.
To locate the maximum more precisely, we put $p=2+2t/\log n$.
Why compare $1/2-h$ with $1/\sqrt n$?
The factor $n^{(3-p)/2}$ in~\eqref{eq:motion-approximation} equals
$\sqrt n\,e^{-t}$, while~\eqref{eq:motion-odd-slope} exhibits a
factor $z$ in $\Phi_p'(h^2)$. Choosing $z=x/\sqrt n$ cancels
the two powers of $n$. We must also track the term $z^{p-2}$,
which makes a nonzero contribution in the limit.

\begin{proposition}\label{prop:motion-peak}
As $d\to\infty$ through odd integers,
\begin{equation}\label{eq:motion-peak-limit}
 \boxed{\displaystyle
 \sqrt n\left(\frac12-h_{d,\,2+2t/\log n}\right)
 \longrightarrow g(t):=\frac{\sqrt{2\pi}}2\frac{e^t}{1-e^{-t}} .}
\end{equation}
The convergence is uniform on each compact subinterval of $(0,\infty)$.
\end{proposition}

\begin{proof}
Fix $0<t_1<t_2<\infty$ and let $t\in[t_1,t_2]$. We compare the
maximizing displacement with $h=1/2-x/\sqrt n$, where $x$ varies
over a compact subinterval of $(0,\infty)$. Put
\[
 p=2+\frac tL,\qquad z=\frac{x}{\sqrt n},\qquad h=\frac12-z.
\]
The two powers depending on $t$ satisfy
\[
 n^{(3-p)/2}=\sqrt n\,e^{-t},\qquad
 z^{p-2}=\exp\left(-t+\frac{t\log x}{L}\right)=e^{-t}+o(1).
\]
Since $C(p,z)$ is bounded, $2h\to1$ and $p\to2$,
\eqref{eq:motion-odd-slope} gives
\[
 \sqrt n\,\Phi_p'(h^2)
 =\frac{px}{2h}\bigl(1-z^{p-2}-(p-2)C(p,z)\bigr)
 =2x(1-e^{-t})+o(1).
\]
Substituting into~\eqref{eq:motion-approximation} and using
$b_2=\sqrt{2\pi}$, we obtain
\begin{equation}\label{eq:motion-peak-test}
 \mathcal Q_d\left(2+\frac tL,\frac12-\frac{x}{\sqrt n}\right)
 =\frac{2x}{\sqrt{2\pi}}\bigl(e^{-t}-e^{-2t}\bigr)+o(1)
 =\frac{x}{g(t)}+o(1).
\end{equation}
All errors are uniform in the indicated ranges of $t$ and $x$.

Fix $0<\varepsilon<1$. Both $x_-=(1-\varepsilon)g(t)$ and
$x_+=(1+\varepsilon)g(t)$ stay in a compact subinterval of
$(0,\infty)$. For large $d$ the quotient in~\eqref{eq:motion-peak-test}
is less than one for $x=x_-$ and greater than one for $x=x_+$.
By~\eqref{eq:motion-criterion} and~\eqref{eq:motion-equality},
\[
 (1-\varepsilon)g(t)
 <\sqrt n\left(\frac12-h_{d,\,2+t/L}\right)
 <(1+\varepsilon)g(t).
\]
Letting $\varepsilon\downarrow0$ proves~\eqref{eq:motion-peak-limit}.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:motion}]
Write $u=e^{-t}$. Then $g(t)=\sqrt{2\pi}/(2u(1-u))$.
The product $u(1-u)$ is largest at $u=1/2$, so $g$ has its
unique minimum at $t_0=\log2$, with $g(t_0)=2\sqrt{2\pi}$.

Take any $0<t_1<t_0<t_2$. By~\eqref{eq:motion-peak-limit}, for
large $d$ the displacement at $2+t_0/L$ exceeds the displacements
at both $2+t_1/L$ and $2+t_2/L$. By the monotonicity proved in
Subsection~\ref{subsec:motion-transitions}, this forces
\[
 t_1<L(p_d^*-2)<t_2 .
\]
As $t_1$ and $t_2$ can be taken arbitrarily close to $t_0$, we get
$L(p_d^*-2)\to\log2$. We can now use~\eqref{eq:motion-peak-limit}
at the varying point $t=L(p_d^*-2)$ because convergence is uniform
on $[t_1,t_2]$. Thus $\sqrt n(1/2-h_{d,p_d^*})\to g(t_0)$.
Recalling $L=(\log n)/2$ gives
\[
 p_d^*=2+\frac{2\log2}{\log n}+o\left(\frac1{\log n}\right),
 \qquad h_{d,p_d^*}=\frac12-\frac{2\sqrt{2\pi}}{\sqrt n}
                             +o\left(\frac1{\sqrt n}\right).
\]
These are~\eqref{eq:peak-exponent} and~\eqref{eq:peak-shift}.
\end{proof}

\subsection{Comparison between dimensions \texorpdfstring{$d$ and $d+2$}{d and d+2}}
\label{subsec:motion-dimension}

When the dimension increases by two, the grid in~\eqref{eq:shifted-grid}
is unchanged. At a fixed displacement $h$ the two periodic functions
therefore have the same values in both dimensions. The leading term
in~\eqref{eq:motion-approximation} changes by a factor
\[
 \left(\frac{n+1}{n}\right)^{(3-p)/2}
 =1+\frac{3-p}{2n}+O(n^{-2}).
\]
The relative error $O(n^{-1})$ in~\eqref{eq:motion-approximation}
could be as large as the change we wish to detect. This is why we
estimated the differences between dimensions separately in
\eqref{eq:motion-D-diff} and~\eqref{eq:motion-N-diff}. They give
the smaller error $O(n^{-2})$ in~\eqref{eq:motion-dimension}.
We check that $(3-p)/(2n)$ dominates this error even at the
upper transition exponent $u_d$.

\begin{proof}[Proof of Theorem~\ref{thm:dimension}]
Let $h$ be as in~\eqref{eq:motion-ranges}. We will compare the
quotients at the exponents in the following two ranges.
\[
 1\leq p<2\quad\text{for even }d,\qquad
 \ell_d\leq p\leq u_d\quad\text{for odd }d .
\]
In the first case $3-p>1$. In the second case, by~\eqref{eq:upper-transition},
\[
 3-p\geq3-u_d=\frac{2\log24}{\log n}
                 +O\left(\frac1{(\log n)^2}\right)
              \geq\frac{c}{\log n}.
\]
Thus $(3-p)/(2n)$ in~\eqref{eq:motion-dimension} is at least
$c'/(n\log n)$ in both cases. Since the error there is $O(n^{-2})$
and $\mathcal Q_d(p,h)>0$, we obtain, uniformly in these ranges,
\begin{equation}\label{eq:motion-strict-comparison}
 \mathcal Q_{d+2}(p,h)>\mathcal Q_d(p,h)
\end{equation}
for all sufficiently large $d$.

\medskip
\noindent\textit{Positive maximizing displacements.}
If $p\in[1,3]$ and $h_{d,p}>0$, then $p$ belongs to one of the indicated ranges by
Corollary~\ref{cor:variance-maximizer} and~\eqref{eq:motion-interval}.
Taking $h=h_{d,p}$ in~\eqref{eq:motion-strict-comparison} and
using~\eqref{eq:motion-equality} gives
\[
 \mathcal Q_{d+2}(p,h_{d,p})>\mathcal Q_d(p,h_{d,p})=1.
\]
By~\eqref{eq:motion-criterion} in dimension $d+2$, this says precisely
that $h_{d+2,p}>h_{d,p}$, proving~\eqref{eq:dimension-increase}.

\medskip
\noindent\textit{The two endpoints in odd dimensions.}
At $p=\ell_d$ and $p=u_d$ the maximizing displacement is zero.
Here we use the defining equalities for the two transition exponents.
Taking $h=0$ in~\eqref{eq:motion-strict-comparison} gives
\[
 \mathcal Q_{d+2}(\ell_d,0)>\mathcal Q_d(\ell_d,0)=1,\qquad
 \mathcal Q_{d+2}(u_d,0)>\mathcal Q_d(u_d,0)=1.
\]
By~\eqref{eq:motion-criterion} and~\eqref{eq:motion-interval}
in dimension $d+2$, both $\ell_d$ and $u_d$ lie strictly inside
$(\ell_{d+2},u_{d+2})$. In other words,
\[
 2<\ell_{d+2}<\ell_d<u_d<u_{d+2}<3 .
\]
This proves~\eqref{eq:nesting}.
\end{proof}

We have determined when the maximizing cones form a polar pair
and how their statistical dimensions move as $p$ and $d$ vary.
We next determine the limiting values of $h_{d,p}$, both for fixed
$p$ and for exponents approaching $2$ or $3$.

\section{Asymptotic location of the maximizers and phase transitions}
\label{sec:asymptotic-location}

\subsection{The location of the maximizing cones for a fixed exponent}
\label{subsec:location-fixed}

We first prove Theorem~\ref{thm:fixed}. In the two cases in which
the maximizing cones form a polar pair, we also determine how fast
the difference of their statistical dimensions approaches one.
Recall that $n=(d-2)/2$ and that
\[
 h_{d,p}=|\delta(C_{d,p})-d/2|,\qquad
 \Phi_p(y)=B_p(d/2+\sqrt y),\qquad b_p=\frac{\sqrt{2\pi}}2\,p\,m_p,
\]
where $C_{d,p}$ is any cone maximizing $M_p$ and $m_p$ is the $p$th
absolute moment of a standard normal random variable. By periodicity,
$\Phi_p$ depends on $d$ only through its parity.

\begin{proposition}\label{prop:location-fixed}
Fix $1\leq p<2$ and let $d\to\infty$ through even integers, or fix
$2<p<3$ and let $d\to\infty$ through odd integers. Then
\begin{equation}\label{eq:location-fixed}
 \boxed{\displaystyle
 \frac12-h_{d,p}\sim
 \frac{b_p}{-B_p''((d+1)/2)}\,n^{-(3-p)/2}.}
\end{equation}
The denominator on the right is strictly positive.
\end{proposition}

\begin{proof}
Fix $0<h<1/2$. By~\eqref{eq:motion-Phi-lower}, $\Phi_p'(h^2)>0$.
Since $p<3$, it follows from~\eqref{eq:motion-approximation} that
$\mathcal Q_d(p,h)\to+\infty$. By~\eqref{eq:motion-criterion},
$h_{d,p}>h$ for all sufficiently large $d$. As $h$ can be taken
arbitrarily close to $1/2$, \eqref{eq:half-bound} gives $h_{d,p}\to1/2$.
We may now take $h=h_{d,p}$ in~\eqref{eq:motion-equality} and in
the uniform estimate~\eqref{eq:motion-approximation}. Since
$\mathcal Q_d(p,h_{d,p})=1$, this gives
\begin{equation}\label{eq:location-slope}
 \Phi_p'(h_{d,p}^2)=b_p n^{(p-3)/2}\bigl(1+O(n^{-1})\bigr).
\end{equation}

The point $x_0=(d+1)/2$ is a half-integer in the first case and
an integer in the second. In both cases $B_p$ is twice continuously
differentiable near $x_0$ by~\eqref{eq:local-periodic}, since in the
second case $p>2$. By symmetry $B_p'(x_0)=0$. Consequently,
\[
 \lim_{h\uparrow1/2}\frac{\Phi_p'(h^2)}{1/2-h}
 =\lim_{h\uparrow1/2}\frac{B_p'(d/2+h)}{2h(1/2-h)}
 =-B_p''(x_0)>0,
\]
where strict positivity follows from~\eqref{eq:motion-Phi-lower}.
Together with~\eqref{eq:location-slope} this proves~\eqref{eq:location-fixed}.
\end{proof}

For example, $b_1=1$ and $B_1''(1/2)=-2$ by~\eqref{eq:periodic-special}.
Thus $h_{d,1}=1/2-1/(2n)+o(n^{-1})$ in even dimensions.

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
Take $P>\max\{3,p\}$ in Theorem~\ref{thm:bounded}. Since
$\ell_d\to2$ and $u_d\to3$, each fixed $p\in(2,3)$ belongs
to $(\ell_d,u_d)$ for every sufficiently large odd $d$. For even
$d$ the exponents in $[1,P]$ giving a polar pair are exactly those
in $[1,2)$. This proves the classification, and the same theorem
gives the strict local minimum at $\pi/4$ in both cases.

For a polar pair the two
statistical dimensions are $d/2\pm h_{d,p}$, proving
\eqref{eq:fixed-mean-shift} by Proposition~\ref{prop:location-fixed}.
By~\eqref{eq:angle-exp},
\[
 \alpha^\pm_{d,p}
 =\frac{\pi}{4}\pm\frac12\arcsin\frac{h_{d,p}}n+O(e^{-cn})
 =\frac{\pi}{4}\pm\frac1{2d}+o(d^{-1}),
\]
where we used $\arcsin x=x+O(x^3)$ as $x\to0$ and $2n=d-2$.
This proves~\eqref{eq:fixed-angle}.
\end{proof}

\subsection{The exponents for which the displacement exceeds a prescribed value}
\label{subsec:location-levels}

Fix $0<h<1/2$. We determine where the horizontal line at height
$h$ meets the upper curve in Figure~\ref{fig:motion}. This gives
one equation in even dimensions and two in odd dimensions. The
advantage of prescribing $h$ is that the three equations have
simple limits, each with a strictly positive derivative in a
suitable rescaling of the exponent.

Recall the averages $A_{\rm e},A_{\rm o}$ from~\eqref{eq:averages}.
Put
\begin{equation}\label{eq:location-inverses}
 s_{\rm e}(h)=\frac{\sqrt{2\pi}}{A_{\rm e}(h)},\qquad
 s_{\rm o}(h)=\frac{\sqrt{2\pi}}{A_{\rm o}(h)},\qquad
 s_3(h)=2\log\frac{24}{1-4h^2}.
\end{equation}
All three functions are strictly increasing and tend to $+\infty$
as $h\uparrow1/2$. We extend them continuously to zero by
\[
 s_{\rm e}(0)=0,\qquad
 s_{\rm o}(0)=\lambda_{\rm o}=\frac{\sqrt{2\pi}}{\log2},\qquad
 s_3(0)=2\log24 .
\]

\begin{theorem}\label{thm:location-levels}
Let $0<h<1/2$. For all sufficiently large $d$,
\begin{equation}\label{eq:location-intervals}
 \boxed{\displaystyle
 \{p\in[1,3]:h_{d,p}>h\}=
 \begin{cases}
  [1,e_d(h)) & \text{if $d$ is even},\\
  (\ell_d(h),u_d(h)) & \text{if $d$ is odd}.
 \end{cases}}
\end{equation}
Here $1<e_d(h)<2$ and $2<\ell_d(h)<u_d(h)<3$. The endpoints satisfy
\begin{align}
 e_d(h)&=2-\frac{s_{\rm e}(h)}{\sqrt n}
                 +O\!\left(\frac{\log n}{n}\right),\label{eq:location-even}\\
 \ell_d(h)&=2+\frac{s_{\rm o}(h)}{\sqrt n}
                 +O\!\left(\frac{\log n}{n}\right),\label{eq:location-lower}\\
 u_d(h)&=3-\frac{s_3(h)}{\log n}
                 +O\!\left(\frac1{(\log n)^2}\right).\label{eq:location-upper}
\end{align}
The assertions are uniform on each closed subinterval of $(0,1/2)$.
In odd dimensions they hold on every $[0,a]$ with $0<a<1/2$, where
$\ell_d(0)=\ell_d$ and $u_d(0)=u_d$. On $0\leq y\leq a^2$, the
remainders in~\eqref{eq:location-lower} and~\eqref{eq:location-upper}
with $h=\sqrt y$ satisfy the same bounds after one differentiation
in $y$, with right derivatives at zero.
\end{theorem}

\begin{proof}
\noindent\textit{Existence and uniqueness of the endpoints.}
By Proposition~\ref{prop:location-fixed}, for all sufficiently large
$d$ we have $h_{d,1}>a$ in even dimensions and $h_{d,5/2}>a$ in
odd dimensions. Here $a<1/2$ is an upper bound for the prescribed
heights. Theorem~\ref{thm:motion} now gives~\eqref{eq:location-intervals}.
For $h>0$ the endpoints $e_d(h)$ or $\ell_d(h),u_d(h)$ are precisely
the solutions of $h_{d,p}=h$. By~\eqref{eq:motion-equality} this
is equivalent to $\mathcal Q_d(p,h)=1$. Since $D_d(p,h)>0$ and
$w_d'(h^2)>0$, \eqref{eq:motion-difference} shows that we can
equivalently solve, in the respective ranges~\eqref{eq:motion-ranges},
\begin{equation}\label{eq:location-level-equation}
 \mathcal S_{d,p}(h^2)=0 .
\end{equation}
For $h=0$ in odd dimensions the two solutions of
\eqref{eq:location-level-equation} are $\ell_d,u_d$
by~\eqref{eq:motion-simple-zeros}. The distinction at $h=0$ matters.
The equation $h_{d,p}=0$ holds on two whole intervals of exponents,
whereas~\eqref{eq:location-level-equation} singles out the two
transition exponents.

\medskip
\noindent\textit{Rescaling the three equations.}
Write $y=h^2$. We take $\eta\leq h\leq a$ in even dimensions and
$0\leq h\leq a$ in odd dimensions, where $0<\eta<a<1/2$. In these
ranges, uniformly for $1\leq p\leq3$,
\begin{equation}\label{eq:location-S}
 \mathcal S_{d,p}(y)=\Phi_p'(y)-b_p n^{(p-3)/2}+E^{\rm slope}_{d,p}(y),
 \quad
 \begin{aligned}
 |E^{\rm slope}_{d,p}|+|\partial_y E^{\rm slope}_{d,p}|&\leq C/n,\\
 |\partial_p E^{\rm slope}_{d,p}|&\leq C(1+\log n)/n .
 \end{aligned}
\end{equation}
Indeed, $\Phi_p$ and $\Phi_{p+2}$ are smooth in $p,y$ here by
Proposition~\ref{prop:local-periodic}. At $y=0$ in odd dimensions
use symmetry about $1/2$ and~\eqref{eq:even-composition}. In
\eqref{eq:variance-slope-identities}, $w_d'-1$ and $w_d''$ are
exponentially small by~\eqref{eq:variance-loss-estimate}. The terms
$\widetilde A_d,\widetilde R_{d,p}$ and their first two derivatives
in $y$ are $O(n^{-2})$ by~\eqref{eq:even-composition} and
\eqref{eq:central-amplitude-bounds}--\eqref{eq:central-error-bounds}.
For $\widetilde R_{d,p}$ the corresponding bounds after one
derivative in $p$ are $O((1+\log n)/n^2)$
by~\eqref{eq:central-exponent-bounds}. Substituting these estimates
and~\eqref{eq:quadratic-coefficient} gives~\eqref{eq:location-S}.

Let $\epsilon_{\rm e}=-1$ and $\epsilon_{\rm o}=1$. For $q\geq0$
small and $j$ denoting the parity of $d$, we have
\begin{equation}\label{eq:location-Phi-two}
 \Phi_{2+\epsilon_j q}'(h^2)=qA_j(h)+O(q^2).
\end{equation}
Indeed, the first derivative in $x$ of~\eqref{eq:periodic-p-derivative}
vanishes at $x=d/2$. Integrating~\eqref{eq:periodic-log} from
$d/2$ to $d/2+h$, multiplying by $\epsilon_j$ and dividing by $2h$
gives $A_j(h)$. The logarithm is integrable at zero. In odd dimensions
take $A_{\rm o}(0)=\log2$ by continuity. Since $\Phi_2=0$, Taylor's
formula gives~\eqref{eq:location-Phi-two}. By smoothness the error
has $y$-derivative $O(q^2)$ and $q$-derivative $O(q)$.

For $s$ in any fixed bounded interval $[0,M]$, we thus obtain
\begin{align}
 \sqrt n\,\mathcal S_{d,2+\epsilon_j s/\sqrt n}(y)
 &=sA_j(\sqrt y)-\sqrt{2\pi}
       +O\!\left(\frac{\log n}{\sqrt n}\right),\label{eq:location-scaled-two}\\
 \mathcal S_{d,3-s/\log n}(y)
 &=\frac14-y-6e^{-s/2}
       +O\!\left(\frac1{\log n}\right)
       \quad(d\text{ odd}).\label{eq:location-scaled-three}
\end{align}
The bounds include the first partial derivatives in $s$ and $y$.
For~\eqref{eq:location-scaled-two} use $b_2=\sqrt{2\pi}$ and
$\sqrt n\,n^{(p-3)/2}=\exp(\epsilon_j s\log n/(2\sqrt n))$.
For~\eqref{eq:location-scaled-three} use $b_3=6$,
$n^{(p-3)/2}=e^{-s/2}$ and $\Phi_3'(y)=1/4-y$
by~\eqref{eq:periodic-midpoint}. For example, the contribution of
$E^{\rm slope}_{d,p}$ to the $s$-derivative in~\eqref{eq:location-scaled-two}
is $\epsilon_j\partial_p E^{\rm slope}_{d,p}$, which is $O((1+\log n)/n)$
by~\eqref{eq:location-S}.

\medskip
\noindent\textit{Locating the zeros.}
Denote the left side of~\eqref{eq:location-scaled-two} or
\eqref{eq:location-scaled-three} by $U_d(s,y)$ and its limit
by $U(s,y)$. The zero $s=r(y)$ of $U$ is the corresponding function
in~\eqref{eq:location-inverses} evaluated at $\sqrt y$. Choose $M$
larger than all these zeros on the indicated intervals. Then
$U(0,y)<0<U(M,y)$ and $\partial_s U\geq c>0$ throughout the rectangle.
For large $d$ the same signs hold for $U_d$, with $\partial_s U_d\geq c/2$.
Thus its zero $r_d^*(y)$ differs from $r(y)$ by at most a constant
times the error in~\eqref{eq:location-scaled-two} or
\eqref{eq:location-scaled-three}, by the mean value theorem.
For the derivatives we use implicit differentiation,
\[
 (r_d^*)'(y)=-\frac{\partial_y U_d}{\partial_s U_d}(r_d^*(y),y),
 \qquad r'(y)=-\frac{\partial_y U}{\partial_s U}(r(y),y)
\]
with right derivatives at zero by continuity. Replacing the partial
derivatives of $U_d$ by those of $U$ incurs an error of the same
order. So does replacing $r_d^*(y)$ by $r(y)$, since the partial
derivatives of $U$ are Lipschitz on the rectangle.

The zero in~\eqref{eq:location-scaled-two} gives $e_d(h)$ for even
$d$ and $\ell_d(h)$ for odd $d$ after the change back to $p$.
Indeed, in odd dimensions this solution lies below $5/2$, and the
one from~\eqref{eq:location-scaled-three} lies above $5/2$ for
large $d$. Dividing the errors by $\sqrt n$ and $\log n$,
respectively, proves~\eqref{eq:location-even}--\eqref{eq:location-upper}
with the stated bounds on the derivatives.
\end{proof}

\subsection{The three limiting functions}
\label{subsec:location-limits}

We now turn the description of the exponents in
Theorem~\ref{thm:location-levels} into a uniform approximation to
the displacement. For $i\in\{\mathrm e,\mathrm o,3\}$,
\eqref{eq:inverse-average} and~\eqref{eq:near-three} give
\begin{equation}\label{eq:location-inverse-test}
 H_i(s)>h\quad\Longleftrightarrow\quad s>s_i(h),
 \qquad 0<h<1/2,\quad 0\leq s\leq+\infty .
\end{equation}
All three functions $H_i$ are continuous on $[0,+\infty]$ and take
the value $1/2$ at $+\infty$. For example, for $i=3$ and $0<h<1/2$, the inequality $H_3(s)>h$
is equivalent to $1-24e^{-s/2}>4h^2$. Solving for $s$ gives
$s>2\log(24/(1-4h^2))$, including the case $s=+\infty$.

In odd dimensions both inequalities
$p>\ell_d(h)$ and $p<u_d(h)$ have to hold for $h_{d,p}>h$.
This explains the minimum in the second formula below.

\begin{corollary}\label{cor:location-uniform}
As $d\to\infty$ through even integers,
\begin{equation}\label{eq:location-uniform-even}
 \sup_{1\leq p\leq2}
 \left|h_{d,p}-H_{\rm e}\bigl((2-p)\sqrt n\bigr)\right|\longrightarrow0 .
\end{equation}
As $d\to\infty$ through odd integers,
\begin{equation}\label{eq:location-uniform-odd}
 \sup_{2\leq p\leq3}
 \left|h_{d,p}-\min\left\{H_{\rm o}\bigl((p-2)\sqrt n\bigr),
                   H_3\bigl((3-p)\log n\bigr)\right\}\right|
 \longrightarrow0 .
\end{equation}
\end{corollary}

\begin{proof}
Write $\widehat h_{d,p}$ for the expression subtracted from $h_{d,p}$
in~\eqref{eq:location-uniform-even} or~\eqref{eq:location-uniform-odd}.
For the endpoints in~\eqref{eq:location-intervals} put
\begin{equation}\label{eq:location-scaled-endpoints}
\begin{aligned}
 t_{d,\rm e}(h)&=(2-e_d(h))\sqrt n,\\
 t_{d,\rm o}(h)&=(\ell_d(h)-2)\sqrt n,\qquad
 t_{d,3}(h)=(3-u_d(h))\log n .
\end{aligned}
\end{equation}
For each fixed $0<h<1/2$, Theorem~\ref{thm:location-levels} gives
$t_{d,i}(h)\to s_i(h)$ along the appropriate parity. In even
dimensions $h_{d,p}>h$ means $(2-p)\sqrt n>t_{d,\rm e}(h)$.
In odd dimensions it means
\[
 (p-2)\sqrt n>t_{d,\rm o}(h)
 \quad\text{and}\quad (3-p)\log n>t_{d,3}(h).
\]
By~\eqref{eq:location-inverse-test}, replacing each $t_{d,i}$ by
$s_i$ gives exactly the conditions for $\widehat h_{d,p}>h$.

Fix $0<a<b<1/2$. Since $s_i(a)<s_i(b)$, for large $d$ we have
$t_{d,i}(a)<s_i(b)$ and $s_i(a)<t_{d,i}(b)$. Hence for every $p$
in the respective interval,
\[
 h_{d,p}>b\ \Longrightarrow\ \widehat h_{d,p}>a,
 \qquad
 \widehat h_{d,p}>b\ \Longrightarrow\ h_{d,p}>a .
\]
Divide $[0,1/2]$ into $m\geq3$ equal parts. For large $d$ these
implications hold simultaneously for every consecutive pair of
interior division points. Two numbers in $[0,1/2]$ differing by
more than $1/m$ have two such points strictly between them. Thus
$|h_{d,p}-\widehat h_{d,p}|\leq1/m$. Letting $m\to\infty$ proves
both assertions.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{thm:near-two} and~\ref{thm:near-three}]
For even $d$, \eqref{eq:near-two} follows from~\eqref{eq:location-uniform-even}
and continuity of $H_{\rm e}$. For odd $d$ and $p\to2$ we have
$(3-p)\log n\to+\infty$, so the second entry of the minimum
in~\eqref{eq:location-uniform-odd} tends to $1/2$. For $p\to3$ the
first entry tends to $1/2$ because $(p-2)\sqrt n\to+\infty$.
Continuity of the other entry proves both limits, including the
cases $\lambda=0$, $\lambda=\lambda_{\rm o}$,
$\lambda=2\log24$ and $\lambda=+\infty$.
\end{proof}

For example, when $d$ is odd and both $(p-2)\sqrt n$ and
$(3-p)\log n$ tend to $+\infty$, \eqref{eq:location-uniform-odd}
gives $h_{d,p}\to1/2$. This conclusion holds even if $p$ has no
limit. It applies in particular to $p=p_d^*$ by~\eqref{eq:peak-exponent}.
For that choice of $p$, \eqref{eq:peak-shift} also gives the first
correction to $1/2$.

\subsection{How the maximizing cones approach the Lorentz cone}
\label{subsec:location-small}

Corollary~\ref{cor:location-uniform} bounds the absolute error.
When $h_{d,p}\to0$, this error could be larger than the displacement
itself. We first examine the limiting functions near zero displacement
and then give estimates for the actual maximizers.

Expanding the logarithms in~\eqref{eq:log-functions} at zero and
integrating as in~\eqref{eq:averages} gives
\begin{equation}\label{eq:location-averages}
 \begin{aligned}
 A_{\rm e}(h)&=\log(1/h)+1-\log(2\pi)+O(h^2),\\
 A_{\rm o}(h)&=\log2-\frac{\pi^2}6 h^2+O(h^4).
 \end{aligned}
\end{equation}
The constant $1$ in the first line comes from
$\int_0^h\log(1/t)\dd t=h\log(1/h)+h$. Put
\[
 K=\frac{6(\log2)^2}{\pi^2\sqrt{2\pi}} .
\]
By~\eqref{eq:location-inverses}, $s_{\rm o}(\sqrt y)=\lambda_{\rm o}
+y/K+O(y^2)$ and $s_3(\sqrt y)=2\log24+8y+O(y^2)$.
Inverting these expansions and using~\eqref{eq:inverse-average}
for $H_{\rm e}$ yields
\begin{equation}\label{eq:location-small-limits}
 \begin{aligned}
 H_{\rm e}(\lambda)&\sim\frac{e}{2\pi}
      \exp\!\left(-\frac{\sqrt{2\pi}}{\lambda}\right)
                       &&(\lambda\downarrow0),\\
 H_{\rm o}(\lambda)&\sim\sqrt{K(\lambda-\lambda_{\rm o})}
                       &&(\lambda\downarrow\lambda_{\rm o}),\\
 H_3(\lambda)&\sim\sqrt{(\lambda-2\log24)/8}
                       &&(\lambda\downarrow2\log24).
 \end{aligned}
\end{equation}

\begin{proposition}\label{prop:location-small}
Let $d\to\infty$ and $p=p(d)$. For even $d$, if $p<2$ and
$(2-p)\sqrt n\to0$, then
\begin{equation}\label{eq:location-small-even}
 \boxed{\displaystyle (2-p)\sqrt n\,\log\frac1{h_{d,p}}\longrightarrow
             \sqrt{2\pi}.}
\end{equation}
For odd $d$ we have the following asymptotic formulas as $p$ approaches
either endpoint from within $(\ell_d,u_d)$.
\begin{equation}\label{eq:location-small-odd}
 \boxed{\begin{aligned}
 h_{d,p}^2&\sim K\sqrt n\,(p-\ell_d)
    &&\text{if }0<p-\ell_d=o(n^{-1/2}),\\
 h_{d,p}^2&\sim\frac{\log n}{8}\,(u_d-p)
    &&\text{if }0<u_d-p=o(1/\log n).
 \end{aligned}}
\end{equation}
The constants in~\eqref{eq:motion-square-root} satisfy
\begin{equation}\label{eq:location-small-constants}
 c_d^-\sim\sqrt K\,n^{1/4},\qquad c_d^+\sim\sqrt{(\log n)/8}.
\end{equation}
\end{proposition}

\begin{proof}
\noindent\textit{Even dimensions.}
For $1\leq p<2$ put $q=2-p$ and $h=h_{d,p}>0$. Combining
\eqref{eq:motion-equality}, \eqref{eq:motion-even-slope}
and~\eqref{eq:motion-approximation} gives, uniformly in $p$,
\begin{equation}\label{eq:location-even-power}
 h^{-q}-1=qC(p,h)+\frac{2b_p}{p}\,n^{-(1+q)/2}
                       \bigl(1+O(n^{-1})\bigr).
\end{equation}
Now suppose $q\sqrt n\to0$. Since $C$ is bounded, $q\log n\to0$ and
$2b_p/p\to\sqrt{2\pi}$, the right side is asymptotic to
$\sqrt{2\pi/n}$. Thus
\[
 q\log(1/h)=\log\bigl(1+(h^{-q}-1)\bigr)
             \sim h^{-q}-1\sim\sqrt{2\pi/n},
\]
which proves~\eqref{eq:location-small-even}. This is an estimate
for the logarithm of the displacement. The factor $e/(2\pi)$ in
\eqref{eq:location-small-limits} concerns the limiting function
$H_{\rm e}$.

\medskip
\noindent\textit{Odd dimensions.}
Use the rescaled endpoints in~\eqref{eq:location-scaled-endpoints}
as functions of $y=h^2$. For $0\leq y\leq a^2<1/4$ put
\[
 R_d^-(y)=t_{d,\rm o}(\sqrt y),\qquad R_d^+(y)=t_{d,3}(\sqrt y).
\]
By Theorem~\ref{thm:location-levels}, their derivatives converge
uniformly to the derivatives of $s_{\rm o}(\sqrt y)$ and $s_3(\sqrt y)$,
respectively. The latter derivatives are continuous at zero, with
values $1/K$ and $8$.

Under either assumption in~\eqref{eq:location-small-odd},
$Y=h_{d,p}^2$ is positive for large $d$ by Theorem~\ref{thm:bounded}
and tends to zero by~\eqref{eq:lower-transition}--\eqref{eq:upper-transition}
and Theorems~\ref{thm:near-two} and~\ref{thm:near-three}.
Near the lower endpoint $p=\ell_d(\sqrt Y)$, and near the upper
endpoint $p=u_d(\sqrt Y)$, since the two solutions tend to $2$
and $3$, respectively. Subtracting the values at zero \emph{before}
passing to the limit, we obtain in the two cases
\begin{equation}\label{eq:location-exact-differences}
 \begin{aligned}
 \sqrt n\,(p-\ell_d)&=R_d^-(Y)-R_d^-(0)=(R_d^-)'(\xi_-)Y,\\
 (\log n)(u_d-p)&=R_d^+(Y)-R_d^+(0)=(R_d^+)'(\xi_+)Y,
 \end{aligned}
\end{equation}
where $0<\xi_\pm<Y$. The derivatives tend to $1/K$ and $8$.
This proves~\eqref{eq:location-small-odd} even when the distances to
the endpoints are much smaller than the errors in their expansions.

Finally, keep $d$ fixed and let $p$ approach either endpoint from
within $(\ell_d,u_d)$. Divide~\eqref{eq:location-exact-differences}
by $Y$ and use~\eqref{eq:motion-square-root} to obtain
\[
 (c_d^-)^2=\frac{\sqrt n}{(R_d^-)'(0)},\qquad
 (c_d^+)^2=\frac{\log n}{(R_d^+)'(0)} .
\]
Letting $d\to\infty$ proves~\eqref{eq:location-small-constants}.
\end{proof}

\subsection{The gain over the Lorentz cone}
\label{subsec:location-gain}

How much larger is the maximum of $M_p$ than its value at the
Lorentz cone? For $1\leq p\leq3$ and all sufficiently large $d$, put
\begin{equation}\label{eq:location-gain}
 \Delta_{d,p}=M_p(C_{d,p})-M_p(\Lambda_d)
             =f_{d,p}(h_{d,p})-f_{d,p}(0).
\end{equation}
The gain is zero if $h_{d,p}=0$. When $h_{d,p}>0$, we can estimate
the gain with a relative error that is uniform even as the two
maximizing angles approach $\pi/4$.

\begin{proposition}\label{prop:location-gain}
Uniformly for $1\leq p\leq3$ such that $Y=h_{d,p}^2>0$, as
$d\to\infty$,
\begin{equation}\label{eq:location-relative-gain}
 \boxed{\displaystyle
 \sqrt{2\pi n}\,\Delta_{d,p}
 =\bigl(1+O(n^{-1})\bigr)
   \bigl(\Phi_p(Y)-\Phi_p(0)-Y\Phi_p'(Y)\bigr).}
\end{equation}
In particular, suppose $h_{d,p}>0$ and $h_{d,p}\to0$. Writing
$q=|p-2|$, we have
\begin{equation}\label{eq:location-small-gain}
 \sqrt{2\pi n}\,\Delta_{d,p}\sim
 \begin{cases}
  q\,h_{d,p}^2/2 &\text{for even $d$ with $p\to2$},\\[2pt]
  \pi^2 q\,h_{d,p}^4/12 &\text{for odd $d$ with $p\to2$},\\[2pt]
  h_{d,p}^4/2 &\text{for odd $d$ with $p\to3$}.
 \end{cases}
\end{equation}
\end{proposition}

The expression $\Phi_p(Y)-\Phi_p(0)-Y\Phi_p'(Y)$ in
\eqref{eq:location-relative-gain} has a geometric interpretation.
It is the height at $y=0$ of the tangent line to the graph of
$\Phi_p$ at $Y$, minus $\Phi_p(0)$. Strict concavity makes this
difference positive. We will express it as an integral with a
positive integrand, so that a uniform relative estimate for the
integrand gives the same relative estimate for the integral.

\begin{proof}
\noindent\textit{Comparison of second derivatives.}
By Theorem~\ref{thm:bounded}, the assumption $Y>0$ leaves two cases,
even $d$ with $1\leq p<2$ and odd $d$ with $2<p<3$. In both cases
$\Phi_p''<0$ on $(0,1/4)$ by Proposition~\ref{prop:periodic-curvature}.
We claim that, uniformly on this interval,
\begin{equation}\label{eq:location-curvature}
 |\Phi_{p+2}''(y)|\leq C|\Phi_p''(y)|.
\end{equation}

Write $q=|p-2|$. For even $d$, \eqref{eq:periodic-even-curvature}
gives
\[
 c q/y\leq-\Phi_p''(y)\leq Cq/y^{3/2},
\]
since $-3/2\leq(p-4)/2<-1$. Integrating the upper bound from $y$
to $1/4$ and using $\Phi_p'(1/4)=0$ yields
$0\leq\Phi_p'(y)\leq Cq/\sqrt y$. By~\eqref{eq:variance-periodic-integral},
\[
 |\Phi_{p+2}''(y)|
 \leq C\int_0^1t^2\frac{q}{t\sqrt y}\dd t
 \leq Cq/\sqrt y\leq C|\Phi_p''(y)|.
\]
For odd $d$, \eqref{eq:periodic-odd-curvature} gives
$-\Phi_p''(y)\geq cq$. By concavity,
$0\leq\Phi_p'(y)\leq\Phi_p'(0)=B_p''(1/2)/2\leq Cq$,
since $B_2=0$ and $B_p''(1/2)$ is smooth in $p$.
Now~\eqref{eq:variance-periodic-integral} gives
$|\Phi_{p+2}''(y)|\leq Cq$, completing the proof of
\eqref{eq:location-curvature}.

Differentiating~\eqref{eq:variance-slope-identities} and using
\eqref{eq:variance-second-expansion}, \eqref{eq:location-curvature}
and~\eqref{eq:variance-loss-estimate}, we obtain
\begin{equation}\label{eq:location-S-derivative}
 \mathcal S_{d,p}'(y)
 =\frac{\sqrt{2\pi}}{n^{3/2}}w_d'(y)G_{d,p}''(\mathcal V_d(y))
 =\bigl(1+O(n^{-1})\bigr)\Phi_p''(y).
\end{equation}

\medskip
\noindent\textit{Integration from the maximizer.}
By~\eqref{eq:maximizer-equation}, $\mathcal S_{d,p}(Y)=0$.
Hence $\mathcal S_{d,p}(y)=\int_y^Y(-\mathcal S_{d,p}'(u))\dd u$
for $0<y<Y$. By~\eqref{eq:variance-slope-definition} and $w_d(0)=0$,
\begin{equation}\label{eq:location-gain-integral}
 \begin{aligned}
 \sqrt{2\pi n}\,\Delta_{d,p}
 &=\int_0^Y w_d'(y)\int_y^Y(-\mathcal S_{d,p}'(u))\dd u\dd y\\
 &=\int_0^Y w_d(u)(-\mathcal S_{d,p}'(u))\dd u .
 \end{aligned}
\end{equation}
The first equality follows by integrating from a positive lower
limit and using continuity of $f_{d,p}$ at zero. The integrand is
nonnegative, so Tonelli's theorem justifies the change of order
even when $\mathcal S_{d,p}(0)=+\infty$.

Since $w_d(u)=u(1+O(e^{-cn}))$ by~\eqref{eq:variance-loss-estimate},
\eqref{eq:location-S-derivative} gives a relative error $O(n^{-1})$
in replacing the last integral by
\[
 \int_0^Y u(-\Phi_p''(u))\dd u
 =\int_0^Y\bigl(\Phi_p'(y)-\Phi_p'(Y)\bigr)\dd y
 =\Phi_p(Y)-\Phi_p(0)-Y\Phi_p'(Y).
\]
Here we changed the order of integration once more. This proves
\eqref{eq:location-relative-gain}.

\medskip
\noindent\textit{Small positive displacements.}
Let $Y\to0$. For even $d$ and $p\to2$, differentiate
\eqref{eq:motion-even-slope} in $y$. Since $C(p,h)$ is smooth and
even in $h$, the derivative of $C(p,\sqrt y)$ is bounded near zero.
Thus
\[
 -\Phi_p''(y)=\frac{pq}4 y^{-1-q/2}+O(q),\qquad
 \int_0^Y u(-\Phi_p''(u))\dd u
 =\frac q2 Y^{p/2}+O(qY^2).
\]
By~\eqref{eq:location-even-power},
$Y^{p/2}/Y=h_{d,p}^{-q}=1+O(q+n^{-1/2})\to1$.
This proves the first case of~\eqref{eq:location-small-gain}.

For odd $d$, $u\mapsto A_{\rm o}(\sqrt u)$ is smooth at zero.
By~\eqref{eq:location-averages} its derivative there is $-\pi^2/6$.
Thus for $p\to2$, the derivative estimate in~\eqref{eq:location-Phi-two}
gives $-\Phi_p''(u)=q(\pi^2/6+O(u)+O(q))$ for $0\leq u\leq Y$.
For odd $d$ and $p\to3$, smoothness near the half-integer and
\eqref{eq:periodic-midpoint} give $-\Phi_p''(u)=1+o(1)$ uniformly
on the same interval. Integration against $u\dd u$ gives the other
two cases of~\eqref{eq:location-small-gain}.
\end{proof}

\medskip
\noindent\textit{The gain for a fixed exponent.}
In either case of Proposition~\ref{prop:location-fixed}, $Y\to1/4$
and $\Phi_p'(Y)\to0$. Put $x_{\rm e}=0$ and $x_{\rm o}=1/2$. For
the corresponding parity $j$, \eqref{eq:location-relative-gain} yields
\begin{align*}
 \lim_{d\to\infty}\sqrt{2\pi n}\,\Delta_{d,p}
 &=B_p(x_j+1/2)-B_p(x_j)\\
 &=\frac{8\Gamma(p+1)|\sin(\pi p/2)|}{(2\pi)^{p+1}}
       \sum_{k=0}^{\infty}\frac{1}{(2k+1)^{p+1}} .
\end{align*}
Indeed, in~\eqref{eq:periodic} the terms with even index
cancel and those with odd index change sign. The sign of $\sin(\pi p/2)$
is positive for $1\leq p<2$ and negative for $2<p<3$. This proves
\eqref{eq:gain}. For $p=1$ the difference is
$B_1(1/2)-B_1(0)=1/4$ by~\eqref{eq:periodic-special}.

\medskip
\noindent\textit{The gain near $2$.}
We prove the uniform convergence asserted in~\eqref{eq:profile-two}.
In the two cases of~\eqref{eq:near-two}, write $p=2+\epsilon_j q$
with $q=|p-2|$ and assume $q\sqrt n\to\lambda<+\infty$.
For $0\leq h\leq1/2$ we have, uniformly,
\begin{equation}\label{eq:location-integrated-log}
 \Phi_p(h^2)-\Phi_p(0)
 =2q\int_0^h(h-t)L_j(t)\dd t+O(q^2).
\end{equation}
To see uniformity up to both endpoints, expand $B_p(x)$ in $p$
at $2$ in~\eqref{eq:periodic}. The second derivatives of the summands
including the prefactor are bounded for $3/2\leq p\leq5/2$ by
$C(1+\log^2 k)k^{-5/2}$, a summable bound independent of $x$.
For the linear term, integrate~\eqref{eq:periodic-log} twice, using
the vanishing first derivative in $x$ of~\eqref{eq:periodic-p-derivative}
at $d/2$. Integrability of $L_j$ gives the formula at both endpoints.

Now $b_p\to\sqrt{2\pi}$ and $n^{(p-2)/2}\to1$ since $q\log n\to0$.
Multiplying~\eqref{eq:comparison-intro} by $\sqrt n/\sqrt{2\pi}$
and inserting~\eqref{eq:location-integrated-log} gives
\eqref{eq:profile-two}, with errors from the two remainders bounded
by $C(n^{-1/2}+\sqrt n\,q^2)$. Evaluating at $h_{d,p}\to H_j(\lambda)$
by Theorem~\ref{thm:near-two}, we get, with $H=H_j(\lambda)$,
\begin{equation}\label{eq:location-gain-two}
 \boxed{\displaystyle
 n\Delta_{d,p}\longrightarrow
 -H^2+\frac{2\lambda}{\sqrt{2\pi}}\int_0^H(H-t)L_j(t)\dd t.}
\end{equation}

If instead $p\to2$ and $q\sqrt n\to+\infty$ in the same two cases,
divide~\eqref{eq:comparison-intro} by $q$. The quadratic term tends
uniformly to zero because
\[
 q\,n^{(3-p)/2}=q^{p-2}(q\sqrt n)^{3-p}\longrightarrow+\infty .
\]
Here $q^{p-2}\to1$ because $q\log q\to0$. The remainder after
division is $O(1/(nq))=o(1)$. By Theorem~\ref{thm:near-two},
$h_{d,p}\to1/2$, and the
linear term of~\eqref{eq:location-integrated-log} evaluated at $1/2$
can be read from~\eqref{eq:periodic-p-derivative}. Only odd indices
contribute, giving
\begin{equation}\label{eq:location-gain-two-infinite}
 \frac{\sqrt{2\pi n}}{q}\,\Delta_{d,p}
 \longrightarrow \frac1{\pi^2}\sum_{k=0}^\infty\frac1{(2k+1)^3}
 =\frac{7\zeta(3)}{8\pi^2}.
\end{equation}

\medskip
\noindent\textit{The gain near $3$ in odd dimensions.}
Under the assumptions of Theorem~\ref{thm:near-three},
$b_p n^{(p-3)/2}\to6e^{-\lambda/2}$, also when $\lambda=+\infty$.
By~\eqref{eq:periodic}, $B_p\to B_3$ uniformly. Combining
\eqref{eq:comparison-intro} and~\eqref{eq:periodic-midpoint} gives
the uniform limit~\eqref{eq:profile-three}. We evaluate it at
$h=H_3(\lambda)$. If $h>0$, then $1-24e^{-\lambda/2}=4h^2$, so
the value of the polynomial in~\eqref{eq:profile-three} is $h^4/2$.
This also holds for $h=0$. Hence
\begin{equation}\label{eq:location-gain-three}
 \boxed{\displaystyle
 \sqrt{2\pi n}\,\Delta_{d,p}\longrightarrow
 \frac{H_3(\lambda)^4}{2}
 =\frac{(1-24e^{-\lambda/2})_+^2}{32}.}
\end{equation}

We have determined how the maximizing cones depend on the exponent
in large dimensions. In Section~9 we fix the exponent and ask for
the first dimension in which the Lorentz cone fails to maximize $M_p$.

\section{The smallest dimension admitting a counterexample}
\label{sec:first}

\subsection{A quadratic estimate in each fixed dimension}
\label{subsec:first-fixed}

For $2<p<3$, let $d_*(p)$ be the smallest dimension in which some
cone has a larger moment $M_p$ than the Lorentz cone. Theorem~\ref{thm:bounded}
describes all sufficiently large dimensions. To apply it in dimension
$d_*(p)$ itself, we must first show that $d_*(p)$ tends to infinity
as $p$ approaches either endpoint. Recall that
$F_{d,p}(t)=M_p(K_{\pi/4+t})$ and $F_{d,p}(0)=M_p(\Lambda_d)$.

\begin{lemma}\label{lem:first-fixed}
For every integer $d\geq2$ there exist $0<\varepsilon_d<1/2$ and $\eta_d>0$
such that
\begin{equation}\label{eq:first-quadratic}
 \boxed{\displaystyle F_{d,p}(0)-F_{d,p}(t)\geq\eta_dt^2}
\end{equation}
for every $p\in[2,2+\varepsilon_d]\cup[3-\varepsilon_d,3]$ and
every $-\pi/4\leq t\leq\pi/4$.
\end{lemma}

\begin{proof}
For $p\in\{2,3\}$ the unique maximizing angle is $\pi/4$ by
\cite[Theorem~1.1]{Moments}. Moreover,
\begin{equation}\label{eq:first-curvatures}
 F_{d,2}''(0)<0,\qquad F_{d,3}''(0)<0 .
\end{equation}
The first inequality is~\eqref{eq:strict-variance-curvature}. For
$d\geq3$ the second follows from \cite[(1.29)]{Moments}. The variable
there is $\cos(2\alpha)=-\sin(2t)$, so the second derivative at zero
is multiplied by $4$ when we pass to $t$. For $d=2$,
\cite[(1.13) and (1.15)]{Moments} with $h=2|t|/\pi$ give
$F_{2,3}(t)-F_{2,3}(0)=-6t^2/\pi^2+O(|t|^3)$.

The difficulty in extending~\eqref{eq:first-curvatures} to nearby
exponents is that the second derivative of $|x|^p$ at $x=0$ equals
$2$ for $p=2$ and $0$ for $p>2$. In~\eqref{eq:moment} only the term
with $k=d/2$ can cause this difficulty at $t=0$. Put
\[
 z(t)=\delta(K_{\pi/4+t})-d/2,\qquad
 w(t)=
 \begin{cases}
  \upsilon_{d/2}(K_{\pi/4+t})&\text{if $d$ is even},\\
  0&\text{if $d$ is odd}.
 \end{cases}
\]
For even $d$ the summand in question is $w(t)|z(t)|^p$. We use
the convexity of $p\mapsto |x|^p$ to bound this summand from above.
Writing $p=2(3-p)+3(p-2)$ gives
\begin{equation}\label{eq:first-interpolation}
 |x|^p\leq(3-p)x^2+(p-2)|x|^3,\qquad x\in\R,\quad 2\leq p\leq3 .
\end{equation}
Accordingly, put
\[
 \widehat F_{d,p}(t)=F_{d,p}(t)
 +w(t)\bigl((3-p)z(t)^2+(p-2)|z(t)|^3-|z(t)|^p\bigr).
\]
For odd $d$ this leaves $F_{d,p}$ unchanged. For both parities,
\eqref{eq:first-interpolation} gives $\widehat F_{d,p}\geq F_{d,p}$,
with equality for every $t$ at $p=2,3$ and for every $p$ at $t=0$
because $z(0)=0$.

By symmetry $\widehat F_{d,p}$ is even in $t$. Its second derivative
in $t$ is jointly continuous in $p,t$ near $[2,3]\times\{0\}$.
Indeed, the weights and the mean are smooth near $t=0$ by
\eqref{eq:interior-weights}--\eqref{eq:cap-probabilities} and
\eqref{eq:statistical-dimension}. All remaining differences
$k-\delta(K_{\pi/4+t})$ stay away from zero there, and $|x|^3$ is
twice continuously differentiable.

Consequently, the quotient
\[
 J_d(p,t)=\frac{\widehat F_{d,p}(0)-\widehat F_{d,p}(t)}{t^2}
 \quad(t\ne0)
\]
extends continuously to $[2,3]\times[-\pi/4,\pi/4]$ with
$J_d(p,0)=-\widehat F_{d,p}''(0)/2$. Indeed, near zero it equals
$-\int_0^1(1-u)\widehat F_{d,p}''(ut)\dd u$ by Taylor's formula.
Uniqueness of the maximizing angle and~\eqref{eq:first-curvatures}
give $J_d(2,t)>0$ and $J_d(3,t)>0$ for every $t$. By compactness,
$J_d(p,t)\geq\eta_d>0$ in the stated ranges for some $\varepsilon_d>0$.
Since $F_{d,p}(0)-F_{d,p}(t)\geq t^2J_d(p,t)$, this proves
\eqref{eq:first-quadratic}.
\end{proof}

\subsection{The first dimension in which the Lorentz cone fails to maximize the moment}
\label{subsec:first-proof}

\begin{proof}[Proof of Theorem~\ref{thm:first}]
\noindent\textit{Which dimensions admit a counterexample?}
Fix an integer $d_0\geq3$ large enough for Theorems~\ref{thm:bounded}
and~\ref{thm:dimension} and Corollary~\ref{cor:variance-maximizer}
to apply for every $d\geq d_0$. Let
$\varepsilon=\min_{2\leq d<d_0}\varepsilon_d$, where the
$\varepsilon_d$ are given by Lemma~\ref{lem:first-fixed}. For $2<p<2+\varepsilon$ or
$3-\varepsilon<p<3$, \eqref{eq:first-quadratic} excludes a
counterexample among circular cones in every dimension $d<d_0$.
By~\eqref{eq:fixed-mean}, this excludes all counterexamples in
these dimensions. Since we can make $d_0$ arbitrarily large, we
have also proved that
\begin{equation}\label{eq:first-divergence}
 d_*(p)\longrightarrow+\infty
 \qquad\text{as }p\downarrow2\text{ or }p\uparrow3 .
\end{equation}

In every dimension, $F_{d,p}''(0)>0$ implies the existence of a
counterexample, since $F_{d,p}$ is even. Conversely, if a
counterexample exists, then $d\geq d_0$, and $d$ must be odd
by~\eqref{eq:bounded}. In such a dimension a counterexample exists
precisely when $h_{d,p}>0$, which is equivalent to $F_{d,p}''(0)>0$
by~\eqref{eq:odd-curvature-test}. Moreover, the condition
$\ell_d<p<u_d$ then holds, and~\eqref{eq:nesting} shows that it
continues to hold in dimensions $d+2,d+4,\ldots$. This proves the
equivalence of \textup{(a)}, \textup{(b)} and \textup{(c)}, and
hence $d_*(p)=d_{\rm loc}(p)$.

\medskip
\noindent\textit{One estimate for both endpoints.}
Write $D=d_*(p)$. By~\eqref{eq:first-divergence}, we may take $p$
close enough to the endpoint under consideration that $D-2\geq d_0$.
In the two consecutive odd dimensions $D-2$ and $D$ we have, by
minimality of $D$ and~\eqref{eq:motion-criterion},
\begin{equation}\label{eq:first-adjacent}
 \boxed{\displaystyle
 \mathcal Q_{D-2}(p,0)\leq1<\mathcal Q_D(p,0).}
\end{equation}
Indeed, by~\eqref{eq:motion-criterion}, $\mathcal Q_d(p,0)>1$ means
$h_{d,p}>0$. The first inequality in~\eqref{eq:first-adjacent}
allows equality because the Lorentz cone is still a maximizer at
a transition exponent.

For $2<p<3$ put
\begin{equation}\label{eq:first-scale}
 s=\frac{3-p}{2},\qquad a(p)=\frac{B_p''(1/2)}{2b_p},\qquad
 X(p)=a(p)^{-1/s}.
\end{equation}
Recall from~\eqref{eq:motion-origin} and its proof that $a(p)>0$
and that, uniformly for $2<p<3$, as $d\to\infty$ through odd
integers with $n=(d-2)/2$,
\begin{equation}\label{eq:first-leading-Q}
 \mathcal Q_d(p,0)=a(p)n^s\bigl(1+O(n^{-1})\bigr).
\end{equation}
Thus $X(p)$ is the value of $n$ at which the leading term equals
one. To estimate the error in solving for $n$, we must control
$1/s$ as $p\uparrow3$. Since $p<u_D$, \eqref{eq:upper-transition}
gives
\begin{equation}\label{eq:first-exponent-control}
 \frac1s=\frac2{3-p}<\frac2{3-u_D}=O(\log D).
\end{equation}
For each $d\in\{D-2,D\}$, divide~\eqref{eq:first-leading-Q} by
$a(p)$ and raise both sides to the power $1/s$. Using
$\log(1+u)=O(u)$ as $u\to0$, we obtain
\begin{equation}\label{eq:first-inversion}
 X(p)\mathcal Q_d(p,0)^{1/s}
 =n\exp\!\left(O\!\left(\frac1{sn}\right)\right)
 =n+O(1/s),
\end{equation}
since $1/(sn)\to0$ by~\eqref{eq:first-exponent-control}.
Now~\eqref{eq:first-adjacent} gives
\begin{equation}\label{eq:first-bracket}
 X(p)\mathcal Q_{D-2}(p,0)^{1/s}\leq X(p)
                    <X(p)\mathcal Q_D(p,0)^{1/s}.
\end{equation}
Substituting~\eqref{eq:first-inversion} with $n=(D-4)/2$ on the
left and $n=(D-2)/2$ on the right yields
\begin{equation}\label{eq:first-common}
 \boxed{\displaystyle
 d_*(p)=2X(p)+O(1/s),\qquad d_*(p)\sim 2a(p)^{-2/(3-p)}.}
\end{equation}
Indeed, by~\eqref{eq:first-exponent-control}, the error is
$O(\log D)=o(D)$.

\medskip
\noindent\textit{As $p\downarrow2$.}
By~\eqref{eq:motion-origin-values},
\[
 a(p)\sim\frac{\log2}{\sqrt{2\pi}}(p-2).
\]
Since $1/s-2=2(p-2)/(3-p)$, we have
$(1/s-2)\log a(p)\to0$ by $(p-2)\log(p-2)\to0$. Thus the ratio
$X(p)/a(p)^{-2}=\exp(-(1/s-2)\log a(p))$ tends to one.
Consequently~\eqref{eq:first-common} gives
\[
 d_*(p)\sim 2a(p)^{-2}
 \sim\frac{4\pi}{(\log2)^2(p-2)^2},
\]
as asserted in~\eqref{eq:first-two}.

\medskip
\noindent\textit{As $p\uparrow3$.}
Since $a(3)=1/24$ by~\eqref{eq:motion-origin-values}, Taylor's
formula at $3$ gives
\begin{equation}\label{eq:first-log-X}
 \log(2X(p))=\log2-\frac{\log a(3-2s)}s
 =\frac{\log24}s+\log2+2(\log a)'(3)+O(s).
\end{equation}
The derivative in this formula determines the multiplicative constant
in~\eqref{eq:first-three}. We evaluate it explicitly.

For $p>2$ the series obtained by differentiating
\eqref{eq:periodic-recalled} twice in $x$ converges absolutely and
uniformly in $x$. At $x=1/2$ this gives
\[
 B_p''(1/2)=\frac{4\Gamma(p+1)\sin(\pi p/2)}{(2\pi)^{p-1}}
 \sum_{k=1}^\infty\frac{(-1)^k}{k^{p-1}} .
\]
The sum is twice the contribution of the even indices minus the sum
of $k^{1-p}$ over all indices. Its value is therefore
$-(1-2^{2-p})\zeta(p-1)$.
Using $b_p=p\,2^{(p-1)/2}\Gamma((p+1)/2)$
from~\eqref{eq:expansion-notation} and the formula for $m_p$ in
Subsection~\ref{subsec:outline}, we obtain
\begin{equation}\label{eq:first-a-explicit}
 a(p)=-\frac{2\Gamma(p)\sin(\pi p/2)(1-2^{2-p})\zeta(p-1)}
                 {(2\sqrt2\,\pi)^{p-1}\Gamma((p+1)/2)} .
\end{equation}
Write $\psi(x)=\Gamma'(x)/\Gamma(x)$. The logarithmic derivatives
of $-\sin(\pi p/2)$ and $1-2^{2-p}$ at $3$ are $0$ and $\log2$,
respectively. Hence
\begin{equation}\label{eq:first-log-derivative}
 \begin{aligned}
 (\log a)'(3)
 &=\psi(3)+\log2+\frac{\zeta'(2)}{\zeta(2)}
     -\log(2\sqrt2\,\pi)-\frac12\psi(2)\\
 &=1-\frac{\gamma}{2}-\log(\sqrt2\,\pi)
                      +\frac{\zeta'(2)}{\zeta(2)} .
 \end{aligned}
\end{equation}
Here we used $\psi(1)=-\gamma$ and $\psi(x+1)=\psi(x)+1/x$.
Thus $\log2+2(\log a)'(3)=\log c_3$ with $c_3$ as in
\eqref{eq:first-constant}. Substitution into~\eqref{eq:motion-upper-refined}
proves~\eqref{eq:refined-upper}. Finally,
\eqref{eq:first-common} and~\eqref{eq:first-log-X} give
$d_*(p)\sim c_3\,24^{2/(3-p)}$, proving~\eqref{eq:first-three}.
\end{proof}

\subsection{An approximation to the smallest dimension with absolute error
at most \texorpdfstring{$1+o(1)$}{1 + o(1)}}
\label{subsec:first-absolute}

The error in~\eqref{eq:first-common} is bounded near $2$ but may
grow near $3$. We now retain the coefficient of $1/n$ in
\eqref{eq:first-leading-Q}. With $s,a(p),X(p)$ from~\eqref{eq:first-scale}
and $\kappa_p$ from~\eqref{eq:quadratic-coefficient}, put
\begin{align}
 \beta(p)&=\kappa_p-\frac14-\frac{B_{p+2}''(1/2)}{2B_p''(1/2)},
   \qquad \kappa_p=\frac{(p-2)(7p-4)}{36},\label{eq:first-beta}\\
 \Theta(p)&=2X(p)+3-\frac{2\beta(p)}s
      =2a(p)^{-2/(3-p)}+3-\frac{4\beta(p)}{3-p} .
      \label{eq:first-theta}
\end{align}
These functions are smooth on $(2,3)$ by
Proposition~\ref{prop:local-periodic} and the positivity of $a(p)$.
The term $-2\beta(p)/s$ corrects for the term of order $1/n$ in
the quotient. The constant $3$ comes from taking the midpoint
between the two values of $n$ in~\eqref{eq:first-bracket}.

\begin{theorem}\label{thm:first-absolute}
For $\Theta$ defined in~\eqref{eq:first-theta},
\begin{equation}\label{eq:first-absolute}
 \boxed{\displaystyle
 |d_*(p)-\Theta(p)|\leq1+o(1)
 \qquad\text{as }p\downarrow2\text{ or }p\uparrow3.}
\end{equation}
More precisely,
\begin{equation}\label{eq:first-sharp}
 \limsup_{p\downarrow2}|d_*(p)-\Theta(p)|
 =\limsup_{p\uparrow3}|d_*(p)-\Theta(p)|=1 .
\end{equation}
For every continuous function $g:(2,3)\to\R$, both upper limits
with $g$ in place of $\Theta$ are at least $1$.
\end{theorem}

\begin{proof}
\noindent\textit{The coefficient of $1/n$.}
We first show that, uniformly for $2<p<3$ as $d$ tends to
infinity through odd integers,
\begin{equation}\label{eq:first-Q-refined}
 \mathcal Q_d(p,0)
 =a(p)n^s\left(1+\frac{\beta(p)}n+O(n^{-3/2})\right).
\end{equation}
Recall from~\eqref{eq:motion-criterion} that
$\mathcal Q_d=N_d/D_d$. At $h=0$, \eqref{eq:even-composition}
gives $\Phi_p'(0)=B_p''(1/2)/2$ and the analogous identity for $p+2$. The ratio $B_{p+2}''(1/2)/B_p''(1/2)$
stays bounded even as $p\downarrow2$. Indeed, the numerator equals
$(p+1)(p+2)B_p(1/2)$ by~\eqref{eq:periodic-recurrence} and is
$O(p-2)$ since $B_2=0$. The denominator has a simple zero at $2$
by~\eqref{eq:periodic-log}, and tends to $1/2$ at $3$ by
\eqref{eq:periodic-midpoint}. It follows from~\eqref{eq:motion-N}
and~\eqref{eq:central-amplitude-bounds} that
\[
 pN_d(p,0)=\frac{B_p''(1/2)}2
 \left[1-\frac1n\left(\frac14+
       \frac{B_{p+2}''(1/2)}{2B_p''(1/2)}\right)+O(n^{-2})\right].
\]
By~\eqref{eq:motion-D-expansion}--\eqref{eq:motion-D-error},
\[
 pD_d(p,0)=b_p n^{-s}\left(1-\frac{\kappa_p}n+O(n^{-3/2})\right).
\]
Since $b_p$ is bounded away from zero and $s<1/2$, the absolute
error $O(n^{-2})$ becomes $O(n^{s-2})=O(n^{-3/2})$ inside the
parentheses. Dividing and using~\eqref{eq:first-beta} gives
\eqref{eq:first-Q-refined}.

\medskip
\noindent\textit{The two consecutive odd dimensions.}
Take $D=d_*(p)$ and $d\in\{D-2,D\}$. As in~\eqref{eq:first-inversion},
we raise the ratio $\mathcal Q_d(p,0)/a(p)$ to the power $1/s$.
Using~\eqref{eq:first-Q-refined} and $\log(1+u)=u+O(u^2)$ gives
\begin{align*}
 X(p)\mathcal Q_d(p,0)^{1/s}
 &=n\exp\left(\frac{\beta(p)}{sn}
                    +O\!\left(\frac1{sn^{3/2}}\right)\right)\\
 &=n+\frac{\beta(p)}s
      +O\!\left(\frac1{s\sqrt n}+\frac1{s^2n}\right)
 =n+\frac{\beta(p)}s+o(1).
\end{align*}
In the second line we used $e^v=1+v+O(v^2)$ as $v\to0$.
Both error terms tend to zero since $\beta$ is bounded,
$1/s=O(\log D)$ by~\eqref{eq:first-exponent-control} and $n\sim D/2$.
Substitution into~\eqref{eq:first-bracket} gives
\[
 \frac{D-4}2+\frac{\beta(p)}s+o(1)
 \leq X(p)<\frac{D-2}2+\frac{\beta(p)}s+o(1).
\]
The midpoint of $(D-4)/2$ and $(D-2)/2$ is $(D-3)/2$. Subtracting
$\beta(p)/s$, multiplying by two and adding three gives
\[
 D-1+o(1)\leq 2X(p)+3-2\beta(p)/s<D+1+o(1).
\]
The middle expression is $\Theta(p)$ by~\eqref{eq:first-theta},
which proves~\eqref{eq:first-absolute}.

\medskip
\noindent\textit{Optimality of the constant.}
At either endpoint, if the upper limit of $|d_*(p)-g(p)|$ is
finite, then $g(p)\to+\infty$ by~\eqref{eq:first-divergence}.
By continuity $g$ takes even integer values arbitrarily close to
that endpoint. At these points $d_*(p)$ is odd by Theorem~\ref{thm:first},
so the error is at least one. Taking $g=\Theta$ proves~\eqref{eq:first-sharp}.
\end{proof}

In particular, along any sequence approaching either endpoint for
which $\Theta(p)$ stays a positive distance from the even integers,
$d_*(p)$ is eventually the odd integer nearest to $\Theta(p)$.
Indeed, if this distance is at least $\eta>0$, every other odd
integer is at distance at least $1+\eta$ from $\Theta(p)$.

\section*{Acknowledgements}
This work was supported by the Deutsche Forschungsgemeinschaft
(DFG, German Research Foundation) under Germany's Excellence
Strategy -- EXC 2044/2 -- 390685587, Mathematics M\"unster:
\emph{Dynamics--Geometry--Structure}.
It was also supported by the Research Training Group
\emph{Rigorous Analysis of Complex Random Systems}, funded by
the Deutsche Forschungsgemeinschaft  -- GRK 3027 -- Project number 524444762.

\end{document}